\documentclass[11pt,a4paper]{article}
\usepackage[left=22.3mm,right=22.3mm,top=23.8mm,bottom=23.7mm,headheight=22pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{glyphtounicode}
\DeclareFontFamily{T1}{prett}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{prett}{m}{n}{<->s*[0.91]ec-lmtt10}{}
\DeclareFontShape{T1}{prett}{bx}{n}{<->s*[0.91]ec-lmtk10}{}
\DeclareFontShape{T1}{prett}{b}{n}{<->s*[0.91]ec-lmtk10}{}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage{xcolor,microtype}
\definecolor{Navy}{HTML}{142E46}
\definecolor{Teal}{HTML}{126A6D}
\definecolor{Muted}{HTML}{536A7C}
\definecolor{Rule}{HTML}{B7CDD0}
\definecolor{Paper}{HTML}{F1F7F7}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=Navy,citecolor=Teal,urlcolor=Teal,
  hypertexnames=false,bookmarksnumbered=true,unicode=true,pdfdisplaydoctitle=true,
  pdftitle={Coupled sieve weights for the binary Goldbach exceptional set}]{hyperref}
\makeatletter
\def\ps@preprint{%
  \def\@oddhead{\vbox{\hbox to\textwidth{%
  \sffamily\fontsize{9}{11}\selectfont\color{Muted}\currentpart%
  \hfil\textcolor{Muted}{2612.13167 / v2}\qquad\bfseries\color{Teal}\thepage}\vskip5pt
  \color{Rule}\hrule height 0.45pt width\textwidth}}%
  \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand\@seccntformat[1]{\textcolor{Teal}{\csname the#1\endcsname}\hspace{0.65em}}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-16pt plus -2pt minus -2pt}{8pt}%
  {\sffamily\bfseries\fontsize{17}{20}\selectfont\color{Navy}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-13pt plus -2pt minus -2pt}{5pt}%
  {\sffamily\bfseries\fontsize{13}{15}\selectfont\color{Navy}\raggedright}}
\newcommand{\needspace}[1]{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\newpage\fi}
\makeatother
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt,parsep=1pt}
\allowdisplaybreaks[2]
\title{Coupled sieve weights for the binary Goldbach exceptional set}
\author{Michał Wroński}
\date{2 January 2027}
\hypersetup{pdfauthor={Michał Wroński},
  pdfsubject={Revision of Hexagon 2612.13167 on prime sums, differences and clusters},
  pdfkeywords={Goldbach, Maillet, exceptional sets, prime gaps, sieve weights, 11P32, 11N36},
  bookmarksdepth=2}
\newtheorem{mainresult}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\draftband}[1]{\par\begingroup\setlength{\fboxsep}{7pt}\noindent
\colorbox{Paper}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\color{Navy}#1\end{minipage}}\par\endgroup}
\newcommand{\point}[1]{\par\addvspace{3pt}\textsf{\textbf{\textcolor{Teal}{#1}}}\enspace\ignorespaces}
\newcommand{\prior}[1]{\textup{\cite{W}, #1}}
\newcommand{\pageof}[1]{\hyperref[#1]{\textsf{\bfseries\color{Teal}\pageref*{#1}}}}
\def\N{\mathbb N}
\def\R{\mathbb R}
\def\Z{\mathbb Z}
\def\T{\mathbb T}
\def\E{\mathcal E}
\def\A{\mathcal A}

\def\K{\mathcal K}

\def\sr{\mathfrak S}

\def\av#1{\langle #1\rangle}
\def\wt#1{\widetilde{#1}}
\def\wh#1{\widehat{#1}}
\def\abs#1{\lvert #1\rvert}
\def\sym{\operatorname{sym}}

\def\eps{\varepsilon}
\def\diag{\mathrm{diag}}
\def\cusp{\mathrm{cusp}}

\def\DL{\textup{DL}}
\def\W{\textup{W}}
\newcommand{\currentpart}{Coupled sieve weights}
\newcommand{\beginpart}[3]{\clearpage\renewcommand{\currentpart}{#2}%
  \phantomsection\label{part:#1}\addcontentsline{toc}{part}{#2}%
  {\small\sffamily\bfseries\color{Teal}\MakeUppercase{#3}\par}\vspace{2pt}}
\newcommand{\navrow}[3]{\hyperref[#1]{\textbf{#2}} & #3 & \pageof{#1}\\}
\newtheorem{criterion}{Lemma}

\begin{document}
\setlength{\abovedisplayskip}{5.6pt plus 1.8pt minus 1.5pt}
\setlength{\belowdisplayskip}{5.6pt plus 1.8pt minus 1.5pt}
\setlength{\abovedisplayshortskip}{2.6pt plus 1pt}
\setlength{\belowdisplayshortskip}{3.8pt plus 1pt}
\setlength{\jot}{2.5pt}
\thispagestyle{empty}
\pdfbookmark[1]{Title and statement}{start}
{\sffamily\bfseries\small\color{Teal} \href{https://hexagonmath.org/2612.13167v1}{HEXAGON 2612.13167}\hfill VERSION 2\quad / \quad 2 JANUARY 2027\par}
{\color{Rule}\rule{\linewidth}{0.7pt}}\par
\vspace{2mm}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{Navy}\raggedright
Coupled sieve weights for the binary\\Goldbach exceptional set\par}
{\sffamily\color{Teal}\fontsize{13}{16}\selectfont
Extensions to prime differences, triples and larger clusters\par}
\vspace{2mm}
{\sffamily\setlength{\parskip}{1pt}
{\large\bfseries\color{Navy}\href{https://orcid.org/0000-0002-8679-9399}{Michał Wroński}}\textsuperscript{1,2}\par
\small\color{Muted}
\textsuperscript{1} NASK -- National Research Institute, Warsaw, Poland\par
\textsuperscript{2} Military University of Technology, Warsaw, Poland\par
\smallskip
\textcolor{Teal}{\textbf{Research direction by Michał Wroński.}} AI developed the arguments, code and text
\hyperref[sec:roles]{(p.~\pageref*{sec:roles})}.\par}
\vspace{2mm}
\point{Abstract.}
We obtain the exceptional-set exponent $0.1120$ for both sums and differences of two primes. We also bound the span of triples of consecutive primes and the exponential growth rate of larger clusters. In each problem we choose the target bound, the sieve weight and the accuracy of the estimates together. A local moment criterion controls the integrals that enter the resulting inequalities.

\point{Statements.}
Let $E_+(Y)$ count even $n\in[4,Y]$ that are not sums of two primes, and let $E_-(Y)$ count positive even $h\le Y$ that are not differences of two primes. Equal summands are allowed. There is no upper limit on the primes in a difference. Write $H_m=\liminf_{n\to\infty}(p_{n+m}-p_n)$ for the span of $m+1$ consecutive primes. We obtain
\[
  \begin{gathered}
  E_+(Y)+E_-(Y)\ll Y^{14/125},\qquad 14/125=0.1120,\\
  H_2\le16\,156,\qquad
  \limsup_{m\to\infty}\frac{\log H_m}{m}<3.7597846266.
  \end{gathered}
\]
The two exceptional-set estimates also count small representation numbers. For every $m\ge1$ we obtain $H_m<1\,800\,000\exp(3.75978622\,m)$ and two bounds with smaller prefactors.

\begin{center}\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{@{}l X r@{}}
\toprule
Part & Main step & Page\\\midrule
\navrow{front:problem}{Common method}{Choosing a target, a weight and the accuracy of the estimates}
\navrow{sec:rev}{A \quad Sums}{Signed products and a weighted change of spectral level}
\navrow{sec:minus}{B \quad Differences}{Translation of the large spectrum and a new main term}
\navrow{tri:intro}{C \quad Triples}{Paying for eight more pairs by integrating the losses}
\navrow{clu:start}{D \quad Clusters}{Choosing the factors of the modulus and the trial function}
\navrow{sec:status}{Verification}{Dependencies, computations and contributions}
\bottomrule
\end{tabularx}
\end{center}

\draftband{\textbf{Scope.} The arguments use recent preprints and finite computations. The analytic dependencies and the scope of the checks are specified on p.~\pageref{sec:status}. Independent review and complete formal verification remain open.}
\clearpage
\phantomsection\addcontentsline{toc}{section}{Four bounds in context}
\section*{Four bounds in context}
We compare global exceptional sets for two binary problems, a fixed
span for three consecutive primes, and an asymptotic rate for groups
of increasing size. For the first two problems the smaller exponent
controls how many even integers can have few representations. For
the other two the bounds control how tightly primes can cluster.

\begin{center}\small
\renewcommand{\arraystretch}{1.27}
\begin{tabularx}{\linewidth}{@{}l X l@{}}
\toprule
Quantity & Reference bound & Our bound\\
\midrule
Prime sums, exponent & $0.1146$ in \cite{W} & $0.1120$\\
Prime differences, exponent & $0.12348$ with a logarithmic factor in \cite{Wang} & $0.1120$\\
Triple span $H_2$ & $16\,158$ in \cite{SY} & $16\,156$\\
$\limsup_m m^{-1}\log H_m$ & $\le3.80428$ in \cite{NG}, or $\le3.80423$ with the numerical estimate there & $<3.7597846266$\\
\bottomrule
\end{tabularx}
\end{center}

\point{Sums.}
Both exponents in the first row concern the global number of exceptions.
We compare powers of $Y$, holding the meaning of an exception fixed.
Lower bounds for the number of representations outside the exceptional set
can have different constants. Wu and Peng \cite{WP} give $0.42$ by
a different treatment of zeros, allowing a possible exceptional real
character. The zero statements used in our estimates are listed in
Section~\ref{sec:zeros}.

\point{Differences.}
Theorem~\ref{thm:minus} uses the intervals for both primes in
\cite[Theorem~1.1]{Wang}. It bounds the number of even shifts with few
representations for a specified positive threshold. It also bounds the
number with no representation at all. The power saving does not compare the
two papers' thresholds or their additive energy results. The use of a
translated set of shifts in Part B requires the uniform spectral estimate
in Part A. The final count alone would not give that estimate.

\point{Triples.}
For all sufficiently large $n$, $p_{n+2}-p_n$ is even. The change by two
is the smallest possible decrease between even upper bounds. For the fixed
tuple in Part C this introduces eight new pair penalties. The mass
calculation that pays for them is given in Sections~\ref{tri:lists}
and~\ref{tri:checks}.

\point{Asymptotic and finite bounds for clusters.}
The last row concerns a rate as $m$ tends to infinity. Stadlmann \cite{St}
obtained $3.8075$. The two comparison values in \cite{NG} mean that every
strictly larger exponent is admissible. A better asymptotic rate need
not improve an explicit bound for a particular $m$. For example, Olivier
\cite{Ol} gives $H_7\le14\,413\,974\,003\,568$ and a separate general
bound $H_m\le139m^3 e^{4m}$. Among the three bounds in
\eqref{clu:three}, the smallest right-hand side at $m=7$ exceeds $10^{17}$.
In contrast, $675\,000 e^{3.759791m}/(139m^3e^{4m})$ is below one at
$m=9$ and decreases thereafter. This comparison is only with the general
formula in \cite{Ol}. Its specific bounds for $m=7,\ldots,10$ are all
smaller than those obtained by substituting the same indices in
\eqref{clu:three}.
\clearpage
\phantomsection\label{front:problem}\addcontentsline{toc}{section}{A common optimization problem}
\section*{A common optimization problem}
One way to improve a bound in a sieve argument is to reduce the loss of a fixed weight. A second is to enlarge the class of weights for which the error can be controlled. We use both. For example, lowering the exponent in a Goldbach exceptional-set estimate shrinks the set on which we may average. Tightening a bound for three consecutive primes creates new pairs to be subtracted. Either change may invalidate the estimate that worked for the previous target.
Let $t>0$ denote a trial bound. For each $t$, let $\mathcal A_t$ be the set of admissible choices $w$. A choice specifies a weight, a valid comparison with the prime indicators, estimates for the error terms and any auxiliary parameters. It fixes a finite vector $x$ of nonnegative integrals. We seek
\[
 t_*=\inf\{t>0:\ \exists w\in\mathcal A_t,\quad F_{t,w}(x)>\tau_{t,w}\}.
\]
The trial bound can change both the admissible choices and the inequality to be proved. The three tests below have different units. We minimize each target separately.

\begin{center}
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.23}
\begin{tabularx}{\linewidth}{@{}l X l@{}}
\toprule
Application & Trial bound & Strict test\\
\midrule
Sums and differences & Exceptional-set exponent $t$ & $\kappa_0(K)>0$\\
Prime triples & Even span $D$ & $\lambda_{\rm s}(S-e)-\gamma C_D>2$\\
Large clusters & Exponential rate $c$ & $d\mu>2/c$\\
\bottomrule
\end{tabularx}
\end{center}

Here $C_D$ bounds the cost of pairs that are too far apart, $e$ covers truncation and $\gamma$ bounds the multiplier in the pair estimate. In the last row $d$ is the level of distribution of a minorant of mass $\mu$. The same decision rule applies in all three cases. Reduce the target only when the estimated loss still leaves a strictly positive margin.

\point{Which choices matter?}
In Parts A and B the admissible products in the signed kernel must permit a uniform estimate on arbitrary sets of at least $X^t$ shifts. Section~\ref{sec:poziom} tracks a spectral weight through a change of level. This allows selected products of prime factors in a range where the earlier estimate is insufficient. We take $E=E_+$ in Part A.

In Part C we keep the Selberg weight for $16\,158$ from Song and Yue \cite{SY}, and change which pairs are penalized. We choose interpolation fractions, integrate losses after combining terms of opposite signs and select an order for each of $2120$ early estimates. Part D uses the same four regions of logarithmic shares as those early estimates, with one choice of cutoff. Its level of distribution depends on the way we split a smooth modulus. A small reduction in the loss is useful only if we can keep that level.

\point{Role of the optimization.}
Suitability of the error estimates is part of membership in $\mathcal A_t$. The finite test cannot establish this membership. Once it is proved, it suffices to exhibit one successful choice. We neither require that an optimizer be attained nor deduce an obstruction from a failed search. Each application has its own feasible set. The first two applications share the same estimate on the large spectrum. Parts C and D share the ordered simplices, the density and the local moment formula.

\point{Conventions.}
Terminating decimals in inequalities stand for exact rationals. A lower endpoint is rounded down and an upper endpoint up unless an exact equality is displayed. The letters used for local parameters are reset at each part. We write $\mathbb P$ for the primes and $\ind$ for indicator functions.
\clearpage
\phantomsection\addcontentsline{toc}{section}{How many moments suffice?}
\section*{How many moments suffice?}
For a factorization $N=\prod_i p_i$, the variables $\log p_i/\log N$ sum to one. The applications require masses with density $1/(x_1\cdots x_r)$ in the first $r-1$ coordinates. Let $W=(w_{ji})$ be the positive vertex matrix of a simplex, with $r$ rows and $r$ columns. Set $m_i=r^{-1}\sum_j w_{ji}$ and $a_{ji}=w_{ji}/m_i$. If $\lambda$ and $t$ are uniform on the standard simplex, then
\[
 \left(\prod_i m_i\right)
 \mathbb E_\lambda\prod_i\left(\sum_j\lambda_jw_{ji}\right)^{-1}
   =\mathbb E_t\frac1{P(t)},\qquad
 P(t)=\prod_j\sum_i a_{ji}t_i .
\]
Indeed, $\mathbb E_t(\sum_i c_i t_i)^{-r}=\prod_i c_i^{-1}$ for $c_i>0$, by setting $u_i=s t_i$ in the integral of $\exp(-\sum_i c_i u_i)$ over the positive orthant. Apply this identity twice to $\sum_{i,j}\lambda_j a_{ji}t_i$ and interchange the averages. Multiplication by the volume of the original simplex converts its normalized average into an integral.

By concavity of $\log P$ and the arithmetic--geometric mean inequality,
$0<h=\min_i P(e_i)\le P(t)\le1$. Put $Z=1-P$. For any integer $q\ge0$ the difference between $\sum_{j<q}Z^j+Z^q/h$ and $1/P$ is $Z^q(P-h)/(hP)$. Hence for a simplex of weighted volume $v\ge0$ and $s=\prod_i m_i$ we have
\[
 b(q)=\frac{v}{s}\left(\sum_{j<q}\mathbb E Z^j+\frac{\mathbb E Z^q}{h}\right),
 \qquad 0\le b(q)-\frac{v}{s}\mathbb E\frac1P
              \le\frac{v(1-h)^{q+1}}{s h}.
\]
The charge $b(q)$ decreases to the exact mass. Each region may have a different dimension, volume and order. For rational vertices all moments are rational by $\mathbb E\prod_i t_i^{n_i}=(r-1)!\prod_i n_i!/(r-1+\sum_i n_i)!$. See also Section~\ref{sec:transp}.

\begin{criterion}\label{criterion}
Fix $t,w$. Let $b(q)$ be the vector of the preceding upper bounds. Suppose the exact vector $x$ and all sufficiently accurate $b(q)$ belong to the domain of the test. For each of the following classes of scores the strict test $F(x)>\tau$ holds if and only if $F(b(q))>\tau$ for some finite vector of orders with $b(q)$ in the domain.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $F(y)=C-\ell^\top y-y^\top D y$ with entrywise nonnegative $\ell,D$.
\item At each point $y$ the score admits a lower bound $C-\ell^\top z\le F(z)$ on the domain, with equality at $z=y$ and $\ell\ge0$. The coefficients may depend on $y$.
\end{enumerate}
\end{criterion}
\begin{proof}
Both scores are nonincreasing in every loss. In (ii) compare two ordered points using the affine bound at the larger one. For (i), write $L=C-F$ and $u=b(0)$. For $x\le b\le u$, expansion gives
\[
 0\le L(b)-L(x)\le \bigl(\ell+(D+D^\top)u\bigr)^\top(b-x).
\]
In (ii), use the affine lower bound at $x$. Then $0\le F(x)-F(b)\le\ell^\top(b-x)$. In either case the right-hand error tends to zero as the individual orders grow. Strict positivity and finiteness of the vector suffice.
\end{proof}
If admissibility is independent of the orders used to evaluate a fixed system of integrals, the set of feasible targets, and hence its infimum, is unchanged. This assertion provides no uniform bound on the work as the margin tends to zero.
\clearpage\phantomsection\addcontentsline{toc}{section}{Three forms of the loss}
\section*{Three forms of the loss}
\point{Binary representations.}
Fix the bin $\pi$ for primes and normalize its mass and $K(\pi,\pi)$ to one. Write $x_i$ for the masses of the composite types, subdividing the types into simplices if necessary. The pointwise bound forces $K$ to be nonpositive whenever at least one entry is composite. Thus
\[
  \kappa_0(K)=1-\ell^\top x-x^\top D x,\qquad
  \ell_i=-K(\pi,i)-K(i,\pi),\qquad D_{ij}=-K(i,j).
\]
This is case (i) of Lemma~\ref{criterion}. The binary calculation in Section~\ref{sec:integral} gives
$\kappa_0(K)\ge 0.000052437459589$. A positive mean is only one part of the proof. A smaller trial exponent allows smaller sets of shifts. This tightens the estimates required of the factors in a decomposition of $K$.

At a vector of upper bounds $u$, decreasing $u_i$ by $\delta\in[0,u_i]$ reduces the loss by exactly
\[
  \delta\bigl(\ell+(D+D^\top)u\bigr)_i-D_{ii}\delta^2 .
\]
This identity accounts for all terms involving the chosen cell. In particular, the diagonal contributes a quadratic correction. For example, if $D=\sum_{s=1}^R a_s b_s^\top$, the vector of first-order coefficients is
\[
  \ell+\sum_{s=1}^R \bigl(a_s(b_s^\top u)+b_s(a_s^\top u)\bigr).
\]
Thus $2R$ scalar products replace a dense matrix evaluation. Only the combined coefficients of the loss need to be nonnegative.

\point{Prime triples.}
Each of the $4061$ coefficients of the single-prime sum $S$ in Part C is computed by a backward recursion. In an interior step let $a$ be a local lower estimate, $p$ the next coefficient, $d>\max(a,p)$ a fixed upper estimate, $0<\theta<1$ the interpolation parameter and $g$ a fixed correction. Put $A=d-a$, $B=d-p$, $R=(1-\theta)A+\theta B$. Then
\[
 d-\frac{AB}{R}+g
 =\max_{\theta z+(1-\theta)v=1}
 \{\theta z^2a+(1-\theta)v^2p-\theta(1-\theta)(z-v)^2d+g\}.
\]
The gap for a feasible choice is $\theta(1-\theta)(Az-Bv)^2/R$. Equality holds at $z=B/R$, $v=A/R$. At a terminal step the expression is $d-(d-a)/\theta+g$. Hence fixing the auxiliary variables at each maximizing choice yields a lower affine bound, exact at the chosen losses. Its coefficients on the lower inputs are nonnegative. Taking a maximum with an earlier lower estimate and summing with nonnegative masses preserve this property. Consequently case (ii) applies to the real recurrence on the domain where all required denominators are positive. For fixed interpolation fractions, strictly positive denominators persist under sufficiently small perturbations by backward induction. The finite proof in Part C checks downward rounding separately in \eqref{tri:rec}.

\point{Larger clusters.}
The normalized mass of a lower sieve function has the form $\mu=C-\sum_i\ell_i x_i$ after the other losses have been bounded. Use case (i) with $D=0$ and threshold $2/(dc)$. In Part D three moments suffice on one five-factor region and one on the other. The eighth moment used in dispersion and the moments in the Maynard quotient concern different variables and different errors.

\point{What is common.}
The lemma controls the precision needed for fixed integrals when there is a strict margin. It supplies neither a distribution theorem for a proposed weight nor a uniform estimate as the number of cells grows. Parts A and C also use direct quadrature. The proof of a numerical bound only requires one rigorous enclosure of each quantity entering that bound.
\beginpart{A}{A. Prime sums and exceptional sets}{A / Prime sums}
\section{How many even integers can have few representations?}\label{sec:rev}
For $0\le\rho<1/2$ let $R_\rho(n)$ count ordered pairs $(p,q)$ of \emph{distinct} primes with $p+q=n$ and $\min(p,q)>\rho n$.
The definition of $E(Y)$ allows equal summands. For even $n$ write
\[
 \sr(n)=2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)
              \prod_{\substack{p\mid n\\p>2}}\frac{p-1}{p-2}.
\]
\begin{mainresult}\label{theorem}
Fix $0\le\rho<1/2$ and let $c=0.000052(1-2\rho)$. For $Y\ge4$,
\begin{equation}\label{main}
 E(Y)\le
 \#\left\{4\le n\le Y:\ 2\mid n,\ R_\rho(n)<c\frac{\sr(n)n}{(\log n)^2}\right\}
 \ll_\rho Y^{14/125}.
\end{equation}
\end{mainresult}
\point{Example.}
At $\rho=1/4$ the six ordered pairs counted for $100$ come from
$29+71$, $41+59$ and $47+53$. For $86$ we have $R_{1/4}(86)=0$. The pair $3+83$ is outside the chosen interval and the pair $43+43$ has equal entries. Thus a zero of $R_\rho$ need not be a Goldbach exception.

The first inequality follows from $\sr(n)>0$. For the second, consider any $m\ge X^{0.1120}$ even integers in a block $[X,(1+\lambda)X]$. We will show, for a suitable fixed $\lambda>0$ and all sufficiently large $X$, that at least one of them meets the representation threshold. The set may be chosen \emph{after} all the representation counts are known. This uniformity allows us to take the very integers that violate the threshold.

\point{Scope.}
This is a proposed proof with computation. The two inputs on Dirichlet $L$-functions are stated in Section~\ref{sec:zeros}. The weighted spectral extensions still require independent review. There is no complete Lean verification of Theorem~\ref{theorem}. The bound allows an infinite exceptional set.

\draftband{\textbf{Where the exponent enters.} The kernel gives a lower bound for each representation count. Its average can be estimated on any set of at least $X^t$ even integers in the block. Here $t=14/125$. The construction uses at most eight prime factors per summand. This explains the role of $1/9$ as a threshold in the present argument.}
\clearpage
\subsection{Comparison with earlier work}
Droll \cite{Droll} obtained the exponent $29/225+\varepsilon$ for each fixed $\varepsilon>0$. Wang \cite[Theorem~1.1]{Wang} obtained $0.12348$ with a power of the logarithm and treated small representation counts. We build on their use of signed comparisons, the circle method and estimates for sifted sums. Wang already allows sums of products with a controlled factor and a free factor.

The earlier Goldbach paper gives $0.1169$ in the first version \cite{W1} and $0.1146$ in the second \cite[Theorem~1A]{W}. For $E(Y)$ the exponent decreases by $0.0026$. The abundance estimates have different thresholds. For example, when $\rho=1/4$, Theorem~\ref{theorem} uses $c=0.000026$, whereas \cite{W} permits any fixed $c<0.0004941$ with its finite product $S_*(n)$. Here $\sr(n)=S_*(n)\prod_{p>n}(1-(p-1)^{-2})\le S_*(n)$.

\subsection{Two constraints on the same choice of weights}
A kernel that counts only prime pairs would give the desired comparison exactly. Its average on a chosen set of sums is the original difficulty. Instead we look for a sum of products $K$ with an arithmetically tractable factor in each product. We need both a pointwise upper bound on $K$ and a positive lower bound for its integral. For the coefficients in this paper the initial lower bound is negative. Two more products, subject to a shared constraint, make it positive.

Reducing the exponent also reduces the number of sums available for averaging. For long products of selected prime factors we adapt a change of level of Dai and Li \cite{DL}. We carry a weight $\Gamma^{2|\Im t_i|}$ through both spectral transformations and keep a separate estimate for the poles. The parameter $\Gamma$ depends on the lengths of the sums. Sections~\ref{sec:poziom} and~\ref{sec:det} prove the extensions used here. Direct substitution into Proposition~5.1 of \cite{DL} would omit the cost of the weight.

\point{Reading order.} The first five sections give the argument, with the longer estimates and the numerical certificate collected after the proof.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Sections & Question & Page\\\midrule
\ref{sec:kernel}--\ref{sec:kol} & How can two corrections be used together? & \pageof{sec:kernel}\\
\ref{sec:transfer}--\ref{sec:kontrola} & How does the comparison apply to the worst possible set? & \pageof{sec:transfer}\\
\ref{sec:dysp}--\ref{sec:det} & What does the spectral weight cost? & \pageof{sec:dysp}\\
\ref{sec:pot} & Why is the error smaller than the main term? & \pageof{sec:pot}\\
\ref{sec:komp} & How can the finite calculation be reproduced? & \pageof{sec:komp}\\
\ref{sec:base} & Which spectral normalizations are used? & \pageof{sec:base}\\\bottomrule
\end{tabularx}
\end{center}
\point{Reference convention.} Lettered appendices such as C.3 and Q, and formulas such as (W.1), always refer to the second version of the earlier paper \cite{W}. A number preceded by \DL\ refers to \cite{DL}. Unqualified section numbers refer to the present paper.

\subsection{Parameters and conventions}
\[
 \begin{gathered}
 t=14/125,\quad \xi=10^{-8},\quad a=t-\xi,\quad s_0=t-2\xi,\quad
 h=(1+s_0)/2,\quad y_0=h/2,\quad \ell_0=1-h,\\
 \vartheta=7/32,\qquad c_*=s_0-\xi/16,\qquad b=1-a.
 \end{gathered}
\]
The exponents $t$, $a$ and $s_0$ serve different purposes. We argue
by contradiction on a set of size at least $X^t$. The exponential
sum bounds use a lower limit $X^a$. The exponent $s_0$ sets the
smallest eligible prime factor. In particular $9s_0>1$ still
allows at most eight factors.

Use $e(z)=\exp(2\pi i z)$, normalized Lebesgue measure on $\T=\R/\Z$,
$\wh u(\alpha)=\sum_{n\in\Z}u(n)e(n\alpha)$ for an arithmetic sequence,
and $\wh\psi(y)=\int_{\R}\psi(x)e(-xy)\,dx$ for a function on the line. A block $m\asymp M$
allows fixed constant factors and may be split into boundedly many
dyadic blocks. All lengths and their reciprocals are polynomially
bounded in $X$ on the blocks in use.
Write $U\prec V$ if $U\ll_\eps X^\eps V$ for every $\eps>0$.
When the smoothness parameters or heights vary, we display any
additional powers of those parameters. In the exponent calculations
$U\precsim V$ allows a further factor $X^{O(\kappa+\nu)}$, where
$\kappa,\nu$ are chosen after fixing the strict margins.
The notation $x_+$ means $\max(x,0)$. Vector inequalities are
coordinatewise.
\section{A signed kernel and the exceptional set}\label{sec:kernel}

\subsection{The factorization model}
For large $X$ set $Z_0=\lceil(2X)^{s_0}\rceil$. Restrict attention to squarefree integers $d$ with all prime factors at least $Z_0$, in subintervals of $[b_0X,X]$ with $0<b_0<1/2$ fixed. We call such integers \emph{eligible}. A prime has type $\pi$. A composite has type
\[
  x_i=\frac{\log p_i}{\log d},\qquad d=p_1\cdots p_k,\qquad
  s_0<x_1<\ldots<x_k,\qquad \sum_i x_i=1
\]
with $2\le k\le8$. Indeed $p_i\ge(2X)^{s_0}>d^{s_0}$, while $9s_0=1.00799982>1$.
Even for a fixed $k$ the logarithmic shares range over a continuum. Our rows record a finite list of tests on them.
The measure $\mu$ gives $\{\pi\}$ mass one. On the ordered simplex $\Delta_k$ it is
\[
 d\mu=\frac{dx_1\cdots dx_{k-1}}{x_1\cdots x_k},\qquad x_k=1-\sum_{i<k}x_i .
\]
Ordering accounts for all permutations. Write $P$ for the indicator of the atom and $\av D$ for the integral of $D$ against $\mu$.

Partition each simplex by finitely many rational affine hyperplanes and group its cells into rows as specified in Section~\ref{sec:komp}. Keep the prime atom in a separate row. A free column may take arbitrary real values on these rows. An ordinary column must be a linear combination of the tests in Section~\ref{sec:kol}. The distinction matters in the arithmetic estimates. We use $(D\otimes f)(i,j)=D(i)f(j)$ and $\sym L(i,j)=(L(i,j)+L(j,i))/2$.

\subsection{A common constraint on two corrections}
The data define six ordinary functions $D_0,D_1,D_2,D_3,Z_1,Z_2$. Put $D=(D_1,D_2,D_3)^t$ and $Z=(Z_1,Z_2)^t$. On the atom take
\[
  D_0(\pi)=1,\qquad D(\pi)=b_*=(1,1,-3/5)^t,\qquad Z(\pi)=0 .
\]
Use the matrices
\[
 J_*=\begin{pmatrix}0&-1&-1\\1&0&-8/5\\1&8/5&0\end{pmatrix},
 \qquad V_*=\begin{pmatrix}1&0\\4&1\\0&1/2\end{pmatrix}.
\]
The free vectors $f_i\in\R_{\ge0}^3$ and $t_i\in\R_{\ge0}^2$ vanish at $\pi$ and satisfy $V_*t_i\le f_i$. Let $B,C$ be their coordinatewise maxima. In particular $4t_{i,1}+t_{i,2}\le f_{i,2}$. Thus the corrections share the same upper bound.

For example, the separate inequalities $4t_{i,1}\le4$ and $t_{i,2}\le4$ would allow $(1,1)$, although together they use $5$ units. 

For $i\ne\pi$ define
\[
 \begin{aligned}
 h_i&=D(i)-J_*f_i,& H_i&=(h_i)_+,& G_i&=(-h_i)_+,\\
 d_i&=V_*^tH_i-Z(i),& p_i&=(d_i)_+,& n_i&=(-d_i)_+ .
 \end{aligned}
\]
Set $T_*=10^{14}$. The final free column $R$ has $R_\pi=0$ and
\[
 R_i=\max\{D_0(i)-b_*^tf_i,\ G_i^tB\}
              +T_*^{-3}\big\lceil T_*^3 n_i^t C\big\rceil.
\]
Write $f^{(j)},t^{(\nu)}$ for the coordinate functions. Our comparison is
\begin{equation}\label{K}
 K=\sym\left(D_0\otimes P-\sum_{j=1}^3D_j\otimes f^{(j)}
          +\sum_{\nu=1}^2 Z_\nu\otimes t^{(\nu)}-\ind\otimes R\right).
\end{equation}

\point{How the search is used.}
For each trial $t$, choose the available ordinary columns according to the analytic restrictions at that $t$. Then search for coefficients with positive integral subject to the pointwise constraints. Once the coefficients are fixed, only feasibility matters.

\clearpage
\begin{lemma}\label{lemma:sign}
For every pair of types, $K(i,j)\le P(i)P(j)$. Holding the mass of the prime atom fixed, increasing any composite mass cannot increase the kernel integral.
\end{lemma}
\begin{proof}
For $i,j\ne\pi$, decompose
\begin{align*}
 L_{ij}&=h_i^tf_j-Z(i)^tt_j+R_i\\
 &=H_i^t(f_j-V_*t_j)+p_i^tt_j+G_i^t(B-f_j)
       + n_i^t(C-t_j)+(R_i-G_i^tB-n_i^tC).
\end{align*}
On expansion, the coefficients of $f_j$ and $t_j$ are $H_i-G_i$ and $-V_*^tH_i+p_i-n_i=-Z(i)$. The constant is $R_i$. The vector constraint, the definitions of $B,C$ and upward rounding of $n_i^tC$ make all five terms nonnegative. By $J_*^t=-J_*$ we have $-2K(i,j)=L_{ij}+L_{ji}$, including on the diagonal. Also $-2K(\pi,i)=R_i+b_*^tf_i-D_0(i)\ge0$ and $K(\pi,\pi)=1$. All masses are nonnegative and all entries away from the pair of atoms are nonpositive. Thus replacing every composite mass by an upper bound gives a lower bound for the integral.
\end{proof}

\point{A check on one pair.}
For $X=100$, the type of $33=3\cdot11$ gives composite row 59 in the ordering of Section~\ref{sec:integral}. We count the composite rows from one. Here $R_i=f_{i,3}=0$. Since $67$ is prime,
\[
 2\cdot10^{14}K(i,\pi)=65594147953272-65594147599711-353561=0.
\]
These integers are the scaled values of $D_0(i), f_{i,1}, f_{i,2}$. The comparison holds with equality on this mixed pair. The same lemma applies to rows with a strict inequality.

Let $m_i$ denote the total mass of the cells in row $i$. Separating the seven products in \eqref{K} gives
\begin{equation}\label{kapp}
 \kappa_0(K):=\iint K\,d\mu\,d\mu
 =\av{D_0}-\av D^t\av f+\av Z^t\av t-\av{\ind}\av R .
\end{equation}
The same vector of masses must be used on both sides of each product. Section~\ref{sec:komp} and Lemma~\ref{lemma:sign} give
\begin{equation}\label{pos}
 \kappa_0(K)\ge 0.000052437459589> \kappa_*:=0.000052437.
\end{equation}
For orientation, the initial lower bound at the upper mass endpoints is about $-0.000144151$. The two corrections add about $0.000196588$ at a further cost below $8\cdot10^{-12}$. The exact computation is in Section~\ref{sec:integral}. At this point no condition $d+e=n$ has been imposed.

\subsection{From a model integral to exceptional integers}
Let $0<\lambda<\min(b_0,1/4)$. Put
\[
  I=(b_0X,X/2],\qquad J=(X/2,X],\qquad
  \A\subset [X,(1+\lambda)X]\cap2\Z,\qquad m=|\A|\ge X^t.
\]
Write $\overline S=m^{-1}\sum_{n\in\A}\sr(n)$ and $L=\log X$. Dropping at least the factor $j=3$ in $\prod_{j\ge2}(1-j^{-2})=1/2$ gives $\sr(n)\ge9/8$. For an ordinary column $D$ and free column $f$ we need, in both orders of the intervals,
\begin{equation}\label{tr}
 \frac{L^2}{m}\sum_{n\in\A}
      \sum_{\substack{d+e=n\\d\in I,\ e\in J\\d,e\ {\rm eligible}}}D(d)f(e)
 = X\overline S\left((1/2-b_0)\av D\av f+o(1)\right).
\end{equation}
We write the value of a column on a number for its value on the corresponding type. The error must be uniform in $\A$. The interval factor is constant because $d\in I$ implies $X/2\le n-d<X$ for this range of $n$, with a possible single endpoint lost at $n=X$. Sections~\ref{sec:kol} and~\ref{sec:transfer} give the reduction of \eqref{tr} to Lemma~\ref{lem:disp}. The proof of that lemma occupies Sections~\ref{sec:dysp}--\ref{sec:pot}.

\clearpage
\point{Using the transfer.}
There is a difference between the two averages. In \eqref{kapp} the two types are integrated independently. In \eqref{tr} the two integers have a prescribed sum in a set of our choice. We now explain why this second estimate, if proved, is sufficient.
\begin{proposition}\label{cor:end}
Given Lemma~\ref{lemma:sign}, estimates \eqref{tr} for the terms in \eqref{K}, together with \eqref{pos}, imply \eqref{main}.
\end{proposition}
\begin{proof}
Put $r=1-2\rho$, $b_0=\rho+r/1000$ and $\lambda=r/2000$. We have
\[
 0<\lambda<\min(b_0,1/4),\qquad b_0-\rho(1+\lambda)=r(2-\rho)/2000>0 .
\]
Let $H(n)$ sum $K(d,e)$ over the pairs in \eqref{tr}. For each pair, $e>X/2\ge d>\rho n$.
The prime pairs in $I\times J$ and their reversals are disjoint. By the pointwise comparison,
\[
  2H(n)\le 2\!\!\!\sum_{\substack{d+e=n,\ d\in I,\ e\in J\\ d,e\ {\rm eligible}}} P(d)P(e)\le R_\rho(n).
\]
The left side can be negative. Suppose that every $n\in\A$ violates the representation threshold. Since $\log n\ge L$ and $n\le (1+\lambda)X$, summing the inequality gives
\[
 \frac{2L^2}{mX\overline S}\sum_{n\in\A}H(n)
 \le c(1+\lambda)\le 0.000052026\,r .
\]
On the other hand, by linearity in \eqref{tr} and the two orders of the intervals, the same expression equals
\[
 2(1/2-b_0)\kappa_0(K)+o(1)\ \ge\ 0.998r\,\kappa_*+o(1)
 =0.000052332126\,r+o(1).
\]
For fixed $\rho$ the gap $0.000000306126\,r$ is positive. Uniformity gives a single lower threshold on $X$ for the contradiction, independently of $\A$.

For integer $Y$ put $Y'=\lfloor Y/(1+\lambda)\rfloor$ and $X=Y'+1$. For sufficiently large $X$, all integers in $(Y',Y]$ lie in this block, so at most $X^t\le Y^t$ of them are counted on the right of the first inequality in \eqref{main}. Iterate with $Y'$ in place of $Y$. The resulting bound is a constant plus $Y^t\sum_{j\ge0}(1+\lambda)^{-jt}=O_\rho(Y^t)$. Use $\lfloor Y\rfloor$ for real $Y$.
\end{proof}
\section{Admissible columns}\label{sec:kol}

\subsection{Three basic tests}
Choose a proper subset of the prime factors as marks and let $w$ be the sum of their shares. Divide the remaining factors into one or two nonempty groups. A test sees each marked share but only the sum of the shares in each group. It sums a fixed bounded function of these visible data over the choices. This function is constant on the pieces cut out by finitely many rational affine walls. In particular a group cannot be assumed to be a prime.

\begin{enumerate}[label=\textbf{\arabic*.}]
\item One complement, $w<h$. The empty selection with weight one gives the constant function.
\item Two complements, $w<y_0$. There are at most two marks since $3s_0>y_0$. An unordered test can be written as half the sum over both orders. When one complement is distinguished, sum over the orders with full weight.
\item One complement, $w>h$. The marks admit a partition into two nonempty parts with sums $u,v$ satisfying $2u+v<1-2\xi$ and at least one of the pairs
\begin{align}
 4u+3v&<2+a-4\xi,& 4u+6v&<3+a-4\xi,\tag{Y}\label{Y}\\
 6u+11v&<5+a-12\xi,& 2u+5v&<2+a-4\xi.\tag{V}\label{V}
\end{align}
We allow up to five marks. One admissible partition suffices. Use the first successful one in a fixed list, keeping the multiplicity of the original selection.
\end{enumerate}
Proper walls have measure zero. A proper rational wall cannot contain the shares of distinct primes either. Multiplication by $\log d$ and clearing denominators would give $\prod_i p_i^{e_i}=1$ with integers $e_i$ not all zero. Identities on a whole simplex are resolved before applying this observation. The prime atom is handled separately.

\subsection{Recovering marks from groups}
We will need additional counts expressible as linear combinations of the basic tests. Put
\[
 c_0=0.59999,\quad c_1=0.6027,\quad c_2=0.6034,\qquad
 T(w)=2w-1+10\xi.
\]
For $h<w<c_2$ it suffices to find a partition with both sums greater than $T(w)$. Indeed let $z$ be the smaller sum. If $z\le0.2555$ take $u=w-z,v=z$. Then
\[
 2u+v<1-10\xi,\quad
 6u+11v=6w+5z\le4.8979,\quad 2u+5v=2w+3z\le1.9733 .
\]
This gives \eqref{V}. If $z\ge0.2555$ take $u=z,v=w-z$. Then
\[
 2u+v\le 3c_2/2,\qquad
 4u+3v\le 7c_2/2=2.1119,\qquad
 4u+6v\le6c_2-0.511=3.1094 ,
\]
which gives \eqref{Y}.

\begin{lemma}\label{lemma:inv}
For $h<w<c_0$ every test on one or two marks and their single complement is a linear combination of the basic tests. For $w\in(c_i,c_{i+1})$, $i=0,1$, the same holds for pairs with smaller share below $0.191$ and $0.1865$, respectively. In either band we also have the joint count, by sum of the selected shares, with weight $3$ on singletons and weight $3-\#\{j:x_j<y_0\}$ on pairs. In this expression $j$ runs over the selected pair.
\end{lemma}
\begin{proof}
For four or five marks, separate any two, since $2s_0>T(w)$. Six are impossible for $w<c_2$. With three below $c_0$ the largest share is at least $w/3>T(w)$, and the other two sum to at least $2s_0$.

Now consider two marks with $w<c_0$. If the partition fails, the smaller share is $\le T(w)<y_0$. Retain that mark and replace the larger one by a distinguished complement. The second test counts all such complements, including those with at least two factors. Subtract the latter counts. Each subtraction marks every factor of the distinguished group, so $w$ is unchanged. There are now three to five marks. Summing the original function over the possible internal choices gives exactly the required multiplicity.

For a singleton, distinguish the entire group of share $w>h$ and subtract the selections of two or more marks just treated. To sum over distinguished groups, mark all factors of the opposite group, whose total is $1-w<h$. Both sums are visible. This avoids reliance on an extension of the two-complement estimate to empty selections.

For $c_0<w<c_2$ all triples with at least one share $\ge y_0$ are available. If the remaining two shares sum to more than $T(w)$, use the partition. Otherwise their sum is below $y_0$. Replace the largest mark by a group and subtract quadruples and quintuples. For the other triples, if some $x$ is below the specified threshold in its band then $w-x>2T(w)$, since
\[
 0.191 < 2-3c_1-20\xi,\qquad
 0.1865 < 2-3c_2-20\xi .
\]
One other share therefore exceeds $T(w)$ and is below $y_0<w/2$. This gives the partition for all unwanted triples when the larger mark in a pair with small first share is replaced by a group.

Finally count three copies of all proper subsets of share $w$ in the given band by marking their complements of share $1-w$. Subtract the count with one mark $x<y_0$ and two groups, where $w$ is the sum of $x$ and the distinguished group share. A selected set of at least two elements is subtracted once per small member. A singleton is never subtracted. Remove the available quadruples, quintuples and triples containing a large share. The remaining triples have coefficient zero. This proves the claimed joint count.
\end{proof}

The argument also permits a further subdivision of pairs by total share. When $w>h$ at most three factors remain outside the selected pair, since $4s_0+h>1$. The same holds for a singleton. Thus the resulting pair and singleton counts are supported on degrees at most five and four, respectively. Their expansions can still involve higher degrees. The proof supplies a joint count in the upper bands. We use no independent coefficients for its singleton and pair parts.
\section{From the model to an arithmetic set}\label{sec:transfer}

\subsection{Separating the model term}
We use \eqref{tr} for one fixed pair of columns at a time. First replace the free column by its density corrected for congruences. We then need a bound only on the part left over. The required saving is uniform for $m\ge X^t$.

Let $W_1,V_1$ be the functions in \eqref{tr}, multiplied by $L=\log X$ on the eligible integers of the respective intervals and extended by zero. Define
\[
 R_0=\lfloor X^{1/30}\rfloor,\quad
 c_q(n)=\sum_{d\bmod q}^{*}e(dn/q),
\]
\[
 g(n)=\sum_{q\le R_0}\frac{\mu_{\rm M}(q)}{\varphi(q)}c_q(n),\qquad
 S_0(n)=\sum_{q\le R_0}\frac{\mu_{\rm M}(q)^2}{\varphi(q)^2}c_q(n),
\]
where the star denotes reduced residues and $\mu_{\rm M}$ is the Möbius function. The Euler product gives $S_0(n)=\sr(n)+o(1)$ uniformly on the even integers under consideration. Indeed the absolute contribution of all $q>R_0$ is bounded by
\[
 R_0^{-1/2}\prod_p\left(1+\frac{\sqrt p\,|c_p(n)|}{(p-1)^2}\right)
 \ll R_0^{-1/2}4^{\omega(n)}=o(1).
\]
Here $\omega(n)$ counts distinct prime factors. The product over $p\nmid n$ is absolutely bounded.

Let $\varrho$ be the continuous density attached to $f$, averaged on unit cells as in Appendices~C.3 and P.1. On continuous variables $p_j$ the substitution $u=\prod p_j$, $x_j=\log p_j/\log u$ gives
\[
  \prod_{j=1}^k\frac{dp_j}{\log p_j}
       =\frac{du}{\log u}\,\frac{dx_1\cdots dx_{k-1}}{x_1\cdots x_k}.
\]
On $u\asymp_{b_0}X$ the lower endpoint of the first share is $s_0+O_{b_0}(1/L)$. The density is bounded and has total variation $O_{b_0,f}(1)$. We use the following bounds from C.3--C.6 and the start of P.1. They depend on finiteness of the wall arrangement and $1/9<s_0<1/8$ and do not involve the long marked range.
\begin{enumerate}[label=\textbf{(\roman*)}]
\item For each $n\in\A$,
\begin{equation}\label{model}
 (W_1*(\varrho g))(n)=S_0(n)\big[(1/2-b_0)X\av D\av f+O(X/L)\big]+o(X).
\end{equation}
In either order the intersection of one interval with the translate of the reflected other interval has length $(1/2-b_0)X$ up to endpoints. As functions of the full type, the $D$ columns are also constant on a finite partition. For summation of the progression errors we have $s_0/2>1/30$.
\item For $F=\wh{V_1-\varrho g}$, $u_d(j)=d\ind_{(j,d)=1}/\varphi(d)$ and $F_d=\wh{V_1-\varrho u_d}$, we have
\begin{align}
 \int_{\|d\alpha\|\le z}|F_d|^2\,d\alpha
       &\ll X L^{C_0}(z+X^{-s_0}),\qquad d/X\le z\le1/2,\label{fd}\\
 |F-F_d|&\le C_X X/\mathcal H,\qquad 1\le d\le X,\quad C_X=X^{o(1)},\label{sim}\\
 \int_{\mathcal H<X^{1/60}}|F|^2\,d\alpha&\ll X^{1-\delta_1} .\label{smallB}
\end{align}
Here $\delta_1>0$, and $\mathcal H=q(1+X|\beta|)$ for a measurable choice of $\alpha=j/q+\beta$, $(j,q)=1$, $q\le\sqrt X$, $q|\beta|\le1/\sqrt X$. Write $\|x\|$ for the distance to the nearest integer.
\end{enumerate}
These estimates use the twisted prime sum bound of C.1. At the lower endpoint $b_0X$ use the modification in P.1. Additive windows of length at most $b_0X/16$ meeting the support start above $b_0X/2$. Split longer windows into $O_{b_0}(1)$ pieces. The constant $4/b_0$ suffices for the change in window length.

\subsection{The two factors on the circle}
Put $p=\ind_\A/m$, $G_1=\wh W_1$, $\eta=L^{-5}$ and $\E=\{|\wh p|\ge\eta\}$. Parseval and the norm bound for $g$ in B.1 give $\int(|F|^2+|G_1|^2)\ll XL^2$. In view of \eqref{model}, to prove \eqref{tr} it suffices to show
\begin{equation}\label{minimum}
 \int_\E \min(|F|^2,|G_1|^2)\,d\alpha=o(XL^{-5}).
\end{equation}
To see this, orthogonality turns the error from replacing $V_1$ by $\varrho g$ into
\[
 \sum_n p(n)\big(W_1*(V_1-\varrho g)\big)(n)
    =\int_\T G_1 F\overline{\wh p}\,d\alpha .
\]
Outside $\E$, the integral in absolute value is $\ll\eta XL^2=o(X)$. On $\E$, set $U=\min(|F|,|G_1|)$, $V=\max(|F|,|G_1|)$. Then $|\wh p|\le1$ and
\[
  \int_\E |FG_1\wh p|\le \|U\|_{L^2(\E)}\|V\|_{L^2(\E)}
     \le \big(o(XL^{-5})\,O(XL^2)\big)^{1/2}=o(X).
\]
The smaller factor can therefore be different at different frequencies.

On $\E'=\E\cap\{\mathcal H\ge X^{1/60}\}$ we have
\begin{equation}\label{arcs}
 |\E'|\le\eta^{-2}/m,\qquad
 \int_{\E'}(X/\mathcal H)^2\ll \eta^{-2} X^{1+o(1)}(m^{-1}+X^{-1/60}).
\end{equation}
For the second bound group $q\asymp Q$ and $\mathcal H\asymp B_0$. With $\beta$ fixed, orthogonality over all numerators gives
$\sum_{q\asymp Q}\sum_{j\bmod q}|\wh p(j/q+\beta)|^2
\ll Q^2/m+QX^{o(1)}$. Indeed the exact expression is
\[
  \frac1{m^2}\sum_{h,h'\in\A}e(\beta(h-h'))
       \sum_{\substack{q\asymp Q\\q\mid h-h'}}q .
\]
The $m$ equal pairs contribute $\asymp Q^2/m$. For $h\ne h'$ the inner sum is $\ll QX^{o(1)}$ by the divisor bound. Multiply by $\eta^{-2}(X/B_0)^2$, integrate over $|\beta|\ll B_0/(QX)$ and sum over scales, using $Q\ll B_0$. This is the calculation of E.2 at threshold $X^{1/60}$.

By \eqref{smallB} and \eqref{arcs} we may restrict attention to
\[
 \mathcal U=\E'\cap\{|F|>2C_X X/\mathcal H\}.
\]
There $|F|\le2|F_d|$ \emph{simultaneously} for every $1\le d\le X$ by \eqref{sim}.

\subsection{Expanding the ordinary column}
After Lemma~\ref{lemma:inv}, each test sums over marked primes and one or two complements $u_i\ge Z_0$. Ordering constraints on the marks implement the multiplicities. Removing squarefreeness costs $O(X^{1-s_0+o(1)})$ in squared norm, by $\sum_{j\ge Z_0}X/j^2$ and a fixed divisor power for the multiplicities. Write $\Phi_z(u)$ for the indicator of having no prime divisor below $z$, with $\Phi_z(1)=1$. For $z=L^{D_0}$ use
\[
 \Phi_{Z_0}(u)=\Phi_z(u)-
       \sum_{\substack{p'\mid u,\ p'\ {\rm prime}\\ z\le p'<Z_0}}\Phi_{p'}(u/p').
\]
Each integer in the difference has a unique least prime divisor, possibly repeated. For two complements telescope the difference of products, with one distinguished $p'$ in each error.

In the part without $p'$ expand $\Phi_z$ by Möbius inversion and truncate the divisors $q_i$ at $X^{r_0}$ for any fixed $r_0>0$. The squared norm of the discarded tail is $O_B(X L^{-B})$ for every $B$. Each omitted term has a divisor above the threshold composed of primes $<z$. Bounding the number of decompositions and using Rankin's trick gives, apart from $X L^{O(1)}$, the bound
\[
 X^{-r_0/\log z}\prod_{p'<z}(1+O(1)(p')^{-1+1/\log z}),
\]
as in B.3. Keep the condition $u_i\ge Z_0$ before dividing by $q_i$.

For a short single product $j$, including $q_1$, we have $j\ll X^{h+r_0}$. For each decomposition of $j$, the last variable ranges over boundedly many intervals. The geometric sum estimate E.3 and \eqref{arcs} bound the squared integral on $\E'$ by
\[
 \ll\eta^{-2}X^{o(1)}
       \left(X^{1+s_0+2r_0-t}+X^{1-t}+X^{1-1/60}\right).
\]
Take $2r_0<a-s_0$.

\subsection{Rectangles and endpoints}
For two groups or one long marked product, partition the natural logarithms of the variables into intervals of length $X^{-\gamma_0}$. Discard the boxes meeting proper walls before imposing divisibility by the $q_i$. With other variables fixed, a variable with nonzero coefficient at that wall and size $U\gg Z_0$ has $O(1+UX^{-\gamma_0})$ choices. Summing dyadically with the divisor bound gives squared error $\ll X^{1-\gamma_0+o(1)}$ for $\gamma_0<s_0$. Each retained box has a fixed test and partition. The condition on the product in $I$ or $J$ can be kept separately.

For two complements attach $q_1q_2$ to the marks. With
\[
 y'=y_0+\xi/8,\qquad 2r_0<\xi/8,\qquad 1+a-4y'=\xi/2
\]
the marked product has length $\le X^{y'}$. There are at most two marks and, after fixing the divisors, bounded multiplicities. Both remaining intervals after division by their respective $q_i$ have lower scales $\gg X^{s_0-r_0}$. The three scales have product $\asymp_{b_0} X$. We may thus use Appendix~Q, (Q.1), at $1/9<a<1/8$, $y'<(1+a)/4$, and height threshold $X^{1/60}$.

For a single complement with long marks attach $q_1$ to the \emph{first} part of the partition. Write the product as $rsk$. The coefficients $b_r,c_s$ separate on the rectangle. On extracting a constant and the Möbius sign, their values are nonnegative and at most $5!\le625$. Each prime factor of $s$ is at least $X^{s_0}$. Reimpose distinctness among the primes forming $s$. All terms thereby removed still contain a large prime square. Added \emph{before} estimating the norm, their squared norm is $\ll X^{1-s_0+o(1)}$, even with the choice of $q_1$. We do not impose $(r,s)=1$.

Denote the two lower scales by $X^u,X^v$. Each new exponent differs from the original share by $O_{b_0}(1/L)+O(r_0)$, hence by at most $e_0=\xi/16$ for small $r_0$ and sufficiently large $X$. In region \eqref{Y} use estimate (L) in Appendix~F, which requires
\begin{equation}\label{Fset}
 2u+v<1,\quad 4u+3v<2+a,\quad
 4u+6v<3+a,\quad 4u+5v<3.
\end{equation}
The last inequality follows from the preceding one with its original margin and $v\ge s_0-e_0$. We apply F.1 at threshold $X^{1/120}$. If there were a $q\le X^{1/120}$ with $\|q\alpha\|\le X^{1/120-1}$, the reduced approximation would equal the chosen one by rational spacing. Indeed the cross-difference of the numerators has absolute value at most $2X^{1/120-1/2}<1$. The resulting height is at most $2X^{1/120}$, contradicting $\alpha\in\E'$.

In region \eqref{V} the new scales satisfy
\begin{equation}\label{region}
 \begin{gathered}
 u,v\ge s_0-e_0,\qquad u+v\ge h-2e_0,\quad 2u+v\le 1-2\xi+3e_0,\\
 6u+11v\le5+a-12\xi+17e_0,\qquad
 2u+5v\le2+a-4\xi+7e_0.
 \end{gathered}
\end{equation}
For $v\ge0.307$ we can again use \eqref{Fset}, as verified in Section~\ref{sec:pot}. Elsewhere use Lemma~\ref{lem:disp}. Smooth the cutoff on $k/K_1$ and the product cutoff on $rsk/X$ at relative width $X^{-\zeta}$, $0<2\zeta<\omega_0$ from that lemma, with $K_1X^{u+v}\asymp X$. The squared cost of the endpoints is
\[
 \ll X^{o(1)}(X^{1-\zeta}+X^{u+v}).
\]
For fixed $r,s$ count $O(1+K_1X^{-\zeta})$ possible values of $k$ at its endpoints. At the product endpoints count integers and use the divisor bound. Fourier inversion in $\log(k/K_1)$ costs $O(\log X)$ by bounded variation and rapid decay beyond $X^{2\zeta}$. The identity
\[
 (k/K_1)^{i\theta}=(rsk/X)^{i\theta}(X/K_1)^{i\theta}r^{-i\theta}s^{-i\theta}
\]
preserves the coefficient bounds and introduces derivatives of order $b$ of the product weight bounded by $O_b(X^{2b\zeta})$. Lemma~\ref{lem:disp} and Minkowski's inequality give a power saving.

When using \eqref{Fset}, discard boxes crossing the endpoints of the product interval exactly as for proper walls above. This costs $\ll X^{1-\gamma_0+o(1)}$ in squared norm in total, counted before summing over divisors. Retained rectangles lie entirely inside the interval. Thus (L) is always applied with $rsk\le X$ and with the original set $\A\subset[X,2X]$.

Fix the compact parameter regions, smoothing parameters and a common positive saving $\delta_0$ for one rectangle first. Then take $r_0,\gamma_0$ satisfying the earlier restrictions and $4r_0+12\gamma_0<\delta_0$. There are at most six variables and two divisors. Summing the norms costs at most $X^{2r_0+6\gamma_0+o(1)}$ before squaring.

\subsection{Error with a distinguished prime factor}
We give the diagonal calculation. After dyadic subdivision, $M N\le X$, $z/2<N<Z_0$, take $p'\in\mathcal P_N=[N,2N)\cap[z,Z_0)\cap\mathbb P$, with $\mathbb P$ the primes. With the other factors fixed, the restrictions on $p'$ give a bounded sum of interval indicators, including the condition on the least prime factor after extracting $p'$. Expansion modulo $2N+1$ costs $O(\log X)$. This leaves sums
\[
 T_j=\sum_{\substack{M\le u<2M\\p'\in\mathcal P_N}}a_j(u)b_j(p')e(up'\alpha).
\]
As in \prior{B.5}, before choosing $D_0$ take a common $C_0\ge2$ in \eqref{fd} and the bounds $\|a_j\|_2\le\sqrt M L^{C_0}$, $\|b_j\|_\infty\le L^{C_0}$. The sum of the coefficient moduli and the number of blocks each cost at most $L^{C_0}$. This follows from fixed moments of the divisor function.

Let $K_{2M}$ be the Fejér kernel with coefficients $(1-|i|/(2M))_+$. For $\mathcal D\subset\mathcal U$ use
\[
 \int_{\mathcal D}|T_j|^2
 \le 4\eta^{-2}\|a_j\|_2^2\|b_j\|_\infty^2\sup_{\mathcal D}\mathcal R,\qquad
 \mathcal R(\alpha)=\sum_{N\le l<2N}\sum_{p'\in\mathcal P_N}
 \int_{\T}|\wh p(\beta)|^2 K_{2M}(l\alpha-p'\beta)\,d\beta .
\]
Indeed, apply duality and Cauchy's inequality in $u$, then dominate the squared sum by a triangular weight of height 4 centred at $\lfloor3M/2\rfloor$. The phase from the shift disappears upon taking absolute values. The kernel, initially with both indices prime, is nonnegative and symmetric. Apply $2|xy|\le |x|^2+|y|^2$ before enlarging the first index set and replacing $\ind_{\mathcal D}$ by $\eta^{-2}|\wh p|^2$.

Choose $\nu_0=\eta^2 L^{-20C_0-20}$, $D_0=40C_0+60$. With $\rho_p(h')=\sum_u p(u)p(u+h')$ we have $\sum_{h'}\rho_p(h')=1$ and $\rho_p(0)=1/m$. In the expansion of $\mathcal R$ the zero difference contributes
\[
 N|\mathcal P_N|/m\le NZ_0/m\ll NX^{s_0-t}=o(\nu_0 N).
\]
For a nonzero difference only $p'\mid h'$ remains. With $D_N(x)=\sum_{N\le l<2N}e(lx)$ we get for large $X$
\[
 \tfrac34\nu_0N\ind_{\mathcal R\ge\nu_0N}
 \le\sum_{h'\ne0}\rho_p(h')\sum_{p'\in\mathcal P_N,\ p'\mid h'}
              |D_N(h'\alpha/p')|.
\]
For $d=|h'|/p'\le X/N$ use \eqref{fd} on successively doubled widths from $1/N$ to $1/2$. Since $|F|\le2|F_d|$ on $\mathcal U$,
\[
 \int_{\mathcal U} |F|^2 |D_N(d\alpha)|\,d\alpha
       \ll XL^{C_0}\big(\log(2N)+NX^{-s_0}\big).
\]
Each nonzero difference has $O(L)$ prime divisors. After summation over blocks the integral of $|F|^2$ on the union of the bad sets is
$\ll XL^{2C_0+2}\nu_0^{-1}(2L^{-D_0}+X^{-s_0})=o(XL^{-5})$.
On the complement each $T_j$ has norm $\ll\sqrt X L^{-8C_0-10}$, leaving $\ll\sqrt X L^{-6C_0-10}$ after the two summation costs. This proves \eqref{minimum} and \eqref{tr} subject to Lemma~\ref{lem:disp}.
\section{Proof of the exceptional-set estimate}\label{sec:kontrola}
We collect the dependencies to make clear which part of the proof concerns the size of the set and which part concerns the kernel.

\subsection{External inputs and scope}\label{sec:zeros}
The passage from prime distributions in arithmetic progressions to
the density model uses \prior{C.1 and P.1}. The following two inputs apply
to every Dirichlet character, including imprimitive characters and
the modulus one.
\begin{enumerate}
\item $L(z,\chi)\ne0$ when $\Re z>1/2$, except at $z=1$ for the
principal character.
\item If $0<\Re z<1$ and $L(z,\chi)=0$, then $\Re z=1/2$.
\end{enumerate}
The first statement includes the line $\Re z=1$.
A result formulated only for the open strip would not by itself
give that endpoint. These are precisely the scopes of statements
3 and 4 in \cite{MIT}. Sutherland reports the formal checks for both statements. We use them in the same way as \prior{P.1}. Readers may also take these two statements as explicit premises for the arithmetic argument.

We use no corresponding assertion for higher-degree automorphic
$L$-functions. The spectral estimates use $|\Im t_i|\le7/64$ and
$|\lambda_f(n)|\le \tau_{\rm div}(n)n^{7/64}$ from \DL, Section~2,
as well as the basis comparisons there. In particular we do not
set all Maass parameters $\beta_i$ to zero.

\subsection{Combining the estimates}
\begin{proof}[Proof of Theorem~\ref{theorem}]
\emph{The kernel.} In Section~\ref{sec:komp} we specify a finite subdivision of factorization space and a set of coefficients. Lemma~\ref{lemma:inv} expresses the ordinary columns using admissible tests. Lemma~\ref{lemma:sign} and the row inequalities prove $K\le P\otimes P$ on every pair. The integral bounds prove \eqref{pos}.

\emph{The arithmetic estimate.} Section~\ref{sec:transfer} reduces \eqref{tr} to controlling \eqref{disp} on \eqref{region} with $v\le0.307$. We split the set into intervals and retain the distribution of differences within them. After two Poisson summations and Kuznetsov, three spectral factors remain in \eqref{spectral-target}. The multiplier $\Lambda_i$ depends on those differences. The other two factors, $B_i$ and $D_i$, are estimated jointly.

Lemma~\ref{lem:level} supplies the estimate used in \eqref{fac54}--\eqref{fac56}. Removing the two axes gives \eqref{prod}. Applying Cauchy's inequality to the product and the multiplier as in \eqref{csfinal}, with \eqref{mult}, gives a main term and two tails. Their exponents are strictly negative by \eqref{C1res} and \eqref{C2res}. After summing the blocks, this proves Lemma~\ref{lem:disp} and hence \eqref{tr} in both orders.

\emph{The count.} Proposition~\ref{cor:end} now applies, giving \eqref{main} without a prior bound on $E(Y)$.
\end{proof}

\point{What requires verification.}
The weighted estimates in Lemmas~\ref{lem:level} and~\ref{lem:prod} are taken from the Goldbach argument in \cite{HG}. Dai and Li supply the underlying formulas and unweighted estimates. The finite computation tests the comparison, the integral and the final inequalities between powers. It cannot certify the spectral estimates or the uniform passage from the integral to an arithmetic set.
\clearpage
\section{Dispersion with the distribution of shifts}\label{sec:dysp}

\begin{lemma}\label{lem:disp}
Assume \eqref{region}, $v\le0.307$, $R=X^u$, $V=X^v$. Let $|b_r|,|c_s|\le1$, with $c_s$ supported on squarefree $s$ having no prime factor $<X^{c_*}$. Put
\[
  T(\alpha)=\sum_{r\sim R,\ s\sim V}\sum_{k\ge1}
    b_r c_s\psi(rsk/X)e(rsk\alpha),
\]
where $\psi$ is smooth and supported in a fixed compact subinterval of $(0,\infty)$, with $\|\psi^{(j)}\|_\infty\ll_j X^{j\omega_0}$. Take $\A\subset[X,2X]\cap\Z$, $m=|\A|\ge X^a$ and $p=\ind_\A/m$. For every fixed $0<\rho_1<\xi/100$ there are $\omega_0,\delta_0>0$ such that
\begin{equation}\label{disp}
  \int_{\{|\wh p|\ge\eta,\ \mathcal H\ge X^{\rho_1}\}}
      |T(\alpha)|^2\,d\alpha\ \ll\ \eta^{-2}X^{1-\delta_0}
       \qquad(0<\eta\le1).
\end{equation}
The constants are uniform on \eqref{region} with $v\le0.307$.
\end{lemma}
The steps up to \eqref{spectral-target} adapt Appendices~R.2--R.5 and W.2. We give the details to specify the new shift length and which weights must be common. The proof of the lemma ends in Section~\ref{sec:pot}.

\subsection{The weights and the zero frequency}
Set
\begin{equation}\label{taur}
 \tau=\max\left(\xi,\min\left(\frac{4v-b}3-\frac{\xi}2,\ a-\xi\right)\right),
 \quad r_*=b+\tau,\quad \delta=1-r_*=a-\tau.
\end{equation}
Then $\tau,\delta\ge\xi$. Here we do not impose $4v\ge b+3\tau$. We will take $0<\nu,\kappa\ll\rho_1$ with $2\omega_0<\kappa$ and $4\kappa<\delta$, subject to final restrictions after the exponent calculation.

Divide $[X,2X]$ into consecutive blocks of length $\lfloor X^{r_*}\rfloor$, possibly with a shorter last block. For the nonempty intersections $\A_i$ with $\A$ put
\[
 \mathcal W(\alpha)=\frac1m\sum_i\frac{|\wh{\ind_{\A_i}}(\alpha)|^2}{|\A_i|}
                 =\sum_f w_f e(-f\alpha)\ge|\wh p(\alpha)|^2.
\]
Indeed $\wh p=\sum_i(|\A_i|/m)\wh{\ind_{\A_i}}/|\A_i|$ and the squared modulus is convex. More explicitly, $w_f=m^{-1}\sum_i|\A_i|^{-1}\#\{(h,h')\in\A_i^2:h'-h=f\}$. The $w_f$ are nonnegative, even in $f$, sum to one and vanish for $|f|>X^{r_*}$. Each point in a block has at most one partner at a given shift. Hence
\[
  0\le w_f\le w_0=\#\{i:\A_i\ne\varnothing\}/m\ll X^{1-r_*-a}=X^{-\tau}.
\]

This trade-off fixes the length of the shifts. Shorter blocks decrease their range but may increase the diagonal weight $w_0$. We carry both bounds through the spectral calculation.

Let $D=RV$ and $\gamma_d=\sum_{rs=d}b_rc_s$ with the original ranges. Then $\gamma_d\prec1$. In $\int\mathcal W|T|^2$ the shift $f=0$ costs $\prec X^{1-\tau}$. For $f\ne0$ solve $d_1k_1-d_2k_2=f$. The common divisor $g=(d_1,d_2)$ divides $f$. The contribution from $g>X^\nu$ is $\prec X^{1-\nu}$ since the first product is divisible by $g$ and determines the second. For $g\le X^\nu$ put $d'_i=d_i/g$, $x=X/g$, $F_0=f/g$, $\Psi_f(y)=\psi(y)\overline{\psi(y-f/X)}$. Poisson summation in $k_1$ on the progression $F_0\overline{d'_1}\bmod d'_2$ gives, apart from $\gamma_{d_1}\overline{\gamma_{d_2}}$,
\begin{equation}\label{pois1}
 \frac{x}{d'_1d'_2}\sum_{j\in\Z}
   \wh\Psi_f\!\left(\frac{jx}{d'_1d'_2}\right)
   e\left(\frac{jF_0\overline{d'_1}}{d'_2}\right).
\end{equation}
A bar on an integer in a phase denotes modular inversion.

For $j=0$ reinstate larger $g$ at cost $\prec X^{1-\nu}$. For a given divisor $g$ of $f$ there are $O((D/g)^2)$ pairs of multiples of $g$ with weight $O(Xg/D^2)$ before coefficients. The identity $\sum_{q\mid g} c_q(f)=g\ind_{g\mid f}$ gives the contribution
\[
 X\wh\Psi_f(0)\sum_{q\ge1}c_q(f)|H_q|^2,\qquad
 H_q=\sum_{q\mid d}\gamma_d/d\prec q^{-1}.
\]
The tail $q>X^\nu$ for $f\ne0$ costs $\prec X^{1-\nu}$ by $|c_q(f)|\le\sum_{e\mid(q,f)}e$. For $q\le X^\nu$ reinstating $f=0$ costs $\prec X^{1-\tau}$ after multiplication by $w_0$.

The completed expression equals the integral of $\mathcal W|T|^2$ over the disjoint arcs $\alpha=l/q+\beta$, $(l,q)=1$, $q\le X^\nu$, $|\beta|\le X^{-1+\rho_1/2}$, up to an error smaller than any fixed negative power of $X$. Indeed, Poisson summation in $k$ on these arcs gives $T=XH_q\wh\psi(-X\beta)+O_B(X^{-B})$. Other frequencies have transform argument $\gg X/(Dq)$ with spacing $X/d$. Decay permits extension of the main $\beta$ integral to the real line. Plancherel recovers $X\wh\Psi_f(0)$ and summation over $l$ recovers $c_q(f)$. Rational spacing gives $\mathcal H<X^{\rho_1}$ on the arcs. By nonnegativity of $\mathcal W|T|^2$ we may subtract their integral. Thus if $\mathcal P(f)$ denotes the terms $j\ne0$ of \eqref{pois1}, with all coefficients and $g\le X^\nu$, it suffices for \eqref{disp} to prove
\begin{equation}\label{Pneed}
 \sum_{f\ne0}w_f|\mathcal P(f)|\ll X^{1-\delta_2}
 \quad\text{for some }\delta_2>0 .
\end{equation}

\subsection{The dispersion square}
For $d_2=rs$ omit $(s,f)>1$ only after subtracting the arcs. Each $p'\mid f$ dividing $s$ satisfies $p'\ge X^{c_*}$. Before separating frequencies, the product $d_2k_2$ is a multiple of $p'$ and determines $d_1k_1$. Omitted terms cost $\prec X^{1-c_*}$. In $j=0$ alone, for fixed $g\le X^\nu$ there are $O(D/g)$ choices of $d_1$ and $O(D/p')$ choices of $d_2$, with the same weight $O(Xg/D^2)$. Subtraction gives the desired error for $j\ne0$.

Fix $g\le X^\nu$ and the sign of $f$. Now $g\mid r$. After $r\gets r/g,\ d\gets d_1/g$ put
\[
 P_1=R/g,\quad H=P_1 V,\quad
 J_1=\lfloor X^\kappa H^2/x\rfloor,\quad j_*=2u+2v-1.
\]
We have $J_1=X^{j_*+O(\kappa+\nu)}$, $1\ll J_1\ll V X^{-\xi/2}$ for sufficiently small parameters. Truncate smoothly to $0<|j|\le J_1$ by a factor $\chi_0(j/J_1)$ equal to one for $|j|\le J_1/2$. By decay of $\wh\Psi_f$ and $\omega_0<\kappa/2$ the error is smaller than any fixed negative power of $X$.

In variables $z=d/H$, $w=r/P_1$, $v'=s/V$ define
\[
 A_{s,j}(z,w;f)=\frac{\chi_0(j/J_1)}{zwv'}
   \wh\Psi_f\left(\frac{jx}{H^2zwv'}\right).
\]
Cauchy's inequality over $d,r$, with squared sum of the outside coefficients $\prec HP_1$, gives a bound
$\prec x\,\Sigma(f)^{1/2}/(P_1 V^{3/2})$, where
\[
 \Sigma(f)=\sum_{d,r\ge1}\chi(z,w)
    \left|\sum_{\substack{s\sim V,\ (s,f)=1\\(d,rs)=1,\ 0<|j|\le J_1}}
           \overline{c_s}A_{s,j}(z,w;f)e\left(\frac{jF_0\bar d}{rs}\right)\right|^2 .
\]
Here $\chi\ge0$ is smooth with compact support in the positive quadrant and at least one on the initial rectangle. A second Cauchy inequality with $\sum w_f=1$ reduces \eqref{Pneed} to a power saving in
\begin{equation}\label{sig}
 \frac{1}{P_1^2 V^3}\sum_{\substack{g\mid f,\ f\ne0\\\text{fixed sign}}}w_f\,\Sigma(f) .
\end{equation}
Summation over $g$ in $x=X/g$ costs only a logarithm. Expand the square in \eqref{sig}, retaining the sum over shifts.

Let $g_0=(s,s')\asymp G$, $s=g_0l_1,s'=g_0l_2$, $U=V/G$, $Q=g_0l_1l_2\asymp Z=V^2/G$. Use a separate block $G=1$ for $g_0=1$, and otherwise $G\gg X^{c_*}$. The level $Q$ is squarefree and $(Q,f)=1$. Take $U\ge1$ up to constants on the last block. As $[rs,rs']=rQ$, the phase difference is $F_0 n\bar d/(rQ)$ with $n=l_2j-l_1j'$. For $n=0$, $(j,j')=b'(l_1,l_2)$ with $b'\ne0$. There are $O(GU^2 J_1/U)=O(VJ_1)$ such tuples per block. The normalized cost is $\prec J_1/V$.
\subsection{Common weights and the second Poisson formula}
Now take $n\ne0$, fixing the sign and if necessary reversing both $j,j'$ to use $n>0$. In the product of amplitudes separate $\log z,\log w$ and $|f|/X^{r_*}$ by Fourier inversion with smooth cutoffs. Derivatives of order $b'$ cost $O_{b'}(X^{b'\kappa})$ because $|j|x/H^2\ll X^\kappa$ and the original dependence of the amplitudes on $f$ occurs only through $\Psi_f$. Repeated integration by parts truncates all three frequencies to $X^{2\kappa}$ with negligible error. On the original support insert cutoffs equal to one, with separate factors in $z,w$. The common exterior weight is now $\Phi(d/H)\Psi(r/P_1)$, with derivative cost $X^{2b'\kappa}$.

Keep the three defining integrals for the Fourier coefficient on a set of bounded measure. At fixed integration variables the two factors indexed by $s,j$ and $s',j'$ separate. Separate also $s/V$ and $s'/V$ from $j/J_1$ and $j'/J_1$, inserting a fixed smooth cutoff in the first variable of each pair. Two further derivatives give an integrable majorant in each frequency at cost $O(X^{2\kappa})$. Derivatives of order $b'$ in $j/J_1$ cost an additional $O_{b'}(X^{b'\kappa})$, including at zero. Thus apart from factors depending on $s,s'$ and a shift phase, we obtain
\begin{equation}\label{cv}
 c_n=\sum_{\substack{l_2 j-l_1 j'=n\\j j'\ne0}}
     \psi_1(j/J_1)\psi_2(j'/J_1).
\end{equation}
The functions $\psi_i$ are common to every triple $g_0,l_1,l_2$. They need not vanish next to zero. No condition on $\A$ occurs inside $c_n$. At fixed $n$, solutions differ by multiples of $(l_1,l_2)$, hence $|c_n|\precsim D_*:=\max(1,J_1/U)$.

Poisson summation in $d$ modulo $Qr$ gives, with $A_0=|f|/g$ and the appropriate sign,
\[
 H\sum_{n>0} c_n\sum_{m'\in\Z}\sum_{r\ge1}
   \frac{\Psi(r/P_1)}{Qr}
      \wh\Phi\left(\frac{m'H}{Qr}\right)S(m',\pm A_0n\mathbin{;}Qr),
\]
where $S(\cdot,\cdot\mathbin{;}c)$ denotes the classical Kloosterman sum. The term $m'=0$ is a Ramanujan sum. Summed over $r,Q,n$ it costs $\precsim H D_* UJ_1$, since $\sum_{q\asymp Q'}(q,k)\prec Q'$ for $0<|k|\le X^{O(1)}$, with only divisor multiplicity in a given level. After division by $P_1^2 V^3$ its cost is $\precsim 1/P_1$. As $Qr/H\asymp U$, decay of $\wh\Phi$ leaves $0<|m'|\ll X^{3\kappa}U$.

Use smooth dyadic partitions $\abs{m'}\asymp M$, $n\asymp N$. Blocks include the index one, with cutoffs supported in a compact subinterval of the positive half-line. Then
\[
 1\ll M\ll X^{3\kappa}U,\qquad 1\ll N\ll J_1 U.
\]
At level $Q$ apply Kuznetsov from Kloosterman sums to the spectrum at the pair of cusps $(\infty,\infty)$, with the conventions of \DL, (9), and Appendix~R.5. There is no additional diagonal in this direction. Opposite signs give no holomorphic spectrum. Use the coefficients $\rho_i(n)$ denoted $r_i(n)$ in \DL, Section~2. For Maass forms the normalization divides by $\sqrt{\cosh(\pi t_i^{\rm sp})}$, and for holomorphic weight $k$ it includes $\sqrt{\Gamma(k)}(4\pi n)^{-(k-1)/2}$. Put $\beta_i=|\Im t_i^{\rm sp}|$ for Maass forms and zero otherwise. We use $2\beta_i\le\vartheta$.

\subsection{Extracting the common multiplier}
Since $(A_0,Q)=1$, the Hecke relation and Möbius inversion give, also on oldforms,
\[
 \rho_i(\pm A_0 n)=\sum_{d\mid(A_0,n)}\mu_{\rm M}(d)
                    \lambda_i(A_0/d)\rho_i(\pm n/d).
\]
The symbol $d$ now denotes the divisor in this sum. Put $A_0=d l$, $A\le l<2A$. We have $(gd,Q)=1$, $(l,Q)=1$ and $dA\le X^{r_*}/g$. Define
\[
 m_d(A)=\sum_{A\le l<2A}w_{\pm gdl}\le1,\qquad
 \sum_{d,A}m_d(A)\prec1 .
\]
The second bound follows by counting divisors of each shift. Throughout these formulas the sign is fixed.

To separate the transform from its three indices put
\[
 x_1=|m'|/M,\quad x_2=n/N,\quad x_3=l/A,\quad
 p_0=\sqrt{x_1x_2x_3},\qquad \Delta=\frac{4\pi\sqrt{dAMN}}{QP_1}
\]
so the Bessel argument is $\Delta y$ with $y=p_0P_1/r$. We have $\Delta^2\ll X^{4\kappa-\delta}$ since $M N\ll X^{3\kappa}U^2J_1$, $Q\asymp VU$ and $J_1\le X^\kappa P_1^2 V^2/x$. Including cutoffs localizing the $x_i$, the geometric test is
\[
 \prod_{i=1}^3\chi_i(x_i)\ \Psi(p_0/y)\,
       \wh\Phi\!\left(\pm\frac{MH}{QP_1}\frac{x_1 y}{p_0}\right).
\]
It is supported at $y\asymp1$. Derivatives of order $b'$ in the four variables cost $O_{b'}(X^{3b'\kappa})$ since $MH/(QP_1)\ll X^{3\kappa}$. Keep the dyadic cutoffs on $m',n$ on the respective vectors. Transforming in the three $x_i$ attaches separate phases to the vectors with the same real frequencies for all levels. The transform itself may depend on $Q$ and the spectral parameters.

Two integrations by parts in each variable and two logarithmic derivatives in $y$ give the integrable majorant $O(X^{24\kappa})\prod_{i=1}^3(1+\zeta_i^2)^{-1}$. By the small-argument estimates in R.5 and at the end of Appendix~R, either sign costs at most $(1+|\log\Delta|)\Delta^{-2\beta_i}$ in addition. Further derivatives permit truncation of frequencies and spectral heights at $C X^{10\kappa}$ as in W.2. Each extra derivative costs $X^{3\kappa}$ and gains $X^{-10\kappa}$ at the frequency cutoff. For a large spectral parameter the Bessel operator gains two powers of the height for two test derivatives. The spectral norms grow at most polynomially by \DL, (15). The remaining index sets have polynomial size. Thus any fixed negative power is attainable in the truncation error. Retained integrals and smoothness norms cost $X^{O(\kappa)}$.

For fixed parameters the remaining vectors are, up to complex conjugation,
\begin{align*}
 B_i&=\sum_{m'>0}\Psi_1(m'/M)\rho_i(m'),\\
 D_i&=\sum_{n>0,\ d\mid n}\Phi_1(n/N)c_n\rho_i(\pm n/d),\\
 \Lambda_i&=\sum_{\substack{A\le l<2A\\(l,Q)=1}}b_l\lambda_i(l),
      \qquad |b_l|\le w_{\pm gdl}.
\end{align*}
In particular $\Phi_1,\Psi_1$ are independent of $g_0,l_1,l_2$. The phases depending on the shift are in $b_l$. The coprimality restrictions are explicit. No triangle inequality in $n$ has been used. Since $H/(P_1^2 V^3)=1/(P_1 V^2)$, it now suffices to save a power after summation over $d,A$ in
\begin{equation}\label{spectral-target}
 \frac1{P_1 V^2}\sum_{g_0,l_1,l_2}\ \sum_i
      \abs{B_iD_i\Lambda_i}\ \Delta^{-2\beta_i}.
\end{equation}
On the continuous spectrum the sum denotes integration and summation over inducing cusps. The value of $g$ and sign of the shift are fixed at this stage.

\subsection{The continuous spectrum and the multiplier norm}
At squarefree $Q$ the only primitive continuous conductor in \DL, (10)--(11), is one. For coefficients of modulus $\precsim1$ on an interval of scale and length $T'$, the squared spectral norm is
\[
 \precsim Q^{-1}\sum_{\sigma\mid Q}\sigma(T'/\sigma)^2\prec (T')^2/Q,
\]
omitting empty intervals. Here we used $|\lambda_{1,t}(n)|\le\tau_{\rm div}(n)$ with $\tau_{\rm div}$ the divisor function. Apply this to $B_i,D_i$ at length $T'=M,N/d$ respectively, with an extra $D_*^2$ for the second. Since $|\Lambda_i|\precsim m_d(A)$, Cauchy's inequality and summation over levels bound this part of \eqref{spectral-target} by $\precsim D_*MN m_d(A)/(dP_1 V^2)\precsim (J_1/P_1)m_d(A)/d$. Here $D_*\ll G$. We have $j_*<u-\xi$, which suffices after summation.

For the two cuspidal families, $Y\ge1$ of at most polynomial growth and $m_0=m_d(A)$, we claim
\begin{equation}\label{mult}
 \sum_{g_0,l_1,l_2}\sum_{i\in\cusp} Y^{2\beta_i}|\Lambda_i|^2
  \precsim Z^2\left\{\min(m_0^2,m_0X^{-\tau})
                       +\frac{\sqrt{YA}}Z m_0^2\right\}.
\end{equation}
At a fixed level, Appendix~W, (W.1), at index $1$ bounds the Maass sum with an additional factor $|\rho_i(1)|^2$ by $\precsim \sum|b_l|^2+Q^{-1}\sqrt{YA}(\sum|b_l|)^2$.

For holomorphic forms the same bound holds with $\beta_i=0$. For $A=1$ the only index is $l=1$ and \DL, (15), suffices. Otherwise both indices exceed one and \cite{Pet}, (2.17), applies. The bound $|J_{k-1}(x)|\ll\min(1,x)$ for even $k\ge2$ follows from the power series at zero and the integral representation for integer order. Since $(l,Q)=1$, Weil's bound and $\sum_{r\le R}(l,r)\le R\tau_{\rm div}(l)$ give for each pair $l,l'$
\[
 \sum_{r\ge1}\frac{\tau_{\rm div}(Qr)\sqrt{(l,Qr)}}{\sqrt{Qr}}
       \min(1,8\pi A/(Qr))\prec \sqrt A/Q .
\]
Indeed a block $r\asymp R$ contributes $\ll_\eps (X R)^\eps \sqrt{R/Q}\min(1,A/(QR))$. If $A<Q$ there is already decay at the first block. Summation over weights and normalization cost at most $X^{O(\kappa)}$. Since $Y\ge1$ this suffices.

For a primitive form of level $l'\mid Q$ the multiplier and $\beta_i$ are identical throughout its oldspace. In the basis of \DL, (14), the undilated vector satisfies $|\rho_i(1)|^2\gg Q^{-1}X^{-O(\kappa)-\eps}$ by Lemma~2.1 there and the group index formula. Keeping this vector and removing the weight costs at most $Q X^{O(\kappa)+\eps}$, including the number of dilates. Apply this separately in each class. Each level has $\prec1$ representations, there are $O(Z)$ levels, and $\sum|b_l|^2\le\min(m_0^2,m_0w_0)$. This proves \eqref{mult}.
\section{A weighted change of level}\label{sec:poziom}

In this section use local length variables corresponding to Section~4 of \cite{DL}. In particular $U,V,R,\mathcal J$ need not be the lengths in Section~\ref{sec:dysp}. Let $L_1\ge1$ and $C\mid L_1$, with $C$ squarefree and $(C,L_1/C)=1$. For a unit $\alpha$ modulo $C$, $|\zeta_j|\le1$ and smooth functions with fixed compact supports on the positive half-line, put
\[
 b_n=\ind_{(n,C)=1}\Phi(n/V)
           \sum_{\substack{1\le j\le\mathcal J\\(j,C)=1}}
            \zeta_j e(\alpha\bar j n/C).
\]
The phase is trivial when $C=1$. The coefficients and functions are independent of the level variable $s$. Define
\[
 Q_0=L_1R,\quad X_0=UV/Q_0,\quad
 D=\max(1,\sqrt R/C^{1/4}),\qquad B_p=\frac{R(C+\mathcal J)}V,
\]
\begin{equation}\label{minus}
 B_-=1+\frac{C^{3/4}}{\sqrt R}+\frac{\mathcal J}{\sqrt C}
       +\frac{R+C+\sqrt R\,\mathcal J}U+
       \frac{R\mathcal J}{C^2}(1+C/U).
\end{equation}
The expression in \DL, (29), is $B_-+B_p$. Keeping the square root on $R$ in the numerator over $U$ is important in the later summation.

\begin{lemma}\label{lem:level}
Let $U,V,R,\mathcal J\gg1$, $T_0,\Gamma\ge1$ and $q=L_1s$. For primitive cusp forms of level $l\mid q$ with trivial character, including Maass forms of $|t_f|\le T_0$ and holomorphic forms of even weight $2\le k\le T_0$, we have
\begin{align}
 &\sum_{s\sim R}\frac1q\sum_{l\mid q}\sum_{f\ {\rm new}(l)}
 \Gamma^{2\beta_f}\left|
      \sum_m\psi(m/U)\lambda_f(m)\ \sum_n b_n\lambda_f(n)\right|^2
 \nonumber\\
 &\hspace{12mm}\prec T_0^{O(1)}\left(RU\|b\|_2^2+
                  X_0 UV\mathcal J B'_\Gamma\right),\label{lev}\\
 &B'_\Gamma=\Gamma^{5/2}B_-+
     \left(1+\frac{\Gamma^{1/2}}D+\frac{\Gamma^{3/2}}R\right) B_p .
       \label{bl}
\end{align}
Lengths and $\Gamma$ are polynomially bounded in the main parameter $X$. The constant in \eqref{lev} may depend polynomially on smoothness parameters. The powers of $T_0$ and of the smoothness parameters are fixed independently of the small loss $X^\eps$.
\end{lemma}

\textbf{Changes needed.} The left side of \DL, (30), uses only Maass forms and does not include the extra weight. All families occur on the return in (34) there. We modify the initial transform, track finer dependencies in the proof of (34) and separate one occurrence of $B_p$ on the continuous spectrum. We prove the lemma in the remainder of this section.

\subsection{A single Fourier index}
We first bound
\begin{equation}\label{joint}
 \sum_{s\sim R}\sum_{i\in\cusp(q)}
      \Gamma^{2\beta_i}\left|\sum_{m,n}\psi(m/U)b_n\rho_i(mn)\right|^2
\end{equation}
by the right side of \eqref{lev}, using a full cuspidal basis up to the stated height. For each primitive form, retain the undilated vector as in the proof of \eqref{mult}. This gives the comparison \DL, (12), in both families, since the weight is constant on an oldspace. To pass to the product of the two eigenvalue sums use
\[
 \lambda_f(m)\lambda_f(n)=\sum_{\substack{h'\mid(m,n)\\(h',l)=1}}
                                 \lambda_f(mn/(h')^2)
\]
and Minkowski's inequality in $h'$. For fixed $h'$ we can drop the extra restriction on $l$ after taking the square. The lengths become $U/h',V/h'$ and $b_{h'n}$ vanishes if $(h',C)>1$. Otherwise $\alpha h'$ is still a unit. For the diagonal we have
\[
 \left(\sum_{h'\ll V}\|b_{h'\cdot}\|_2/\sqrt{h'}\right)^2
    \ll \log(2+V)\sum_n\tau_{\rm div}(n)|b_n|^2\prec\|b\|_2^2 .
\]
For the remaining term sum the square roots using $\sum (h')^{-3/2}<\infty$, since $B'_\Gamma(U/h',V/h')\le h'B'_\Gamma(U,V)$. It therefore suffices to bound \eqref{joint}.

\subsection{A positive test in both families}
In the spectral formula \cite{Young}, (10.1), divided by $2\pi$, take
\begin{equation}\label{test}
 H_\Gamma(t)=e^{-t^2/T_0^2}
       \big[1+(t^2+1/4)(3+2\cos(2t\log\Gamma))\big].
\end{equation}
This is even, entire and rapidly decreasing in any fixed strip. Admissibility without vanishing at $i/2$ also follows from \cite{Hum}, Theorem~2.3. On the real line the bracket is at least one. At $t=i\beta$, $0\le\beta\le7/64$, it exceeds $\Gamma^{2\beta}/5$ since $1/4-(7/64)^2>1/5$. Majorize the $s/R$ range by a nonnegative smooth function compactly supported on the positive half-line. The continuous spectrum contributes nonnegatively to this first formula.

In the normalization of \DL, Young's coefficient is $\sqrt\pi\,\rho_i(n)$. Thus division by $2\pi$ gives the weight $H_\Gamma/2$ on the Maass spectrum. Add the Petersson formula from \cite{Pet}, (2.12), (2.16)--(2.17), multiplied by $(k-1)a_k/(2\pi^2)$ for every even $2\le k\le K$, where $K$ is the least even integer at least $\max(2,T_0)$ and
\[
 a_2=e^{1/(4T_0^2)},\qquad a_k=1\quad (k\ge4).
\]
The normalized holomorphic coefficient of \DL\ is $\sqrt{k-1}$ times the Petersson coefficient. The resulting positive weights dominate \eqref{joint} up to an absolute factor. The diagonal $mn=m'n'$ costs $\prec T_0^{O(1)}RU\|b\|_2^2$ by the divisor bound for the index. On the real line $H_\Gamma$ is bounded by a fixed polynomial times a Gaussian, and the $a_k$ are bounded independently of $\Gamma$.

If $mn=1$ occurs in the support, $U,V\asymp1$. For the entire holomorphic part of such a block use \DL, (15), directly with Cauchy's inequality on the decompositions of the index. For Maass forms subtract $e^{-t^2/T_0^2}$ from \eqref{test}. The remaining bracket still dominates the desired weight up to an absolute factor. In this case omit Petersson, and the test vanishes at $-i/2$. This avoids using \cite{Pet} outside its stated range.

For the remaining blocks the geometric kernel is
\begin{equation}\label{Bess}
 \K_\Gamma(z)=\frac{i}{\pi}\int_{\R}
        \frac{tH_\Gamma(t)}{\cosh(\pi t)}J_{2it}(z)\,dt+
       \sum_{\substack{2\le k\le K\\2\mid k}}
          \frac{k-1}{\pi}i^k a_k J_{k-1}(z).
\end{equation}
Move the line to $\Im t=-4/3$. The only pole is $t=-i/2$, and $\pi\sinh(-i\pi/2)=-i\pi$. The residue of the integrand before the factor $i/\pi$ is $a_2J_1(z)/(2\pi)$. Closing downwards and including $i/\pi$ gives $+a_2J_1(z)/\pi$. The term $k=2$ cancels it exactly. The higher weights start with $J_3$. This cancellation takes place in the geometric kernel. The spectral diagonal has been retained.

\subsection{The return transform}
Write $\partial=z\,d/dz$. For $z\asymp Z_1\le1$ and each fixed $j$,
\begin{equation}\label{KS}
 |\partial^j\K_\Gamma(z)|
     \ll_j T_0^{O_j(1)}\min(1,(\Gamma Z_1)^{8/3}).
\end{equation}
The first bound follows from the Bessel series on the real line. For the second, shift the contour. The cosine costs $O(\Gamma^{8/3})$ while the leading term at order $8/3+2i\Re t$ supplies $z^{8/3}$. After extracting $(z/2)^\nu/\Gamma_{\rm E}(1+\nu)$ from $J_\nu(z)$ the other denominators include $j'!\prod_{l=1}^{j'}(\nu+l)$ with $|\nu+l|\ge l$. Differentiation costs only powers of $|\nu|+2j'$. Stirling's formula and $\cosh(\pi t)$ balance the exponential growth. The Gaussian permits integration and makes the sides of the contour negligible. The surviving Petersson terms are $O_{T_0}(z^3)$ with polynomial dependence on $T_0$. Here $\Gamma_{\rm E}$ denotes Euler's gamma function.

After inserting a smooth cutoff $W(z/Z_1)$ the following bounds suffice for the reverse Kuznetsov transform on a height block $T\ge1$, for every $A'>0$, up to $T_0^{O_{A'}(1)}$ and fixed powers of smoothness parameters,
\begin{equation}\label{ret}
 \begin{cases}
 Z_1^{-1}(1+T^2/Z_1)^{-A'},& Z_1\ge1,\\
 Z_1^{-1/2}\min(1,(\Gamma Z_1)^{8/3})(1+T^2)^{-A'},& Z_1<1.
 \end{cases}
\end{equation}
\emph{On the continuous spectrum we can replace $Z_1^{-1/2}$ in the second line by $1+|\log Z_1|$.} Indeed apply \DL, (18), at a real spectral parameter. For $|t|\le1$, using the series and differentiating in the order between $-2it$ and $2it$ costs at most $1+|\log Z_1|$, uniformly at $t=0$. For $|t|\ge1$ use Stirling's formula. At bounded height on the exceptional spectrum the series gives $O(Z_1^{-\vartheta}(1+|\log Z_1|))\ll Z_1^{-1/2}$.

Here are details for large $Z_1$ and the decay in $T$. As in \DL, (32), the operator $\partial^2+z^2$ is symmetric for $dz/z$ and acts on a Bessel function by the square of its order. For a solution $F$ of Bessel's equation of order $\nu$, $u=\sqrt z F(z)$ satisfies $u''+p u=0$, $p=1+(1/4-\nu^2)/z^2$. For real or exceptional Maass parameters the energy $|u|^2+|u'|^2/p$ is nondecreasing and has a bounded limit for the normalized Bessel combination. For $J_{k-1}$ with $k-1\le z/2$ use $p\ge3/4$ and the energy $|u'|^2+p|u|^2$. The fixed-order limits follow from \cite{DLMF}. Logarithmic derivatives of order $j$ of the kernel are thus bounded by a constant times $(1+|\nu|+Z_1)^j Z_1^{-1/2}$ in these ranges.

Applying the operator $j$ times to the product of the cutoff and a kernel in \eqref{Bess} gives terms $z^{2a'}\partial^{b'}$, $2a'+b'\le j$, apart from polynomials in the order and derivatives of the cutoff. This follows by induction from $[\partial,z^2]=2z^2$. Treat the integral on the real line, without differentiating $H_\Gamma$ in the spectral variable. For $k-1>z/2$ in \eqref{Bess} we have $Z_1\ll K$. Use $|J_{k-1}|\le1$ and the derivative recurrences. Thus for $Z_1\ge1$ the result after $j$ transfers is $O_j(T_0^{O_j(1)}Z_1^{j-1/2})$. For a holomorphic return weight $\gg Z_1$, one additional integration absorbs the loss of $Z_1^{1/2}$ in the trivial bound for the return kernel. For $Z_1<1$, use \eqref{KS} and the same operator to gain arbitrary decay for $T\gg1$. This proves \eqref{ret}.
\subsection{Two estimates at the changed level}
The geometric modulus is $L_1sd_1$. For fixed $d_1\ge1$ this gives every positive multiple of $q_0=L_1d_1$ once. Here independence of $b_n$ from $s$ is essential. Insert a cutoff at $z\asymp Z_1=X_0/d_1$. Mellin inversion in the smooth majorant of the $s/R$ range separates $m/U,n/V,m'/U,n'/V$. The resulting smooth weights are multiplied by purely imaginary powers with arbitrary decay in the Mellin frequency after integration. As in the passage from \DL, (33) to (34), apply geometric Kuznetsov at level $q_0$ and use $2|xy|\le|x|^2+|y|^2$ on the resulting two polynomials. The level $q_0$ need not be squarefree.

We now isolate the information needed from the proof of \DL, (34). The weight introduced on the initial spectrum does not change any coefficient in that polynomial. Let $T$ denote a height block on the return and put $\omega=T^2/Z_1$. Normalize the squared sum by dividing by $Z_1UV\mathcal J$. After extracting $(C,d_1)$ and smoothness costs, the following bounds suffice, up to $\prec$,
\begin{align}
  & (1+\omega)^2 B_-+
       \left(\frac1D+\frac{\omega}{R}\right)B_p
       &&\text{for the nonpolar part},\label{nopol}\\
  & B_-+B_p &&\text{for poles, on the continuous spectrum only}.
       \label{pol}
\end{align}
The second estimate is after integration in the real spectral parameter and has rapid decay at large $T$. The final combined form of (34) would lose the distinction needed here.

\subsection{The polynomials before the large sieve}
For the two costs in \eqref{nopol} we use only the lemmas of \DL, Sections~2--3. The next steps adapt the proof of \DL, (34), before summation over $d_1$. Fix a primitive level $l\mid q_0$ and $\delta'\mid q_1=q_0/l$. By \DL, (11), we have the factor $\delta'/q_0$ on squared sums. Keep the weight $|b_f|^2=l|\rho_f(1)|^2$ in the notation of \DL. This includes the continuous spectrum.

\textbf{Separating a divisor.}
For $i=v_p(\delta')$, $\lambda=\lambda_f(p)$, $\epsilon_p=\ind_{p\nmid l}$ set $L_p(y)=(1-\lambda y+\epsilon_p y^2)^{-1}$ and $P_i=\sum_{u+v=i}y^uz^v$, with $P_i=0$ for $i<0$. The local series for $\ind_{\delta'\mid mn}\lambda_f(mn/\delta')$ at $p\nmid C$ is
\begin{align*}
 \sum_{u+v\ge i}\lambda_f(p^{u+v-i})y^uz^v
 &=\frac{y^{i+1}L_p(y)-z^{i+1}L_p(z)}{y-z}\\
 &=L_p(y)L_p(z)
 \begin{cases}
 1-\epsilon_p yz,&i=0,\\
 P_i-\lambda yzP_{i-1}+\epsilon_p y^2z^2P_{i-2},&i\ge1 .
 \end{cases}
\end{align*}
This follows by summing a finite geometric series at fixed $u+v$. For $p\mid C$ we have $v=0$. We get $y^iL_p(y)$, which can also be written $y^i L_p(y)L_p(z)(1-\lambda z+\epsilon_p z^2)$.

Primes outside $q_0$ supply one common divisor $H'$ coprime to $q_0$, with coefficient $\mu_{\rm M}(H')$. Split into $H'\asymp D_H$. When $D_H\ge D$, keep $(n,C)=1$. For $D_H<D$ remove this restriction by the second expression at $p\mid C$. Fix a monomial in the remaining polynomial factors. Its exponents in $y,z$ specify $a_1,b_1$ respectively in the indices $a_1H'm,b_1H'n$. The number of choices is $\prec1$ by the divisor bound. Put
\[
 E_1=a_1b_1/\delta',\qquad B_c=(b_1,C),\qquad c=C/B_c .
\]
Denote by $d_0$ the product of those $p\nmid l$ at which a term with $\lambda_f(p)$ was chosen. The squared monomial coefficient is $\prec d_0^\vartheta$, and $\prec1$ on the continuous spectrum. The displayed polynomials give
\[
 \delta'\mid a_1b_1,\qquad B_c\mid E_1,\qquad
 d_0\mid(E_1,b_1,q_1),\qquad (d_0,c)=1 .
\]
Indeed $\lambda_f(p)$ requires one extra power of $p$ in $a_1 b_1$. For $p\mid C$ the full exponent $i$ comes from $a_1$. For $D_H\ge D$ we also have $B_c=1$ and $d_0\mid a_1$.

\textbf{The common polynomial.} Fourier separation in $H'/D_H$ gives
\[
 M=\frac U{a_1D_H},\qquad N=\frac V{b_1D_H},\qquad
 \alpha'=\alpha b_1/B_c,\quad (\alpha',c)=1 ,
\]
\begin{equation}\label{reduced}
 \sum_{\substack{H'\asymp D_H\\(H',q_0)=1}}\eta_{H'}
 \left(\sum_m\Psi_1(m/M)\lambda_f(m)\right)
 \sum_n\Psi_2(n/N)\lambda_f(n)
    \sum_{\substack{j\le\mathcal J\\(j,C)=1}}
         \zeta_j e(\alpha'H'\bar j n/c),
\end{equation}
with the extra condition $(n,C)=1$ in the large-divisor range. Here $|\eta_{H'}|\le1$ after extraction of an integrable majorant. The smooth weights are independent of $f,H',j$, apart from the indicated coefficients and phases. Nonempty sums require $M,N\gg1$. The factor multiplying the squared sum of \eqref{reduced} with weight $|b_f|^2$ is
\begin{equation}\label{pre39}
 \frac{\delta'd_0^\vartheta}{q_0 Z_1 UV\mathcal J},\qquad
      q_0 Z_1=UV/R .
\end{equation}
In both ranges we use
\begin{equation}\label{pairs40}
 \#\{H_1'j_2\equiv H_2'j_1\bmod c\}
       \prec D_H\mathcal J(1+D_H\mathcal J/c).
\end{equation}
Both positive products are $\ll D_H\mathcal J$ and have $\prec1$ decompositions each.

\subsection{Large common divisors}
For $D_H\ge D$ sum over $H',j$ within the second polynomial. The squared coefficient norm satisfies two bounds,
\[
 \prec\min\left\{(N+C)D_H\mathcal J(1+D_H\mathcal J/C),\
        D_H(V/b_1+C)\mathcal J(1+\mathcal J/C)\right\}.
\]
Complete periods and apply \eqref{pairs40} for the first bound. For the other, put
\[
  F(n)=\sum_{(j,C)=1,\ j\le\mathcal J}\zeta_j e(\alpha'\bar j n/C).
\]
Cauchy's inequality in $H'$ gives
\[
 \sum_{n\asymp N}\left|\sum_{H'}\eta_{H'}F(H'n)\right|^2
       \ll D_H\sum_{m\asymp V/b_1}\tau_{\rm div}(m)|F(m)|^2 .
\]
Complete periods in $m$. Since $c=C$ this gives the second bound.

Applying \DL, (20), at infinity yields the factor $(lT^2+MN)M$. Inserting \eqref{pre39} gives
\begin{align*}
 \prec\frac{d_0^\vartheta}{E_1}
       \left(\frac{\omega}{q_1}+\frac R{a_1b_1 D_H^2}\right)
 \min\bigg\{&
   \left(\frac1{D_H}+\frac{b_1 C}V\right)
   \left(1+\frac{D_H\mathcal J}C\right),\\
   &\left(1+\frac{b_1 C}V\right)\left(1+\frac{\mathcal J}C\right)\bigg\}.
\end{align*}
We have $b_1d_0^\vartheta\le E_1q_1$ and $b_1d_0^\vartheta\le E_1a_1b_1$ since $d_0\mid a_1$ and $\delta'\mid q_1$. We can therefore extract $b_1$ from the minimum and bound this expression by
\[
 \prec\left(\omega+\frac R{D_H^2}\right)
 \min\left\{
   \left(\frac1{D_H}+\frac CV\right)
   \left(1+\frac{D_H\mathcal J}C\right),
   \left(1+\frac CV\right)\left(1+\frac{\mathcal J}C\right)
 \right\}.
\]
For $\omega$ take the second expression in the minimum. The part involving $V$ is $\omega B_p/R$, and the rest is $\ll\omega B_-$. For $R/D_H^2$ take the first expression. Then
\[
 \frac{R}{D_H^3}+\frac{R\mathcal J}{D_H^2 C}
       \le\frac{C^{3/4}}{\sqrt R}+\frac{\mathcal J}{\sqrt C},
 \qquad
 \frac{RC}{D_H^2V}+\frac{R\mathcal J}{D_H V}\le\frac{B_p}{D}.
\]
This gives \eqref{nopol}. The separate choices are valid because the multipliers are nonnegative and both are applied to the same minimum.
\subsection{Small common divisors}
For $1\le D_H<D$ we have $D_H<\sqrt R/C^{1/4}$. There is no restriction on $(n,C)$ in \eqref{reduced}. Apply \DL, (21), to both sums. First take the product of the two transformed sums without any residues. Put
\[
  g=(c,l),\quad v_c=c/g,\quad k_c=(g,l/g),\quad
  M^*=\frac{lT^2}M,\qquad N^*=\frac{lv_c cT^2}{k_cN}.
\]
In the first sum the coefficients equal $\lambda_f(|m|)$ up to a common unit scalar for each sign. In the second they are coefficients at cusps of type $g$, of width $w_0=l/(gk_c)$.

\textbf{Compatible cusp coordinates.}
For $A\equiv\alpha'H'\bar j\bmod c$ choose a matrix with first column $(A,c)^t$ and bottom right entry $D_A\equiv\bar A\bmod c$. As $(c,l/g)=k_c$, for each fixed class of $D_A\bmod k_c$ we may prescribe a common residue of $D_A$ modulo $l/g$. In one class two such matrices differ by left multiplication by an element of $\Gamma_0(l)$, since the bottom left entry of one times the inverse of the other is $c(D_B-D_A)$. Distinct classes give distinct cusps. Indeed an integral right translation changes $D_A$ by a multiple of $c$ and the divisibility by $l$ forces the same class modulo $k_c$. Hence the Fourier coefficients are common within a class.

Frequency differences for $-D_A/(cw_0)$ within one class are integral multiples of $k_c/c$. Equality modulo one forces $D_A\equiv D_B\bmod c$ and hence $A\equiv B\bmod c$. On any block $|n|\asymp N_1$ complete periods of length $c/k_c$ within each class and sum the results. Each pair of equal numerators occurs in one class. Thus by \eqref{pairs40} the total squared norm of the phase coefficients is
\[
 \prec (N_1+c/k_c)D_H\mathcal J(1+D_H\mathcal J/c).
\]
There is no second factor for the number of classes.

\textbf{Short dual ranges.}
Separate the smooth weights by Fourier inversion at lengths $M_1=\rho_1'M^*$ and $N_1=\rho_2'N^*$. Before restoring the weights, \DL, (20), gives
\[
 \prec k_c(lT^2+k_cM_1N_1)M_1(N_1+c/k_c)
                          D_H\mathcal J(1+D_H\mathcal J/c) .
\]
Restoring the weights costs $MN/(M^*N^*)$ and permits replacement of the lengths by $M^*,N^*$. To see this, first suppose $\rho_i'\le1$ and put $r=\rho_1'\rho_2'$, $z=k_c M^*N^*/l$. On the exceptional spectrum $T\asymp1$. The squared weight from \DL, (22), costs $r^{-2\beta_f}$ up to a small loss. The weighted version of (20) allows $\max(1,1/(rz))^{2\beta_f}$. The remaining cost is covered by
\[
 (1+rz)\min(r^{-\vartheta},\max(1,z)^\vartheta)\ll1+z .
\]
For $rz\le1$ use the second entry of the minimum and $\vartheta<1$. For $rz>1$ the first entry gives $O(r^{1-\vartheta}z)$. Off the exceptional spectrum there is no extra cost. When some $\rho_i'>1$, we have arbitrary decay in $\max(1,\rho_1')\max(1,\rho_2')$. For $r\le1$ still use the displayed inequality. For $r>1$ the growth in either length is at most polynomial in this product, as is the loss from the other short length. The separation and summation of tails are as after \DL, (23) and (41). The weight in the original test \eqref{test} does not enter this step.

\textbf{Simplifying the scale.}
The identity $q_0 Z_1=UV/R$ gives
\[
 \frac c{k_c N^*}=\frac{q_1R}{\omega b_1 v_c U D_H},\qquad
 \frac{k_c M^*N^*}{lT^2}
       =\frac{\omega v_c c a_1b_1D_H^2}{q_1 R}.
\]
Together with \eqref{pre39} and $MN/(M^*N^*)$ this gives
\begin{equation}\label{four42}
 \prec \frac{k_c d_0^\vartheta}{E_1q_1D_H}
   \left(1+\frac{D_H\mathcal J}c\right)
   \left(\omega+\frac{q_1R}{b_1v_cUD_H}\right)
   \left(1+\frac{\omega v_c c a_1b_1D_H^2}{q_1R}\right).
\end{equation}
Every prime dividing $k_c$ divides $C$ and has square dividing $l\mid L_1d_1$. Its valuation in $L_1$ is one, so $k_c\mid(C,d_1)$. Also $v_cd_0\mid q_1$ because $v_c\mid q_1$ and $(c,d_0)=1$. For terms without $c$ use $1+D_H\mathcal J/c\le B_c(1+D_H\mathcal J/C)$ and for the others $c+D_H\mathcal J\le C+D_H\mathcal J$. After extracting $k_c(1+\omega)^2(1+D_H\mathcal J/C)$ the four terms in \eqref{four42} have sum bounded by
\begin{align*}
 &\frac{B_c d_0^\vartheta}{E_1 q_1 D_H}
 +\frac{B_c d_0^\vartheta R}{E_1 b_1 v_c U D_H^2}
 +\frac{v_c\delta'd_0^\vartheta D_H C}{q_1^2R}
 +\frac{\delta'd_0^\vartheta C}{b_1 q_1 U}\\
 &\hspace{13mm}\le
 \frac1{D_H}+\frac R{UD_H^2}+\frac{D_H C}R+\frac CU .
\end{align*}
Here we use $B_c\mid E_1$, $d_0\mid(b_1,q_1)$, $v_cd_0\mid q_1$ and $\delta'\mid q_1$. On restoring $1+D_H\mathcal J/C$ use
\[
 D_H C/R\le C^{3/4}/\sqrt R,\qquad
 D_H^2\mathcal J/R\le\mathcal J/\sqrt C,\qquad
 D_H\mathcal J/U\le\sqrt R\,\mathcal J/U .
\]
The rest is $\ll1+(R+C)/U+R\mathcal J/(CU)+\mathcal J/C$. We have obtained \eqref{nopol} with no contribution from $B_p$ in this case.

\subsection{Polar terms}
These arise only on the continuous spectrum at $l=h_c^2$, where $h_c$ is the conductor of the primitive character. For each $H',j$ write the product in \eqref{reduced} as
\[
 S_1S_2=S_1^*S_2^*+\mathcal R_1 S_2+S_1^*\mathcal R_2,
 \qquad S_i^*=S_i-\mathcal R_i .
\]
Here $\mathcal R_i$ denotes the residues in \DL, (21). Splitting the three terms costs a constant after squaring. We have $|b_f|\prec1$ and can remove $d_0^\vartheta$ from \eqref{pre39} since the divisor bound suffices for primitive characters.

By \DL, (24), $\mathcal R_2$ vanishes unless $h_c\mid c$, whence $h_c\mid(C,d_1)$. When $h_c\mid c$ we have $|\mathcal R_2|\prec_A N\sqrt{h_c}T^{-A}/c$ for any $A>0$. By \DL, (25), subtracting a possible pole at $h_c=1$, the squared norm of $S_1^*$ over characters is $\prec M^2+h_cM$. To see this directly, expand $\lambda_{\chi,t}(m)=\sum_{ab=m}\chi(a)\overline{\chi(b)}(b/a)^{it}$ and split $a,b$ into dyadic intervals. Extend the family to all characters. Orthogonality leaves $a_1'b_2'\equiv a_2'b_1'\bmod h_c$, with both products $\ll M$. Each product has $\prec1$ decompositions. Including the number of characters gives the claimed bound. Subtraction is required only for conductor one and costs $\prec M^2$ after squaring.

Summing trivially over $H',j$ and inserting \eqref{pre39} gives for $S_1^*\mathcal R_2$
\[
 \prec\frac{\delta' R}{(UV)^2\mathcal J}D_H^2\mathcal J^2
             (M^2+h_cM)\frac{h_cN^2}{c^2}
       \ll h_c\frac{R\mathcal J}{C^2}(1+C/U).
\]
Indeed $\delta' B_c^2\le a_1 b_1^2$ by $B_c\mid(E_1,b_1)$, and $h_c\le C$. Decay $T^{-A}$ absorbs the cost of integration in $t$.

In $\mathcal R_1 S_2$ the first denominator is one, so $h_c=1$. At fixed $H'$ apply \DL, (27), with $\zeta_j$ set to zero for $(j,C)>1$. For $S_2$ summed with coefficients $\zeta_j$ this gives
\[
 \prec \frac{N\mathcal J}c+T\sqrt{Nc\mathcal J}+T\mathcal J\sqrt N .
\]
For clarity, for $mn\asymp N$, $m\asymp M_0\ll\sqrt N$, $m\le n$, partial summation bounds the $n$ sum by $\ll\min(N/M_0,Tc/K)$ if $|z|\asymp K>0$, where $z\equiv \alpha'H'm\bar j\bmod c$ is a least absolute residue. If $z=0$, then $c\mid m$, giving the first term. For fixed $m$ count the nonzero products $zj\equiv\alpha'H'm\bmod c$, getting $\prec1+K\mathcal J/c$ choices. This gives $\prec N+T\mathcal J M_0$. In the reverse order we get $O(K\mathcal J(1+M_0/c))$ triples and the bound $\ll Tc\mathcal J+T\mathcal J M_0$. Use the smaller of the two bounds and interchange $m,n$ on the other half. This step uses no zero hypothesis.

With $|\mathcal R_1|\prec_A MT^{-A}$, after summing over $H'$ and including \eqref{pre39}, we have
\[
 \prec\frac{\delta' R D_H^2 M^2}{(UV)^2\mathcal J}
  \left(\frac{N^2\mathcal J^2}{c^2}+Nc\mathcal J+N\mathcal J^2\right)
 \ll \frac{R\mathcal J}{C^2}+\frac{R(C+\mathcal J)}V .
\]
We used successively $\delta' B_c^2\le a_1 b_1^2$, $\delta'\le a_1 b_1$ and $D_H\ge1$. This proves \eqref{pol}. The last $B_p$ term arose exclusively on the continuous spectrum \emph{after} the change of level. It is here that the sharper form of \eqref{ret} matters.

\subsection{Summing the geometric moduli}
For $Z_1\ge1$ the loss $Z_1^{-1}$ in \eqref{ret} cancels the normalizing $Z_1$. Arbitrary decay in $1+T^2/Z_1$ absorbs the polynomial in $\omega$. Use
\[
 \sum_{d_1\le B}(C,d_1)\le B\tau_{\rm div}(C),
\]
by summing over the divisors of $C$. Thus $d_1\le X_0$ costs $\prec X_0$ times the remaining factors.

For $Z_1<1$ group $d_1\asymp X_0/Z_1$ and first apply the same bound with the factor $Z_1$ from the normalization. For each power $\omega^p$ with $0\le p\le2$ it remains to use
\[
 \sum_{\substack{Z_1<1\\\text{dyadic}}}
 Z_1^{-p-1/2}\min(1,(\Gamma Z_1)^{8/3})\ll \Gamma^{p+1/2}.
\]
Split at $1/\Gamma$. At the small end the exponent of convergence is at least $8/3-2-1/2=1/6$. For \eqref{pol} at $p=0$ on the continuous spectrum replace $Z_1^{-1/2}$ by $1+|\log Z_1|$. The sum then costs $O((1+\log\Gamma)^2)$, absorbed in $X^\eps$. This replacement is unavailable for exceptional discrete parameters.

Before applying the return transform one may truncate $d_1$ at a sufficiently large fixed power of $X$. Indeed \eqref{KS} and the trivial bound for Kloosterman sums give convergence with exponent $8/3>1$, while $\Gamma$ is polynomially bounded. After transformation \DL, (15), and \eqref{ret} suffice for truncation at large height. Weight separation and the two changes can thus be applied first to finite sums, followed by bounds for the tails.

The total cost on $B_-$ is at most $\Gamma^{5/2}$. The term $B_p/D$ uses $p=0$, and $\omega B_p/R$ uses $p=1$. The last $B_p$ term from \eqref{pol} requires no power of $\Gamma$. Restoring $UV\mathcal J$ and the diagonal $RU\|b\|_2^2$ gives \eqref{bl} and \eqref{lev}, proving Lemma~\ref{lem:level}. \hfill$\square$
\section{A product moment with the axes removed}\label{sec:det}

In this section $s,s'$ denote $l_1,l_2$ of Section~\ref{sec:dysp}, and $S$ denotes their scale $U$. Write $g\asymp G$ for the earlier $g_0$, $q=gss'\asymp Q'=GS^2$ for the squarefree level, $H=J_1$, $e_1=d$. In this section $e_1$ is a fixed positive integer and the summation is restricted to $(e_1,q)=1$. Thus
\[
 1\le H\ll GS,\quad 1\ll N\ll SH,\quad 1\ll M\ll X^{O(\kappa)}S,
 \qquad D_*=\max(1,H/S),\quad H_*=\min(S,H).
\]
Use $B_i,D_i$ of Section~\ref{sec:dysp}. At each squarefree level take an orthonormal basis adapted to the oldspaces of individual primitive forms. Within the Maass spectrum use forms of definite parity. In particular
\[
 c_n=\sum_{\substack{s'j-sj'=n\\jj'\ne0}}\psi_1(j/H)\psi_2(j'/H),\qquad
 D_i=\sum_{\substack{n>0\\e_1\mid n}}\Phi_1(n/N)c_n\rho_i(\pm n/e_1).
\]
For Maass forms use parity to handle negative indices. There is no holomorphic contribution for opposite signs.

\begin{lemma}\label{lem:prod}
For both cuspidal families up to height $X^{O(\kappa)}$ we have
\begin{align}
 \frac1{MH^2}\sum_{g,s,s'}\sum_{i\in\cusp(q)}
      \Gamma^{2\beta_i}|B_iD_i|^2
  &\precsim \frac{D_*N}{e_1 SH}
   +\ind_{N>S}\Gamma^{5/2}\sqrt G
     \left(\frac{S^{1/4}}{H_*}+\frac{S^{1/2}}{H_*^2}\right).\label{prod}
\end{align}
We allow $\Gamma=1$ throughout. For $\Gamma>1$ assume $g=G=1$, $S=X^v$, $N>S$, $H=X^{j_*+O(\kappa+\nu)}$, $j_*<v-\xi$, all prime divisors of $ss'$ at least $X^{c_*}$, and $\Gamma=X^\gamma$ with
\begin{equation}\label{cond}
 \gamma/2<v/4,\quad 3\gamma/2<v,\quad
 \vartheta(\gamma+v)<j_*,\quad
 \vartheta\gamma<(1-\vartheta)c_* ,
\end{equation}
with fixed positive margins. In a terminal block $S\asymp1$ the small-$N$ proof also applies to $N\ll S$ when $\Gamma=1$.
\end{lemma}
At $\Gamma=1$ the Maass term has the form of \DL, (45). We must allow the weights $\psi_i$ to be nonzero at zero, include the second family of forms and propagate the spectral weight. We prove \eqref{prod} using \DL, Sections~2--3, and Lemma~\ref{lem:level}.

\subsection{Primitive levels and small determinants}
\point{Choice of basis.} Fix a primitive form $f$ of level $l$ and let $E_f$ be its oldspace at level $q$. For $B_i=\sum x_n\rho_i(n)$ set $B_f(\sigma)=\sum x_{\sigma n}\lambda_f(n)$ and similarly for $D$, using parity for negative indices. The notation $i\in E_f$ refers to an orthonormal basis of this space. Using \DL, (14), Cauchy's inequality in the divisors and $|b_f|\prec1$ give
\[
 \sum_{i\in E_f}|B_iD_i|^2\le P_f:=\|B|_{E_f}\|_2^2\|D|_{E_f}\|_2^2
 \prec\sum_{\sigma,\delta'\mid q/l}\frac{\sigma\delta'}{q^2}|B_f(\sigma)D_f(\delta')|^2 .
\]
Here $P_f$ is invariant under every unitary change of basis within $E_f$. The proof of \eqref{prod} below already estimates every pair on the right, and therefore bounds the stronger moment with $\sum_f\Gamma^{2\beta_f}P_f$. In \eqref{spectral-target}, $\sum_{i\in E_f}|B_iD_i\Lambda_i|\le |\Lambda_f|\sqrt{P_f}$ since the multiplier uses only indices prime to $q$. Counting the multiplier once per $f$ is covered by \eqref{mult}. No rotation between distinct primitive spaces is needed.

Both cusps are at infinity. The expansion in \DL, (14) and (44), applies to both families. For fixed $\sigma,\delta'\mid q/l$ the squared coefficient costs $\precsim\sigma\delta'/q^2$. The lengths are $M'=M/\sigma$, $V_0=N/(e_1\delta')$. The second polynomial after reindexing has coefficient $c_{e_1\delta' n'}$. The choices of divisors and vectors above each primitive form cost divisor powers. The weight $\Gamma^{2\beta_i}$ is constant over a primitive form.

As in \DL, (47), reduce the first polynomial to length $U_*\ll\sqrt l$ and a scalar $a_*$ with $U_*|a_*|^2\precsim M'$. Leave it unchanged when $M'\le\sqrt l$. Otherwise apply \DL, (21), at denominator one and use (22). For $U_*=\rho_1' l/M'$ and $\rho_1'\le1$ the squared scalar is $\precsim (M')^2(\rho_1')^{-\vartheta}/l$, yielding the additional factor $(\rho_1')^{1-\vartheta}$. For $\rho_1'>1$ allow a length factor $\rho_1'$ absorbed by arbitrary decay of the transform. Work on fixed dyadic blocks of $l,\sigma$ and separate weights as after \DL, (23). This allows a common comparable length to be fixed before enlarging the family of levels.

When $N\le S$ we take $\Gamma=1$. For fixed $g$,
\begin{equation}\label{smallN}
 \sum_{s,s'}\sum_{\substack{n\asymp N\\e_1\mid n}}|c_n|^2
          \precsim S H D_*N/e_1 .
\end{equation}
Indeed for fixed $n,s,j'$ the number $n+sj'=s'j$ is nonzero on the solution set. It has $\prec1$ decompositions. Each fibre has multiplicity $\ll D_*$, giving \eqref{smallN}. Nonempty sums have $N/e_1\gg1$. By \DL, (20), at infinity, using $1/|b_f|\precsim1$ for cusp forms, the contribution for a triple and fixed divisors is
\[
 \precsim \frac{\sigma\delta'}{(Q')^2}
          (l+U_*V_0)M'\sum_{e_1\mid n,\ n\asymp N}|c_n|^2
 \ll \frac M{Q'}(1+N/S)\sum_{e_1\mid n,\ n\asymp N}|c_n|^2 ,
\]
since $\delta'l\le q$ and $U_*\ll\sqrt{Q'}\le GS$ in the main ranges. Applying \eqref{smallN} and summing over $g$ gives the first term of \eqref{prod}.

\subsection{The order of completion}
Suppose $N>S$. Fix the preceding divisors before extending the $j,j'$ sum. In the original sum with $e_1\delta'\mid n$,
\begin{equation}\label{axislimit}
 (\delta',s)\mid j,\qquad(\delta',s')\mid j',\qquad
 (\delta',s),(\delta',s')\ll H .
\end{equation}
The last bound uses $jj'\ne0$. Discard all impossible cases first. Only for the remaining data write
\[
 c_n=c_n^{\rm full}-c_n^{j=0}-c_n^{j'=0}.
\]
The origin is absent because $n>0$. Bound the squared modulus of the sum by three times the sum of the three squared moduli. Completing before \eqref{axislimit} could introduce divisors for which the subsequent frequency bound fails.

\subsection{The completed sum and the transformed phase}
For $b'\in\{s,s'\}$ write $r_{b'}=(b',q/l)/(b',\delta')$. Interchanging $s,s'$ and replacing $(j,j')$ by $(-j',-j)$ if needed, suppose $r_s\le r_{s'}$. Treat the two orientations separately. Write
\[
 q/l=m_0m_s,\quad m_0\mid gs',\quad m_s\mid s,\quad
 \delta'=\delta_0\delta_s,\quad\delta_i\mid m_i,\qquad
 r=m_s/\delta_s,\quad R=S/r .
\]
Since $r^2\le q/l$,
\begin{equation}\label{rSave}
 U_*+R\ll \sqrt{Q'}/r=\sqrt G S/r
\end{equation}
with the preceding convention for the tail $\rho_1'>1$. Put $d_0=(\delta_0,s')\ll H$ by \eqref{axislimit}. Summing by Poisson on $j'\equiv-\bar s e_1\delta'n'\pmod{s'}$ gives
\[
 \Phi_1(n'/V_0)c_{e_1\delta'n'}^{\rm full}
 =\frac H{s'}\sum_{b'\in\Z}e(-b'\bar s e_1\delta'n'/s')F_{b'}(n'/V_0),
\]
\[
 F_{b'}(z)=\Phi_1(z)\int_{\R}\psi_2(u)
           \psi_1\!\left(\frac{Nz+sHu}{s'H}\right)e(-b'Hu/s')\,du.
\]
The integral is over the real line. No division by a possibly vanishing variable is involved. Since $N\ll SH$, derivatives in $z,s/S$ have arbitrary decay in $1+|b'|/J_0$, $J_0=\max(1,S/H)$, with the allowed smoothness costs.

For one sign of $0<|b'|\ll J_0$ put
\[
 C=s'/(s',b'\delta'),\qquad v_0=s'/(d_0 C),\qquad |b'|=v_0 j_1 .
\]
Then $(j_1,C)=1$, $j_1\ll\mathcal J=J_0/v_0$ and $\mathcal J/C=J_0d_0/s'\ll1$. For $b'=0$ take $C=\mathcal J=1$ and one trivial term. Since $(s,s')=1$, the grouping by $C$ only uses $\delta_0$ from $\delta'$. For fixed $g,s',m_0,\delta_0,C,r,e_1$ the frequencies in $b'H/s'$ are independent of $s/r$. Separate $s/S,n'/V_0$ in $F_{b'}$ by Fourier inversion with smooth cutoffs. The frequencies in $s/S$ give an outside phase. Inside we have a common smooth weight and coefficients $\zeta_{j_1}$ independent of $s/r$, bounded by one after extracting an integrable majorant.

Apply \DL, (21) and (23). Squarefreeness gives $(C,l/(C,l))=1$. For
\[
 M_0=\frac{m_0}{(C,m_0)},\qquad
 \mathcal L=\frac{l C^2}{(l,C)}=\frac{q C}{M_0 r\delta_s}
\]
we have $\delta_0\mid M_0$. Before inversion in (23), the numerator modulo $C$ is, up to sign,
\[
 j_1 e_1\frac{\delta'}{d_0}\bar s\,\frac l{(C,l)}
 \equiv j_1 e_1\frac{\delta_0}{d_0}\frac{gs'}{M_0 C}\bar r \pmod C .
\]
Indeed $l/(C,l)=(gs'/(M_0 C))(s/m_s)$ and $\delta_s(s/m_s)\bar s\equiv\bar r$. The quotients on the right are integers coprime to $C$. Thus inversion gives the phase $e(\alpha\bar j_1 n''/C)$ with $\alpha$ independent of $s/r,\delta_s$. In the holomorphic case the same transformation uses a positive index and an Atkin--Lehner scalar common to every $j_1$.

Take the dual scale
\[
 V_1=\frac{\rho' e_1 Q'C\delta_0}{M_0 r N}\asymp\rho'\mathcal L/V_0,
            \qquad A_1=N/(e_1S^2).
\]
For $\rho'\le1$, after extracting $V_0^2/\mathcal L$ the squared cost is $\precsim(\rho')^{-\vartheta}$ by (22), and for $\rho'>1$ we have arbitrary decay. Separate the weight in $n''/V_1$ before summing over forms. In particular the reference scale is independent of $s/r$.
\subsection{Extending the family of levels}
Write $d'=(n'',C)$ and $n''=d'n_1$ with $(n_1,C/d')=1$. The inverse Hecke relation gives
\[
 \lambda_f(d'n_1)=
 \sum_{\substack{k'\mid (d',n_1)\\(k',l)=1}}
 \mu_{\rm M}(k')\lambda_f(d'/k')\lambda_f(n_1/k').
\]
Put
\[
 d_b=(d',m_0),\quad d_r=d'/d_b,\quad
 \Lambda_0=d_b^\vartheta/d_r,\quad M_1=M_0d_b,\quad t'=d'k',
 \quad C'=C/d',\quad V'=V_1/t'.
\]
We have $d_r\mid l$ and $k'\mid d_b$. For each $p\mid d_r$, the prime divides the squarefree primitive level and $|\lambda_f(p)|^2=1/p$. Elsewhere the bound with $\vartheta$ suffices. Hence $|\lambda_f(d'/k')|^2\prec\Lambda_0$. With $n_2=n_1/k'$ we get the phase $e(\alpha k'\bar j_1 n_2/C')$, where $(n_2,C')=(k',C')=1$. Include $(j_1,d')=1$ in $\zeta_{j_1}$.

The appropriate family for Lemma~\ref{lem:level} is
\[
 \frac q{M_1 r}=\left(\frac{gs'}{M_1}\right)\left(\frac{s}{r}\right),
 \qquad \frac q{M_1rl}=\frac{(C,m_0)\delta_s}{d_b}\in\N .
\]
Indeed $(C,M_1)=d_b$, so $C'$ is an exact divisor of the squarefree number $gs'/M_1$. Fix $g,s',m_0,\delta_0,C,r,e_1,d',k'$, the blocks of $l,\sigma$, and the choice of the form of the first polynomial. After weight separation both polynomials have coefficients common to all $s/r\asymp R$. Apply Cauchy's inequality in the divisors and Minkowski's inequality in the Fourier variables. Now enlarge the nonnegative sum of squares to all $s/r\asymp R$ and all primitive levels dividing $q/(M_1r)$. This enlarged level need no longer be squarefree. We have already used \eqref{rSave}. For fixed $s,l,f$ the multiplicity in the original data is $\prec1$. So is the number of choices of $m_0,\delta_0,C,d',k'$ at fixed $g,s'$.

\subsection{The two terms after the sieve}
There are $O(Q'/S)$ choices of $g,s'$ and $O(r)$ choices in a dyadic block of $r$. For one $r$ the factor in front of the left side of \eqref{lev}, including normalization and summation over $g,s'$, is bounded up to $\precsim$ by
\begin{align}
 &\frac{Q'/S}{MH^2}\frac{\sigma\delta'}{(Q')^2}
 \frac{M'}{U_*}\frac{H^2}{S^2}\frac{V_0^2}{\mathcal L}
 (\rho')^{-\vartheta}\Lambda_0\frac{Q'}{M_1r}
 \ll \frac{A_1(\rho')^{1-\vartheta}\Lambda_0}{M_1rSU_*V_1}.
 \label{fac54}
\end{align}
Here $\delta' V_0^2/\mathcal L\asymp N\rho'/(e_1 V_1)$, and the final quotient on the left compensates for division by the level in \eqref{lev}.

\textbf{The norm term.} In \DL, (31), use the following bound at length $V'$ and denominator $C'$,
\[
 \|b\|_2^2\ll V'\mathcal J
     \min\big(\mathcal J,(1+\mathcal J/C')(1+C'/V')\big).
\]
The second bound follows by completing periods and applying orthogonality after grouping equal classes of $j_1$. Multiplication of \eqref{fac54} by $rRU_*V'\mathcal J$ gives the total bound
\begin{equation}\label{fac55}
 \precsim A_1\mathcal J
 \frac{(\rho')^{1-\vartheta}\Lambda_0}{M_1rt'}
 \min\!\left(\mathcal J,
    \left(1+\frac{\mathcal Jd'}C\right)
    \left(1+\frac{A_1M_0rk'}{\rho'G\delta_0}\right)\right).
\end{equation}
For $H>S$ use $\mathcal J\ll1$. For $H\le S$ we have $A_1\mathcal J\ll1$. The denominator absorbs $1+\mathcal Jd'/C\ll d'$ since $\Lambda_0\le d_b^\vartheta$ and $d_b\mid M_1$. Split the minimum and use $\min(x,y)\le x^\vartheta y^{1-\vartheta}$ to bound the remaining part of that minimum by a constant times
\[
 \mathcal J^\vartheta\left(d'A_1M_0rk'/\rho'\right)^{1-\vartheta}.
\]
Then $\mathcal J^\vartheta A_1^{1-\vartheta}\ll1$, since $\vartheta<1/2$ and $\mathcal J\gg1$ on a nonempty range. The remaining ratio is bounded by
\[
 \frac{(d')^\vartheta(M_0rd'k')^{1-\vartheta}}{M_1rd'k'}\le1 .
\]
This gives $\precsim A_1\mathcal J\ll D_*N/(e_1SH)$, with no power of $\Gamma$.

\textbf{The term with $\boldsymbol{B'_\Gamma}$.} Insert $X_0\asymp U_*V'M_1r/Q'$ in \eqref{lev}. Including the number of choices of $r$ in the block in \eqref{fac54} yields
\begin{equation}\label{fac56}
 \precsim (\rho')^{2-\vartheta}
   \frac{U_*\mathcal J C\Lambda_0\delta_0}{S^3M_0(t')^2}
                  B'_\Gamma(U_*,V',C',R,\mathcal J).
\end{equation}
For $B_p=R(C'+\mathcal J)/V'$ use $C'+\mathcal J\ll C$ and \eqref{rSave}. Before introducing the multiplier on $B_p$ in \eqref{bl}, its contribution is
\[
 \precsim (\rho')^{1-\vartheta}\frac{U_* C\Lambda_0}{GS^2t'}
             A_1\mathcal J
 \ll \frac{A_1\mathcal J}{\sqrt G\,r}.
\]
When $\Gamma>1$, using $D=\max(1,\sqrt R/(C')^{1/4})$, $R=S/r$ and $C'\ll S$, we get
\[
 \frac{\Gamma^{1/2}}{rD}\ll X^{\gamma/2-v/4},\qquad
 \frac{\Gamma^{3/2}}{rR}=X^{3\gamma/2-v}.
\]
Both exponents are negative by \eqref{cond}. It is essential here to keep the divisor $r$.

For the last term of \eqref{minus}, after extracting $\Gamma^{5/2}$ the contribution is
\[
 \precsim \frac{(U_*+C')\mathcal J^2R\Lambda_0\delta_0}{S^3 CM_0(k')^2}
 \ll \sqrt G\,S^\vartheta\mathcal J/S .
\]
We used $\mathcal J\ll C$, $\Lambda_0\ll S^\vartheta$ and $\delta_0\mid M_0$. For the other terms $C\Lambda_0/(t')^2\le C'$. This gives
\begin{align*}
 &\frac{\mathcal J C'}{S^3}
 \left\{U_*\left(1+\frac{(C')^{3/4}}{\sqrt R}+\frac{\mathcal J}{\sqrt{C'}}\right)
 +R+C'+\sqrt R\,\mathcal J\right\}\\
 &\hspace{15mm}\ll \frac{\sqrt G\,\mathcal J}{S}
      \left(1+\frac{S^{1/4}}{\sqrt r}+\frac{\mathcal J}{\sqrt S}\right)
 \ll \sqrt G\left(\frac{S^{1/4}}{H_*}+\frac{S^{1/2}}{H_*^2}\right).
\end{align*}
The last bound absorbs the term with $S^\vartheta$ as $\vartheta=7/32<1/4$.

This calculation was for $\rho',\rho'_1\le1$, $|b'|\ll J_0$. Each estimate worsens at most polynomially in parameters above one. For $|b'|\asymp 2^iJ_0$ take $\mathcal J=2^iJ_0/v_0$ and allow the factor $2^i$ in the bounds on $\mathcal J/C,\mathcal J H_*/S$. Arbitrary decay of the transforms absorbs these powers. Truncate at a fixed power of $X$ as at the end of the proof of \DL, (45), using $|\lambda_f(n)|\le \tau_{\rm div}(n)n^{\vartheta/2}$ and (15) at index one. Below one there are $O(\log X)$ nonempty blocks for each parameter.

\subsection{The two axes}
It remains to bound the squared contributions from $j=0$ and $j'=0$ on data satisfying \eqref{axislimit}. On the first axis $n=s|j'|$. In the second polynomial after passage to the primitive level the squared coefficient norm is $\ll N/(e_1 S)$ since $e_1\mid j'$.

For $\Gamma=1$ use lengths $M/\sigma$ and $N/(e_1\delta')$ in \DL, (20). For each $g,s,s'$ the resulting bound, including the cost of the oldform expansion, is
\[
 \precsim \frac M{Q'}\left(1+\frac{MN}{e_1 Q'}\right)
                    \frac N{e_1 S}
 \precsim \frac{MH}{Q'}\frac N{e_1 S}.
\]
In the last step use $M\precsim S$ and $N\ll SH$. There are $O(Q')$ triples. Division by $MH^2$ gives the required bound.

For $\Gamma>1$ simply multiplying the preceding estimate by $\Gamma^\vartheta$ could lose a power. Use the structure of the axis. Write $\delta_s=(\delta',s)$ and $\delta_o=\delta'/\delta_s$. By \eqref{axislimit}, $\delta_s\ll H=o(S)$, so $s/\delta_s>1$. It has a prime factor at least $X^{c_*}$. Since $e_1\delta_o\mid j'$, we have
\[
  \frac n{e_1\delta'}=\frac s{\delta_s}\frac{|j'|}{e_1\delta_o}.
\]
Use the inverse Hecke relation with a divisor $w$ common to the two factors and coprime to $l$. The squared modulus of the first factor $\lambda_f(s/(\delta_s w))$ is $\prec(s/\delta_s)^\vartheta$. The second has length $\ll N/(e_1\delta_o w S)$. Omit empty lengths. By \DL, (20), now using $\Gamma^{2\beta_f}\le\Gamma^\vartheta$, the cost per pair is
\[
 \precsim\Gamma^\vartheta\frac{\sigma\delta'}{q^2}
 \left(l+\frac M\sigma\frac N{e_1\delta_o S}\right)
 \frac M\sigma\frac N{e_1\delta_o S}
 \left(\frac{s}{\delta_s}\right)^\vartheta .
\]
Multiply by $O(S^2)$ pairs and divide by $MHN/(e_1 S)$. The two terms are bounded respectively by
\[
 \precsim\Gamma^\vartheta S^\vartheta/H,\qquad
 \precsim\Gamma^\vartheta(\delta_s/s)^{1-\vartheta}.
\]
For the first use $l\delta'\le q$. For the second use $M\precsim S$, $N\ll SH$ and $\delta'=\delta_s\delta_o$. Both give power savings by the last two conditions in \eqref{cond}. Interchange $s,s'$ for the other axis. This proves Lemma~\ref{lem:prod}. \hfill$\square$
\section{Exponent inequalities on the full region}\label{sec:pot}

We finish Lemma~\ref{lem:disp}. The letters $G,U,Z,P_1,J_1$ again have the meanings of Section~\ref{sec:dysp}. Substitute $S=U$, $H=J_1$, $e_1=d$ in \eqref{prod}. In this section $m,n$ denote the exponents of $M,N$, respectively.

\subsection{Ranges and choice of weights}
The last inequality in \eqref{region} implies $4u+kv\le4+2a-(10-k)v-8\xi+14e_0$. For $v\ge0.307$ insert $k=2,3,6,5$ to obtain the four inequalities in \eqref{Fset} with room to spare. We do not need the new dispersion estimate there.

In the remaining calculation $v\le0.307$. Put
\[
 j_*=2u+2v-1,\qquad L_*=2u+5v-2,\qquad
 \tau_0=(4v-b)/3-\xi/2.
\]
We have $j_*\ge s_0-4e_0>v/4+\xi$. From $2u+v\le1-2\xi+3e_0$ we obtain $j_*<v-\xi$ and $j_*-u\le(3v-1)/2-\xi+3e_0/2<-\xi$. As in \eqref{taur}, let $\tau$ be $\tau_0$ clamped to $[\xi,a-\xi]$, $r_*=b+\tau$, $\delta=1-r_*$. Write
\[
 \begin{gathered}
 G=X^w,\qquad \ell=v-w,\qquad z=2v-w,\qquad
 M=X^m,\qquad N=X^n,\\
 p=\ell-m,\qquad q=\ell+j_*-n,\qquad D_0'=p+q .
 \end{gathered}
\]
Allowing changes of size $O(\kappa+\nu+1/\log X)$ in the exponents, take
\[
 0\le w\le v,\qquad w=0\ \ \text{or}\ \ w\ge c_*,
 \qquad 0\le m\le\ell,\quad 0\le n\le\ell+j_* .
\]
For $g_0=1$ always take $w=0$, and for $g_0>1$ use the second interval. In the tail $N>U$ we may take $n\ge\ell$. More precisely project $w,m,n$ in order onto these intervals. Choose weights \emph{after} projection. Returning to the original lengths costs a factor allowed by $\precsim$ since, at fixed weights, the exponents are piecewise affine with bounded slopes.

\draftband{\textbf{One weight for the whole block.} When $w=0$, $v\ge0.257$ and $3q\le\delta$, set $\gamma=\delta$. In every other case take $\gamma=0$. In Lemma~\ref{lem:prod} use $\Gamma=X^\gamma$.}

In the first case
\[
 \delta=\max\big(\xi,(1+2a-4v)/3+\xi/2\big)<0.06534,
 \qquad n-v=j_*-q\ge s_0-4e_0-\delta/3>0.09.
\]
Thus $N>U$ and $g_0=1$. In \eqref{cond} use $\gamma<0.06534$, $0.257\le v\le0.307$, $j_*\ge s_0-4e_0$ and $c_*=s_0-e_0$. For instance $\vartheta(\gamma+v)<0.082<j_*$. The other three inequalities also have fixed margins. Near the transition $N\asymp U$ we never use $\Gamma>1$.

\subsection{Choosing the second weight}
Apply Cauchy's inequality in \eqref{spectral-target} to $B_iD_i$ and $\Lambda_i$. Write $\mathcal B$ for the right side of \eqref{prod} and $\mathcal M(Y)$ for the right side of \eqref{mult}. For the two cuspidal families the squared block contribution is bounded by
\begin{equation}\label{csfinal}
 \precsim \frac{MJ_1^2\mathcal B\mathcal M(Y)}{P_1^2 V^4}
 \max\left(1,\frac{P_1^2 Z^2}{dAMNY\Gamma}\right)^\vartheta .
\end{equation}
Indeed, on extracting the weights there remains $(\Delta^{-2}/(Y\Gamma))^{\beta_i}$ before squaring. We can use $2\beta_i\le\vartheta$ also for the holomorphic contribution.

Replace $\mathcal B$ in \eqref{csfinal} by three times the largest of the three explicit terms of its bound. This choice is independent of $Y$. Only then do we choose $Y$ for the largest term, applying the bound once to the entire block. This order avoids any need to sum separate estimates with different weights on the same coefficients. Write $m_0=m_d(A)$.

\textbf{The term proportional to $N/d$.} Take $Y=X^{r_*}/(dA)\ge1$. In \eqref{mult} use
\[
 \mathcal M(Y)\precsim Z^2 m_0
        \left(X^{-\tau}+X^{r_*/2}/Z\right),
\]
since $m_0^2\le m_0$ and $d\ge1$. Retain $m_0/d$ outside the exponent. The resulting exponent in \eqref{csfinal} is
\begin{align}
 C_1={}&m+2j_*+(j_*-\ell)_++n-\ell-j_*+2z
          +\max(-\tau,r_*/2-z)-2u-4v \nonumber\\
 &+\vartheta(2u+2z-r_*-m-n-\gamma)_+ .\label{C1}
\end{align}

\textbf{The two tail terms.} Take $Y=\max(1,V^4/A)$, whence $YA=\max(A,V^4)$, $dAY\ge V^4$. Keep $m_0^2$, using $A\le X^{r_*}$ and $Z\le V^2$. For $i=1,2$ respectively we get
\begin{align}
 C_{2,i}={}&m+2j_*+w/2+i(\ell/4-\min(\ell,j_*))+\tfrac52\gamma\nonumber\\
 &+2z+\max(2v-z,r_*/2-z)-2u-4v\nonumber\\
 &+\vartheta(2u+2z-4v-m-n-\gamma)_+ .\label{C2}
\end{align}
This includes the full cost $\Gamma^{5/2}$ in \eqref{prod}.

\subsection{The main bound}
Put $C_0'=\max(-\tau,r_*/2-2v)$. In \eqref{C1} we have $(j_*-\ell)_+\le w$, the maximum is at most $C_0'+w$, and the argument of the last positive part is exactly $\delta+D_0'-\gamma\ge0$. Hence
\begin{equation}\label{C1bound}
 C_1\le L_*-w+C_0'-D_0'+\vartheta(\delta+D_0'-\gamma).
\end{equation}
For $v<0.257$ we have $L_*\le4v-1$, $\tau\ge\tau_0$ and $\delta\ge0.06533$. In the branch $-\tau$ the resulting bound is
\[
 4v-1+\vartheta a-(1+\vartheta)\tau_0<-0.004 ,
\]
since the expression increases with $v$ and still satisfies the strict bound at $0.257$. In the other branch we have $2v-1/2+(\vartheta-1/2)\delta<-0.004$.

For $v\ge0.257$ we have $4v-b-3\tau\ge3\xi/2$ and $C_0'=-\tau$. At $\tau=\tau_0$,
\[
 3(L_*-\tau)=6u+11v-5-a+3\xi/2
                \le -12\xi+17e_0+3\xi/2 .
\]
At $\tau=a-\xi$ we have $L_*-\tau\le-3\xi+7e_0$. In both cases
\[
       L_*-\tau\le -41/1600000000 .
\]
If $w\ge c_*$ then $-w+\vartheta\delta<0$ in \eqref{C1bound}. When $\gamma=\delta$ it suffices that $D_0'\ge0$. Otherwise $w=0$, $\gamma=0$ and $3D_0'\ge3q>\delta$. The remaining cost is at most $(4\vartheta-1)D_0'=-D_0'/8$. This proves
\begin{equation}\label{C1res}
 C_1\le -41/1600000000=-0.000000025625 .
\end{equation}
This is where dependence of the weight on the second polynomial length matters. If $\gamma$ were always zero, there would be no term to absorb $\vartheta\delta$ at $w=0$ and small $D_0'$ in this calculation.

\subsection{Tail bounds and summation}
For $i=1,2$,
\[
   -3w/2+i(\ell/4-\min(\ell,j_*))\le v/4-j_* .
\]
For $j_*\le\ell$ use $\ell/4-j_*\le0$. For $j_*\ge\ell$ the left side is at most $-3w/2-3\ell/4\le-3v/4$. Using also $-p+\vartheta(p+x)_+\le\vartheta x_+$, with $c'=r_*/2-2v$, yields
\begin{align}
 C_{2,i}\le 13v/4-1+(c')_++\tfrac52\gamma+
         \vartheta(2u-2v-(n-\ell)-\gamma)_+ .\label{C2bound}
\end{align}
The identity $L_*+v/4-j_*=13v/4-1$ removes $u$ except in the final term.

At $\gamma=0$ we have $n\ge\ell$ in the tail. If $c'\le0$, use $2u-2v\le2+a-7v$. The function $13v/4-1+\vartheta(2+a-7v)_+$ increases up to $v=0.307$, where its value is $-9/4000$. If $c'\ge0$, then $v\le1/4$ and $5v/4-1/2+\vartheta(1-3v)\le-17/128$ suffices.

At $\gamma=\delta$ we have $c'<0$ and
\[
 2u-2v-(n-\ell)-\delta=1-4v+q-\delta
       \le1-4v-2\delta/3<0.
\]
This leaves $13v/4-1+5\delta/2$. When $\delta=\xi$ substitute $0.307$. In the other branch substitution of $\delta=(1+2a-4v)/3+\xi/2$ gives slope $-1/12$, so the maximum occurs at $0.257$ and is $-17/12000-5\xi/12$. Therefore in both ranges
\begin{equation}\label{C2res}
       C_{2,i}\le-17/12000 .
\end{equation}

The bound in \eqref{csfinal} was for the \emph{square} of the block contribution. After taking square roots we sum using
\[
 \sum_{d,A}\sqrt{m_d(A)/d}
 \le\left(\sum_{d,A}m_d(A)\right)^{1/2}
    \left(\sum_{d,A}1/d\right)^{1/2}\prec1,\qquad
 \sum_{d,A}m_d(A)\prec1 .
\]
Only $d\le X^{r_*}$ and $O(\log X)$ choices of dyadic length $A$ occur. This is why we kept $1/d$ in the first term and $m_d(A)^2$ in the second.

\subsection{Order of the small parameters}
The margins in \eqref{cond}, \eqref{C1res}, \eqref{C2res}, $v-j_*$, $u-j_*$, $\tau$ and $\delta$ are fixed. Fix $\rho_1$ first. After all weight separations the losses for $j\ne0$ are bounded by $X^{C(\kappa+\nu)+\eps}$ for some fixed $C$. An existential constant suffices. Where arbitrary decay is used, first fix a finite number of derivatives sufficient to sum the blocks. When truncating tails above $X^{2\kappa}$ or $X^{10\kappa}$ one may separately take more derivatives depending on $\kappa$. Their cost occurs only in the discarded tails.

Choose $\kappa,\nu>0$ together so small that $2\nu<\rho_1$, $4\kappa<\xi$ and $C(\kappa+\nu)<\xi/100$. Then take $0<\omega_0<\min(\kappa,\rho_1)/4$. Charge each use of $\prec$ an arbitrarily small fraction of $\min(\nu,\xi)/100$. The earlier error $X^{1-\nu}$ does not pass through the later operations costing $X^{C(\kappa+\nu)}$. We obtain a power saving in \eqref{sig}, then in \eqref{Pneed} and, after subtraction of the arcs, in \eqref{disp}. This proves Lemma~\ref{lem:disp}. \hfill$\square$
\subsection{A block where adjusting the shift length alone fails}
This example explains why we introduced the weight. It is not needed to prove \eqref{main}. In the type $(0.264,\,0.36799,\,0.36801)$ the first two shares define a pair of marks in column \texttt{L.31.54} of Section~\ref{sec:komp}. At least one coefficient there is nonzero. The extra column \texttt{R22.31.54} has zero coefficients. Take
\[
 u=0.36799,\qquad v=0.264,\qquad j_*=0.26398,\qquad L_*=0.05598.
\]
This pair satisfies \eqref{V}, whereas \eqref{Y} fails in both orientations. Interchanging $u,v$ also destroys \eqref{V}. This persists on an open neighbourhood and does not require the existence of an integer with these exact rational shares.

For the first term of \eqref{csfinal} consider the limiting lengths $w=0$, $m=v$, $n=v+j_*$, the block $g=d=1$, $A\asymp X^{b+\tau}$ with $m_d(A)\asymp1$ in the calculation of \eqref{mult}. Such a block is not excluded by the mass inequalities used here. Take $\Gamma=1$ but allow joint choice of $\tau$ and $Y=X^\lambda$ for $\lambda\ge0$. With $\sigma=b+\tau+\lambda$ the exponent on the right of \eqref{csfinal} for this term is
\[
 L_*+\max(-\tau,\sigma/2-2v)+\vartheta(1-\sigma)_+
 \ \ge\ L_*+\max(b-\sigma,\sigma/2-2v)+\vartheta(1-\sigma)_+.
\]
The right side is minimized at $\sigma=(2b+4v)/3<1$. It decreases up to this point and then increases since $1/2>\vartheta$. The lower bound for the cost exponent is therefore
\[
 \frac{19568003}{1600000000}=0.012230001875>0 .
\]
In our choice $\tau=6719999/120000000$, $\delta=33599999/600000000$, $\Gamma=X^\delta$ and $Y=X^{r_*}/(dA)$. At these same lengths we get
\[
  C_1=-\frac{2399}{120000000}<0,\qquad C_{2,1}=-\frac{480001}{240000000}<0 .
\]
This comparison concerns the available upper bound. It gives no lower bound for the actual error. It singles out an obstruction to using only $Y$ and the shift length at this step, without asserting a limitation on other proofs.

\subsection{A separate rational check}
The file \texttt{powers\_check.py} verifies \eqref{C1} and \eqref{C2} before their simplification. Partition $(u,v,w,m,n)$ by the three branches of $\tau$, the two origins of $w$ and the choice of $\gamma$. In the tail add $n\ge\ell$. On each closed piece the exponents are convex, being sums of affine functions and nonnegative multiples of maxima of affine functions. Checking the vertices suffices. Allowing both decisions on switching planes is a safe enlargement.

Each vertex in five variables has five linearly independent active normals. Otherwise it could be moved a small amount in both directions along a common perpendicular. We enumerated all choices of five using rational arithmetic, rejecting singular matrices and solutions outside the constraints. For $v\le0.307$ we checked 372 vertex cases on 18 nonempty regions, with repetitions between regions. The maxima were
\[
 \max C_1=-\frac{41}{1600000000},\quad
 \max C_{2,1}=-\frac{340001}{240000000},\quad
 \max C_{2,2}=-\frac{14999981}{400000000}.
\]
The range $v\ge0.307$ and all four conditions in \eqref{cond} were checked separately. The program also compares the example above with the actual coefficients in the certificate.
\section{The finite certificate}\label{sec:komp}

The numerical data form part of the proof. We specify their meaning, the replay of the integration and the calculation of \eqref{pos}. All verification decisions use integers or rational numbers. The search algorithm for the coefficients is unnecessary for verification.

\subsection{Meaning of the labels}
The file \texttt{anc/binary/V20.json} defines the subdivision. The unit is $1/H_0$ with $H_0=570\,000\,000\,000$. The list \texttt{bands} has 87 endpoints defining 86 intervals from $s_0$ to 1. The list \texttt{pairsum} has 22 extra cuts on the sum of two marks. The 9407 entries in \texttt{slopes} specify the patterns of mark intervals for which the long test is attempted. These lists constitute finite choices subject to the required breakpoints. We make no claim of optimality.

Each nonempty proper subset of marks gives a suffix of interval numbers in nondecreasing order with repetitions retained. Count an unordered split of the remaining factors into two nonempty groups once. For each type record a vector of label counts. The rules below define all columns other than the constant.
\begin{description}[leftmargin=2.2em]
\item[\texttt{I, I0, I1}.] For $w<h$ use the first test. A singleton has prefix \texttt{I}. Split the other selections according as $w<\ell_0$ or $w>\ell_0$.
\item[\texttt{L}.] When $w>h$ and the suffix is listed, check \eqref{Y} or \eqref{V} with the common condition. Count one occurrence if any partition succeeds.
\item[\texttt{@}.] In the preceding labels append \texttt{@Y} for a pair with $w<y_0$. From three marks on, for each proper internal subset of size at least two record the number of thresholds among $y_0,\ell_0$ crossed by its sum. These data are visible on the marks.
\item[\texttt{V0x}.] For $w<y_0$ record the second test by the number of thresholds crossed by the larger of the two complements. With one mark these are $0.388,\ell_0,h$ and with two marks $\ell_0,h$. The auxiliary counts \texttt{J0,F} in the table have zero weight.
\item[\texttt{H1,H2,A0,A1,N0,N1}.] In order these count singletons and pairs above $h$ and below $c_0$, the pairs with restricted smaller share in the two further bands, and the two joint columns of Lemma~\ref{lemma:inv}. The joint columns have no independent suffixes. The multiplicities are those in the lemma.
\item[\texttt{B,R}.] For pairs \texttt{H2} and long pairs \texttt{L}, record also the corresponding interval from \texttt{pairsum}. The coarse column and its subdivisions can be used together by linearity of \eqref{tr}.
\end{description}
At the atom all counts vanish. The constant is one everywhere. Of the $12\,757$ columns, $11\,103$ nonconstant columns have a nonzero coefficient in at least one of the six functions.

\subsection{Covering the continuous domain}
In \texttt{replay.py} start with the closed ordered simplex $\overline\Delta_k$. Vertex number $i=0,\ldots,k-1$ has the first $i$ coordinates equal to $s_0$ and all remaining coordinates equal to $(1-is_0)/(k-i)$. Indeed passing to consecutive nonnegative differences starting at $x_1-s_0$ gives a simplex with one positive linear relation.

Intersect this polytope with half-spaces for the coordinate intervals, then for the necessary subset sums and finally for undecided conditions on $u,v$. Each cut retains vertices on the required side and adds intersections with edges whose endpoints are on opposite sides. In \texttt{polyhedra.py} a pair of vertices forms an edge exactly when no other vertex lies on all their common supporting faces. The minimal face containing the pair is the intersection of those faces, and a bounded face is the convex hull of its vertices. In dimension $k-1$ the pair needs at least $k-2$ common supporting faces. Redundant inequalities do not change this criterion. The two integrals add to the original integral because the common boundary has measure zero.

At a leaf use a strictly positive convex combination of all vertices to read the labels. Check their weak signs separately at every vertex. For the long alternative require a partition valid on the whole cell or, for every partition and branch, an inequality excluding the entire cell. In the $0.388$ test, if $w\le1-2\cdot0.388$, the larger complement exceeds the threshold away from equality on a wall. Otherwise check at the vertices that one group exceeds the threshold throughout or both lie below. Thus the interior point is used only to identify a label, never as an approximation of its integral.

Triangulate by choosing a vertex and recursively coning it to the facets not containing it. Within a lower-dimensional face these facets are the maximal proper intersections with original supporting faces missing the chosen vertex. Rays from that vertex show that the resulting simplices have disjoint interiors. The volume is the absolute determinant in the first $k-1$ coordinates divided by $(k-1)!$. Summing separately at each degree, check exactly
\[
  \operatorname{vol}(\overline\Delta_k)
          =\frac{(1-k s_0)^{k-1}}{k!(k-1)!}.
\]
This follows by translation through $s_0$, scaling and subdivision into $k!$ orders.

\begin{center}
\small\begin{tabular}{rrrrr}
\toprule
$k$ & Coordinate boxes & Cells & Rows & Simplices\\ \midrule
2 & 85 & 85 & 85 & 85\\
3 & $3\,033$ & $4\,722$ & $4\,451$ & $9\,108$\\
4 & $33\,879$ & $141\,491$ & $124\,124$ & $753\,738$\\
5 & $92\,090$ & $392\,705$ & $319\,206$ & $8\,101\,501$\\
6 & $39\,038$ & $455\,751$ & $273\,269$ & $39\,186\,029$\\
7 & $3\,365$ & $453\,266$ & $156\,211$ & $109\,812\,566$\\
8 & 83 & 230 & 230 & $36\,145$\\ \midrule
Total & $171\,573$ & $1\,448\,250$ & $877\,576$ & $157\,899\,172$\\
\bottomrule
\end{tabular}
\end{center}
A row collects cells of the same degree with a common count vector. Add the prime atom to the $877\,576$ composite rows.

\subsection{Integral enclosures in degrees two to six}
We detail the check in \texttt{quadrature.py}, expanding on the calculation in \W. Let $\lambda_1,\ldots,\lambda_k$ be barycentric coordinates on a simplex and write $I$ for uniform average. Iterated beta integrals give for nonnegative integers $b_i$
\[
 I(\lambda^b)=\frac{(k-1)!\prod b_i!}{(k-1+\sum b_i)!}.
\]
For $s=1,\ldots,5$ use a rule $\mathcal Q_s$ with layers $j=0,\ldots,s$. Layer $j$ has one node for each $\beta\in\Z_{\ge0}^k$ of sum $s-j$, with coordinates and weight
\[
 \lambda_i=\frac{1+2\beta_i}{m_j},\qquad m_j=k+2(s-j),\qquad
 w_j=\frac{(-1)^j(k-1)!\,m_j^{2s+1}}{4^s j!(k+2s-j)!}.
\]
The program checks $\mathcal Q_s(\lambda^b)=I(\lambda^b)$ exactly on every partition of $2s+1$ into at most $k$ parts. Symmetry covers every monomial of that degree. Multiplication by a suitable power of $\sum\lambda_i=1$ gives exactness in lower degrees as well. Let $W_s$ be the sum of all absolute weights with multiplicities.

For coordinate $x_i$ let $a_i,b_i'$ denote its minimum and maximum on the vertices. Write
\[
 x_i=M_i(1+z_i),\quad M_i=(a_i+b_i')/2,\qquad
 |z_i|\le p_i,\qquad
 p_i=2^{-40}\left\lceil2^{40}\frac{b_i'-a_i}{a_i+b_i'}\right\rceil .
\]
Put $p_{\max}=\max_i p_i$ and $h_m(p)=\sum_{|\alpha|=m}\prod_i p_i^{\alpha_i}$. For $r=2s+2$ use the rule only if $(k+r)p_{\max}<r+1$. Then $p_{\max}<1$. In the expansion of $\prod_i(1+z_i)^{-1}$ all terms of degree below $r$ integrate exactly.

For each nonzero coordinate function $z_i$ choose vertices $u,v$ achieving its minimum and maximum. Then
\[
   |z_i|\le p_i(1-2\min(\lambda_u,\lambda_v)),\qquad
   I\!\left((1-2\min(\lambda_u,\lambda_v))^r\right)
         =\frac{k-1}{k-1+r}.
\]
The volume fraction with $1-2\min(\lambda_u,\lambda_v)\le t'$ equals $(t')^{k-1}$ for $0\le t'\le1$, giving the equality. For any monomial of degree $m\ge r$ Hölder's inequality with exponents $m/\alpha_i$ gives the same upper factor even though the pairs of vertices may differ. At every node of $\mathcal Q_s$ the corresponding factor is at most $(1-2/(k+2s))^r$. Since
\[
 (m+1)h_{m+1}(p)=\sum_{|\alpha|=m}p^\alpha\sum_i(\alpha_i+1)p_i
       \le(k+m)p_{\max}h_m(p),
\]
the error of the rule on the mean of $1/\prod x_i$ is bounded by
\begin{equation}\label{errquad}
 \frac1{\prod M_i}
 \left(\frac{k-1}{k-1+r}+W_s(1-2/(k+2s))^r\right)
 \frac{h_r(p)}{1-(k+r)p_{\max}/(r+1)}.
\end{equation}
Choice of $s$ by a tolerance affects the width of the interval. Even at the last allowed order the full quantity in \eqref{errquad} is added and subtracted.

Let $Q_m=10^{30}$. Round node values down on this scale. This costs at most $W_s/Q_m$ in the average even with signed weights. Round up the cost in \eqref{errquad} and the node cost separately. After multiplying by the exact volume, round the lower endpoint down and the upper endpoint up on scale $Q_m$. A negative lower endpoint can be replaced by zero.
\subsection{Seven and eight factors}
Use \texttt{wedge.py} for these polytopes. The arithmetic-geometric mean inequality and convexity of $F(x)=\prod x_i^{-1}$ on the positive orthant give, for a simplex with vertices $v_i$,
\[
       k^k\le I(F)\le \frac1k\sum_{i=1}^k F(v_i).
\]
Indeed $-\sum\log x_i$ is convex, hence so is its exponential, and $I(\lambda_i)=1/k$. Round $F(v_i)$ upwards.

The program combines determinants on shared faces. After passing to a common denominator each face has a primitive vector of exterior coordinates for its direction, with first nonzero entry positive. When adding a vertex, take the exterior product with the difference from a point on the face. The positive gcd removed from its coordinates, including the factor taken out of the difference itself, is the volume multiplier in this direction. At each recursive call verify the common primitive vector obtained from all the side faces. On adjoining a vertex of cost $p$, the pair consisting of the sum of absolute determinants and their sum weighted by the sum of vertex costs changes from $(v,z)$ to $(dv,d(z+pv))$, where $d$ is this multiplier. The first total gives volume after applying the denominator and $(k-1)!$. The second also requires division by $k$ and $Q_m$. This implements the same convexity bound as a separate evaluation on each simplex.

\subsection{Reading the coefficients and verifying the sign}\label{sec:integral}
The files \texttt{work/V20.}$k$\texttt{.gz} contain the ordered count vectors and the numerators of both mass endpoints on scale $Q_m$. The program \texttt{replay.py} reconstructs all three fields before reading the table and requires equality in every row. Order by increasing $k$, then lexicographically by lists of pairs (label, multiplicity). Omit zero entries.

The first record of \texttt{work/Kplus-red2.jsonl.gz} contains the full specification and coefficients. Append two zeros to \texttt{anchor} to obtain the constant terms. Add \texttt{WZ} for the nonconstant labels with their multiplicities, skipping \texttt{J0,F}. Division by $T_*$ yields $D_0,D_1,D_2,D_3,Z_1,Z_2$ in that order. The following records correspond bijectively to the composite rows. The first three entries divided by $T_*$ give $f_i$. Subsequent pairs give a zero-based coordinate number and the numerator of $t_i$ with the same denominator. Missing coordinates are zero. Transposing \texttt{directions} and dividing by 2 yields $V_*$. The final record gives the number of rows and maxima $C$, while $B$ is in the header.

Check the ranges and multiplicities, $f_i,t_i\ge0$, $V_*t_i\le f_i$, both exact maxima and the rounding of $R_i$. The $877\,576$ row checks and Lemma~\ref{lemma:sign} cover all $385\,071\,134\,253$ unordered pairs with repetition, including the prime atom. Substitution of the \emph{upper} mass endpoints gives a lower bound in \eqref{kapp}. The value after the three initial subtractions already includes the base part of $R_i$. At these same endpoints the following strict enclosures are rounded outwards.
\begin{center}\small
\begin{tabular}{lrr}
\toprule
Quantity & Lower endpoint & Upper endpoint\\ \midrule
Before the two corrections & $-0.000144150678189$ & $-0.000144150678188$\\
Add $\av Z^t\av t$ & $0.000196588145507$ & $0.000196588145508$\\
Additional cost to subtract & $0.000000000007729$ & $0.000000000007730$\\ \midrule
Result from exact arithmetic & $0.000052437459589$ & $0.000052437459590$\\
\bottomrule
\end{tabular}
\end{center}
The last row is computed before rounding the previous entries. The negative first row refers to these particular coefficients only. It does not exclude other kernels using fewer terms.

The calculation in \texttt{duzeCheck.py} uses \eqref{kapp} over the common denominator $T_*^3 Q_m^2$. The second calculation, in \texttt{dodatnie.py}, totals the losses in Lemma~\ref{lemma:sign} in eleven nonnegative products for pairs of composites, treating pairs with one atom separately. Subtract the losses from one. Both methods give the same rational number. With
\[
 \begin{aligned}
 A_1'&=5243745958971643930426474862761188237097149,\\
 A_2'&=239734853425033981872672649179262432432394
 \end{aligned}
\]
it equals $(10^{42}A_1'+A_2')/10^{89}$. This proves \eqref{pos}. Replaying the geometry and summing the losses test different steps of the argument.

\subsection{A separate subdivision and quadrature}\label{sec:transp}
Agreement of the two evaluations of \eqref{kapp} would not detect a shared error in the mass table. A second program, \texttt{alternative\_geometry.py}, adapts the earlier \texttt{crosscheck.py} to the current columns. It does not call the cutting, triangulation, determinant or integration routines of \texttt{replay.py}. Its new enclosures can be used on their own.

Start from all nondecreasing sequences of intervals whose lower endpoints sum to less than one and upper endpoints to more than one. Each block of identical intervals $[b,c]$ defines an ordered simplex whose vertices have some initial entries $b$ followed by entries $c$. Before imposing the sum constraint we have their product. A vertex of the section $\sum x_i=1$ is a product vertex or an intersection with an edge. On such an edge just one block changes. This gives all the starting vertices. Make subsequent cuts in a different order. After eliminating $x_k$, identify edges by rank $k-2$ of the common normals. The minimal face containing the two points has dimension $(k-1)$ minus this rank. Triangulate at the lexicographically largest homogeneous vertex representation. Evaluate determinants by elimination after translating one vertex to the origin.

\textbf{Transposition.} For vertices $v_j=(v_{ji})_i$ let $m_i=k^{-1}\sum_jv_{ji}$, $z_{ji}=v_{ji}/m_i-1$ and let $I$ be uniform average as before. For any positive $a_i'$,
\[
 \prod_i(a_i')^{-1}=I_t\left(\sum_i a_i't_i\right)^{-k}.
\]
Indeed in the integral $\int_{\R_{\ge0}^k}\exp(-\sum_i a_i' u_i)\,du$ put $u_i=r t_i$, $\sum t_i=1$, with Jacobian $r^{k-1}$. Apply the identity twice and interchange the two averages to obtain
\[
  \left(\prod_i m_i\right) I_\lambda F
   = I_t\prod_j(1+Y_j)^{-1},\qquad
           Y_j=\sum_i z_{ji} t_i,\qquad \sum_jY_j=0.
\]
The last equality holds for \emph{each} $t$. The linear part of the expansion therefore vanishes.

\textbf{Remainder bound.}
Let $P_b=\sum_j Y_j^b$, $\eta_0=251/1000$, $\max|Y_j|\le\eta_0$. Then
\begin{equation}\label{transp}
 1+\tfrac12P_2-\tfrac13P_3
 \ \le\ \prod_j(1+Y_j)^{-1}
 \ \le\ 1+\tfrac12P_2-\tfrac13P_3+3P_4 .
\end{equation}
In fact, for $A=-\sum_j\log(1+Y_j)$,
\[
 0\le A-(P_2/2-P_3/3)\le\frac{P_4}{4(1-\eta_0)}.
\]
The one-variable remainder is $\int_0^x t^3/(1+t)\,dt$, nonnegative also for $x<0$. Moreover $0\le A\le0.605P_2<0.306$ since $k\le8$. As $P_2^2\le8P_4$ and $0\le e^A-1-A\le A^2/(2(1-A))$, the sum of the two errors is below $3P_4$ for $P_4>0$, with equality at zero.

Round $z_{ji}$ down on the scale $D=10^{14}$. Use this rule when all rounded moduli are at most $1/4$. The exact values are then in the range of $\eta_0$. Apply \eqref{transp} to the exact $Y_j$, using rounded entries only in its bounding polynomials. Each $Y_j$ changes by at most $1/D$ and both partial derivatives have modulus below 2 in this range. Allow $2k/D$ on either side. For the rounded row $z_j'$ the integrals are
\[
 I_t\left(\sum_i z_{ji}'t_i\right)^b
   =\frac{b!\,(k-1)!}{(k-1+b)!}
                         \sum_{|\alpha|=b}\prod_i(z_{ji}')^{\alpha_i}.
\]
Evaluate these polynomials at $b=2,3,4$. If the variation or error is too large, bisect the simplex at a selected edge midpoint and handle the two equal volumes separately. Round outwards on scale $10^{30}$ at the outer steps.

Only after the new masses of an entire degree are computed is the original table read. Compare the \emph{count vectors} and check for intersection of the intervals, since cell counts and triangulations may differ. The second subdivision yielded $1\,419\,926$ regions and $145\,772\,787$ simplices before further splitting for quadrature. All $877\,576$ composite count vectors agreed and the two mass intervals intersected in every row. Using the new upper endpoints alone, without taking intersections, gave a lower bound of $0.000053073108621$. We retain the weaker value in \eqref{pos}. The two implementations share the definitions of the tests, so the comparison does not address their analytic admissibility.

\subsection{Replaying the finite computations}
The source directory \texttt{anc/binary/} includes all numerical inputs. From that directory, in a fresh copy with CPython 3.11 or later and assertions enabled, run
\begin{verbatim}
python -B -S check.py
\end{verbatim}
No solver, network connection or Lean installation is needed. The script calls \texttt{prepare.py} to create a local \texttt{work/} directory. It checks the uncompressed stream digests, the exponent bounds and the two evaluations of the signed integral on the first table. It evaluates the second table separately. This check uses stored interval endpoints and does not repeat the quadrature.

Large tables are split into numbered parts. The loader joins them in order, skipping repeated CSV headers. For each degree $k$, the lines of \texttt{rows}$k$\texttt{.csv}, \texttt{masses}$k$\texttt{.csv} and \texttt{weights}$k$\texttt{.jsonl} correspond in order after the two CSV headers. The four mass columns give the lower and upper numerators for the first and then the second table. Concatenate \texttt{header.json}, the seven ordered weight streams and \texttt{maxima.json} to obtain the coefficient stream.

The label encoding shares repeated patterns. The first column of a row selects a list of band numbers in \texttt{bands.json}. The remaining five select lists of term indices in \texttt{patterns.json}. Each entry of \texttt{terms.json} gives a prefix, positions in the band list, a literal suffix and a multiplicity. Append each selected band number with a preceding dot, then the suffix. Add the constant once and sort the pairs. All indices start at zero.

To recompute the geometric enclosures run both commands after the first check.
\begin{verbatim}
python -B -S replay.py 2384567 4
python -B -S alternative_geometry.py 2384567 4
\end{verbatim}
The digits specify the order of the degrees and the last argument is the worker count. A full check requires all degrees. The first program compares all reconstructed rows with the first table. The second compares labels and interval overlap, then checks the exact stream digest for the second table. Overlap alone would not prove positivity. Earlier runs used geometric primitives from Wang's verifier \cite{Wang}. The supplied \texttt{polyhedra.py} implements the rational cuts and pulling order anew.
\section{Details of the spectral inputs}\label{sec:base}

We give the arguments behind three uses of \DL, Sections~2--3, to specify the standard results and normalizations required here. Length variables are local to this section. The hyperbolic measure is not divided by the volume. Throughout, $\rho$ includes the spectral normalization of \DL, Section~2, and $b_f=\sqrt l\,\rho_f(1)$ for a primitive vector of level $l$.

\subsection{Indexing the continuous spectrum}
In the decomposition \DL, (10)--(14), use the correction to Section~3.1 of \cite{BK} recorded in \cite{Corr}. For a primitive character $\chi$ of conductor $h_c$ the index $M'$ at level $q$ must satisfy
\[
                   h_c\mid M'\mid q/h_c .
\]
Thus $l=h_c^2\mid q$, with $M'=h_c d$ and $d\mid q/l$. At $q=p^2$, $h_c=p$, for example, one has $M'=p$. At squarefree $q$ only $h_c=1$ is possible. This last property need not persist at level $q_0=L_1d_1$. For fixed $q,h_c$ there are at most $\tau_{\rm div}(q/l)$ dilations. At fixed $t$ a unitary change of Eisenstein basis acts on the inducing cusp, so preserves squared sums at any fixed expansion cusp.

For the comparison \DL, (11), we use the expansion in \cite{Young} with this range of indices. For cusp type $F\mid q$, $r=(F,q/F)$, the conductor divides $r$ and the dilations are $bF/(ah_c)$ with $a\mid F$, $b\mid q/F$ and $(ab,h_c)=1$. Such a dilation divides $q/h_c^2$. The dependence on the cusp label is a character. Before dilation, the expansion coefficient is $\prec\sqrt{r/q}/\varphi(r)$ by \cite{Young}, Theorem~6.1. Orthogonality in the labels costs $\prec1/q$ in the squared norm before inclusion of the dilation and $|b_f|^2$. The dilation multiplies this cost by its index. This gives the weight in \DL, (11).

\subsection{A sieve for the product of two polynomials}
Fix $g\mid l$, $k_c=(g,l/g)$, $w_0=l/(g k_c)$. A cusp $A/c$ with $(A,c)=1$ and $(c,l)=g$ has label $A(c/g)\bmod k_c$. Indeed, given matrices $\gamma_i$ with first columns $(A_i,c_i)^t$ and bottom right entries $d_i$, we need
\[
       c_2d_1-c_1d_2\equiv j c_1c_2\bmod l
\]
for some integer $j$. Divide by $g$ and use $(c_i/g,l/g)=1$ to obtain equality of the labels. This also suffices. Write $\mathcal C_g$ for fixed representatives and $a_{f,\mathfrak a}(n)=\rho_{f,\mathfrak a}(n)/\rho_{f,\infty}(1)$. On the continuous spectrum omit the null set where the first coefficient vanishes.

For $m\asymp M$, $|n|\asymp N$ of one sign and $\mathfrak a\in\mathcal C_g$ put
\[
 P_f=\left(\sum_m A_m\lambda_f(m)\right)
             \sum_{\mathfrak a,n} B_{\mathfrak a,n}a_{f,\mathfrak a}(n).
\]
For $1\le Y_0\le\max(1,l/(k_cMN))$, on a primitive block of height $T$,
\begin{equation}\label{productDI}
 \sum_f |b_f|^2Y_0^{2\beta_f}|P_f|^2
       \prec k_c(lT^2+k_cMN)\|A\|_2^2\|B\|_2^2 .
\end{equation}
For a single cusp and one polynomial of length $N$, the Deshouillers--Iwaniec sieve in \cite{Pas}, Lemma~3.9, gives the constant $T^2+k_cN/l$ in the $\rho$ normalization up to small losses. Reflection handles negative indices. On $T\asymp1$ the additional weight $Y_0^{2\beta_f}$ is allowed for $Y_0\le\max(1,l/(k_cN))$. To see this, the absolute value of a nonzero lower left entry after scaling is at least $g w_0=l/k_c$. For $1\ll Y_0\le c_0 l/(k_c N)$ with $c_0$ sufficiently small, the geometric side of Kuznetsov in \cite{Top}, Theorem~2.3, vanishes for a nonnegative test $\Phi(Y_0 z)$ with $0\ne\Phi\in C^\infty_c(1,2)$. At $b'=2\beta_f>0$ the combination
\[
 \pi\frac{J_{-b'}(z)-J_{b'}(z)}{\sin(\pi b'/2)}
 \asymp z^{-b'}\min\{\log(2/z),1/b'\}
\]
is positive at small $z$ by integration of the order derivative between $-b'$ and $b'$. All other transforms are $\ll_A(1+\log Y_0)T^{-A}$ by the small-argument series and transfer of the Bessel operator. Sum the ordinary sieve over height blocks to obtain the weighted version. Constant changes in $Y_0$ are harmless since $2\beta_f\le\vartheta$.

For $(m,l)=1$ the Hecke relation has the form
\[
 \lambda_f(m)a_{f,\mathfrak a}(n)
   =\sum_{u\mid(m,n)}\epsilon_{\mathfrak a,m,u,n}
                     a_{f,\mathfrak b}(mn/u^2)
\]
where the phase has modulus one and is independent of $f$. For $uv=m$ the label of $\mathfrak b$ is that of $\mathfrak a$ multiplied by $v/u$ modulo $k_c$. Indeed choose $\gamma'\in{\rm SL}_2(\Z)$ congruent to $\diag(u,v)\gamma_{\mathfrak a}\diag(u,v)^{-1}$ modulo $l$. Before scaling, representatives for the operator are
\[
      \gamma'\begin{pmatrix}u&w_0 j\\0&v\end{pmatrix}
                   \gamma_{\mathfrak a}^{-1},\qquad j\bmod v .
\]
The lower left entry is divisible by $l$, since $l\mid w_0 c^2$. The gcd of the first column after right multiplication by $\gamma_{\mathfrak a}$ determines $u$. The stabilizer of width $w_0$ distinguishes classes of $j$, accounting for all $\sum_{v\mid m}v$ cosets. After scaling, summing over $j$ selects indices $vr$, which map to $n=ur$. The normalizing factor is $v\sqrt{u/v}/\sqrt m=1$, also after accounting for the index power in the holomorphic case. Changing representatives introduces a fixed translation.

At fixed $u$, a pair $(\mathfrak b,i)$ with $i=mn/u^2$ has at most $\tau_{\rm div}(|i|)$ sources because $m/u$ determines $n/u$ and the cusps are permuted. Apply Cauchy's inequality in at most $k_c$ final cusps and use the sieve at length $MN/u^2$. After taking square roots sum over $u$ by Cauchy's inequality. Multiplicities in each squared norm are bounded by the divisor function. For general $m$ separate the part supported on primes dividing $l$. Its eigenvalue has modulus at most one. The number of choices is $\prec1$ by the bound $O_\sigma(M^\sigma\prod_{p\mid l}(1-p^{-\sigma})^{-1})$ for each $\sigma>0$. This gives \eqref{productDI}, namely \DL, (20).
\subsection{Phase, dual length and poles}
For $\gamma=\left(\begin{smallmatrix}A&B\\c&d\end{smallmatrix}\right)$ of determinant one with $c>0$, set $\sigma=\gamma\diag(\sqrt{w_0},1/\sqrt{w_0})$, $L'=w_0 c^2$. Under $\sigma^{-1}$ the point $A/c+iy$ maps to $-d/(cw_0)+i/(L'y)$ with derivative $-1/(L'y^2)$. In weight zero take the function and its horizontal derivative $\frac y i\partial_x$, writing $\nu=0,1$ respectively. Mellin transformation with power $s-1/2$ and measure $dy/y$ gives, for spectral parameter $t_f$,
\[
 G_\nu(s)=2^{s+\nu-2}(2\pi)^{-s}
       \prod_\pm\Gamma\left(\frac{s+\nu\pm it_f}{2}\right),
\quad G_\nu(s)D_\nu(s)=(-1)^\nu(L')^{1/2-s}G_\nu(1-s)D_\nu^*(1-s).
\]
Here $D_\nu(s)$ sums $(\operatorname{sgn}n)^\nu a_{f,\infty}(n)e(An/c)|n|^{-s}$ over nonzero $n$, while $D_\nu^*$ uses $a_{f,\mathfrak a}(n)e(-dn/(cw_0))$. For an Eisenstein series split at $(L')^{-1/2}$ and subtract constant terms on the two upper half-lines after inversion. Integrals of the powers $y^z$ there continue as $(L')^{-z/2}/(-z)$. After division by $G_0$, the possible poles left are $1\pm it_f$. Differentiation removes the constant terms. In holomorphic weight $j$ one uses a single transform with phase $i^j$ and factor $G(s)=(2\pi)^{-s-(j-1)/2}\Gamma(s+(j-1)/2)$.

In weight zero $(D_0+D_1)/2$ selects positive indices. For a sum with weight $\Psi(m/M)$ shift the Mellin line to the left and put $u=1-s$. Decay of $\wt\Psi$ justifies the shift, since after removal of poles the functional equation and the Phragmén--Lindelöf principle give polynomial growth in vertical strips. For $M^*=L'T^2/M$ each integral, after extraction of $\sqrt{M/M^*}$, is
\[
  \frac1{2\pi i}\int_{(\sigma_0)}\wt\Psi(1-u) T^{1-2u}
                 \frac{G(u)}{G(1-u)} (|n|/M^*)^{-u}\,du .
\]
At $z=|n|/M^*\le1$ take $\sigma_0=\beta_f+\epsilon$. At $z>1$ take an arbitrarily large constant. The gamma quotient with its power of $T$ grows at most polynomially in $1+|\Im u|$ with uniform constant. For large real $|t_f|$ and $|\Im u|\le|t_f|/2$ the powers of $T$ cancel by Stirling's formula. Elsewhere $T\ll1+|\Im u|$. In weight $j\asymp T$ the bound is $O_{\sigma_0}(T^{1-2\sigma_0}(j+|\Im u|)^{2\sigma_0-1})$. This proves \DL, (22), including any fixed number of derivatives $z\partial_z$. The numerator dependence was extracted before integration. For $c=1$ the Fricke involution returns the coefficients at infinity. On the Eisenstein vector use $(r,s)\mapsto(s,-r)$ in the defining sum of \cite{Young}.

On the continuous spectrum expand \DL, (10). For fixed first variable $r$ the average in the other variable is a Gauss sum. It vanishes unless $c/(c,r)=h_c$ and has modulus at most $1/\sqrt{h_c}$. With $r=(c/h_c)u$ the residue at $s=1\pm it_f$ is a factor of modulus at most $\sqrt{h_c}/c$ times an $L$-value at $1\pm2it_f$ for $\chi^2$ or its conjugate. For $|t_f|\ge1/\log X$ use a logarithmic bound and decay of $\wt\Psi$. For $|t_f|\le1/\log X$ the sum of residues is represented by one integral on $|s-1|=3/\log X$, holomorphic in $|t_f|\le2/\log X$. On this latter boundary sum the $L$-series to $X^B\ge h_c^2$ for a sufficiently large fixed $B$. Periodicity bounds the tail after removing the mean. The mean costs $O(\log X)$. By the maximum principle the total residue is uniformly $\prec_A M\sqrt{h_c}T^{-A}/c$, including coalescing poles at $t_f=0$.
\beginpart{B}{B. Prime differences}{B / Prime differences}
\section{Many prime differences outside a small set}\label{sec:minus}

For a power of two $H=2^k$ put
\[
 R_H^-(h)=\#\{(p,q)\in\mathbb P^2:H<p\le2H,\quad
                  2H<q\le4H,\quad q-p=h\}.
\]
This imposes an upper limit on the primes even though our definition of $E_-(Y)$ does not. We study existence in dyadic intervals. A bound for the exceptions to this property need not imply infinitely many representations of an individual fixed difference.

\begin{mainresult}\label{thm:minus}
For $t=14/125$ and any fixed $0<c<\kappa_0(K)$, for all sufficiently large $H=2^k$,
\begin{equation}\label{eq:minus}
 \#\left\{h\in[H,2H]\cap2\Z:R_H^-(h)<
       c\frac{H\sr(h)}{(\log H)^2}\right\}<2(4H)^t.
\end{equation}
In particular $c=0.000052$ is admissible and $E_-(Y)\ll Y^t$.
\end{mainresult}

The shared input is the estimate \eqref{minimum} before the last application of Cauchy's inequality. An upper bound for $E_+(Y)$ by itself would give no estimate of the required Fourier integral. We spell out the transfer to differences, in the spirit of \cite[Theorem~7.1]{Wang}, to keep track of the intervals, the sign and the dependence on the exponent.

\subsection{Translation of the set of shifts}
Use $X=4H$, $L=\log X$, $b_0=1/4$ and $\lambda=1/8$ in Section~\ref{sec:kernel}. The intervals are now $I=(H,2H]$, $J=(2H,4H]$. Choose $A$ of at least $X^t$ even integers in either of
\[
 [H,3H/2]\quad\text{or}\quad(3H/2,2H].
\]
Translate by $3H$ in the first case and $5H/2$ in the second. Both translations are even for $k\ge2$ and both images lie in $[X,9X/8]$. With $p_A=\ind_A/|A|$ we have $\wh p_{A+b}(\alpha)=e(b\alpha)\wh p_A(\alpha)$. In particular the set
\[
                   \E_A=\{\alpha:|\wh p_A(\alpha)|\ge L^{-5}\}
\]
is unchanged. Only $A$ in the large-spectrum estimate is translated. We will use the actual value $h$ in the singular series.

Fix one ordinary column $D$ and one free column $f$ in \eqref{K}. As in Section~\ref{sec:transfer}, put $W_1=LD$ on eligible integers of one interval and $V_1=Lf$ on those of the other, extending by zero elsewhere. With $\varrho,g$ from that section, $G_1=\wh W_1$ and $F=\wh{V_1-\varrho g}$, we thus have for either assignment
\begin{equation}\label{eq:shiftmin}
    \int_{\E_A}\min(|F|^2,|G_1|^2)\dd\alpha=o(XL^{-5})
\end{equation}
uniformly for the $A$ just described. This is where the threshold on $|A|$ enters.

\subsection{Two facts about a single column}
Write $Q=R_0=\lfloor X^{1/30}\rfloor$. For any interval $U$ in the support interval of $W_1$, and every fixed $B>0$, we need
\begin{align}
  \sum_{u\in U}W_1(u)&=|U|\av D+O(X/L),\qquad \sum_u|W_1(u)|\ll X,\label{eq:hm-mass}\\
  \sum_{d\le Q}\max_{(a,d)=1}\sup_U
  \left|\sum_{\substack{u\in U\\u\equiv a\bmod d}}W_1(u)
     -\frac1{\varphi(d)}\sum_{u\in U}W_1(u)\right|
     &\ll_B X L^{-B} .\label{eq:hm-bv}
\end{align}
Here $|U|$ is length. For clarity we give a proof that also works for a fixed free column, with its own mean. The two estimates do not require a zero hypothesis.

On each of the finitely many cells for $j\le8$ prime factors, the inequalities become linear inequalities in their logarithms upon multiplication by the logarithm of their product. After the other variables have been fixed, the range for a single factor is a union of boundedly many intervals, with endpoints included or excluded as prescribed. Degenerate intervals cause no difficulty since the estimates with variable endpoints apply to both one-sided limits. Write $v$ for the product of the other variables and $T=X/v$. A nonempty range requires $T\ge Z_0$, so $\log T\asymp L$.

For \eqref{eq:hm-mass}, replace prime counting by $dp/\log p$ one variable at a time. The prime number theorem with error $O_A(T/(\log T)^A)$, uniform up to $T$, gives total error $O_A(XL^{8-A})$, including the factor $L$. Indeed each of the at most seven other discrete or continuous sums of reciprocals is $O(L)$. The change of variables in Section~\ref{sec:transfer} gives the required integral. Uniformly for $y\asymp X$, we have $L/\log y=1+O(1/L)$ and $\log Z_0/\log y=s_0+O(1/L)$. The change in the first-share restriction costs $O(1/L)$ in the normalized integral, since the density on the truncated simplex is bounded. The same proof with $|D|$ gives the absolute bound.

For \eqref{eq:hm-bv}, leave all but one factor discrete. For every $d\le Q$ the product $v$ is invertible modulo $d$, so the remaining residue class is $av^{-1}\pmod d$. Apply the Bombieri--Vinogradov theorem with a maximum over endpoints and reduced classes \cite{BV}. Its modulus range suffices since
\[
 Q\le T^{1/2}(\log T)^{-C_A}
\]
for every fixed $C_A$ and sufficiently large $X$, by $s_0/2>1/30$. The main term with $\pi(y)/\varphi(d)$ follows from the one with $\operatorname{li}(y)/\varphi(d)$ by the prime number theorem and $\sum_{d\le Q}1/\varphi(d)\ll L$. For the latter bound expand $d/\varphi(d)=\sum_{b\mid d}\mu_{\rm M}^2(b)/\varphi(b)$ and use the convergence of $\sum_b 1/(b\varphi(b))$. Sum over the other factors as before with $A>B+9$. This proves \eqref{eq:hm-bv}.

\subsection{The main term in both orientations}
On the support interval of $V_1$, take $\varrho(n)$ to be the integral on $(n-1,n]$ of
\[
  \frac L{\log y}\int_{x_1\ge\log Z_0/\log y}f(x)\dd\mu(x)
\]
where the prime atom is included. This is $\av f+O(1/L)$. Its supremum and total variation are bounded. For the variation, split $f$ into positive and negative parts and use monotonicity of the moving cutoff for each part. Set $\varrho=0$ outside the interval.

For $H\le h\le2H$ and $u\in I$ we have $u+h\in J$. The model terms in the two orders are
\[
 \sum_{u\in I}W_1(u)\varrho(u+h)g(u+h),\qquad
 \sum_{v\in J\cap(I+h)}W_1(v)\varrho(v-h)g(v-h).
\]
In each case the overlap has length exactly $H$. Expanding the Ramanujan sums gives
\[
 g(n)=\sum_{\substack{d\le Q\\d\mid n}} w_d,\qquad
 w_d=\frac{\mu_{\rm M}(d)d}{\varphi(d)}
      \sum_{\substack{j\le Q/d\\ (j,d)=1}}
                 \frac{\mu_{\rm M}^2(j)}{\varphi(j)}\ll L^2 .
\]
Indeed $c_q(n)=\sum_{d\mid(q,n)}d\mu_{\rm M}(q/d)$ and the outer coefficient vanishes unless $q$ is squarefree. Divisibility imposes the class $-h$ or $h$ modulo $d$. For $(d,h)>1$ the class contributes nothing since $Q<Z_0$. For $(d,h)=1$ apply \eqref{eq:hm-bv} and partial summation against the appropriate translate of $\varrho$. The total progression error is $O_B(X L^{2-B})$.

The surviving coefficient is exactly
\[
  \sum_{\substack{d\le Q\\(d,h)=1}}\frac{w_d}{\varphi(d)}
     =\sum_{q\le Q}\frac{\mu_{\rm M}^2(q)c_q(h)}{\varphi(q)^2}=S_0(h).
\]
For instance, in the average of $c_q(v\pm h)$ over $v$ in reduced classes modulo $q$, the mean of $e(jv/q)$ for $(j,q)=1$ is $\mu_{\rm M}(q)/\varphi(q)$. The same average of $\ind_{d\mid v\pm h}$ for $d\mid q$ is $\ind_{(d,h)=1}/\varphi(d)$, which proves the identity term by term in $q$. By \eqref{eq:hm-mass} both model sums are
\begin{equation}\label{eq:hm-model}
        S_0(h)\big(H\av D\av f+O(X/L)\big)+o(X).
\end{equation}
The Euler product estimate in Section~\ref{sec:transfer} gives $S_0(h)=\sr(h)+o(1)$ uniformly, since $h\asymp X$. We keep $O(X/L)$ inside the parentheses, so no uniform upper bound for $\sr(h)$ is needed.

\subsection{The error and the count}
\begin{proof}[Proof of Theorem~\ref{thm:minus}]
Counting multiples of $[d,e]$ in the square of the divisor expansion gives
\[
 \sum_{n\le X}|g(n)|^2
   =X\sum_{q\le Q}\frac{\mu_{\rm M}^2(q)}{\varphi(q)}
       +O(Q^2L^4).
\]
The coefficient of $X$ is the mean over a full common period, evaluated by orthogonality of distinct reduced fractions. Parseval gives $\int_{\T}(|G_1|^2+|F|^2)\dd\alpha\ll XL^2$. For the average over $A$ of the error on $v-u=h$, the two integrands are
\[
     \overline{G_1}F\overline{\wh p_A}
             \quad\text{and}\quad G_1\overline F\overline{\wh p_A}.
\]
The conjugations use the reality of the two sequences. On $\T\setminus\E_A$ the integral of the modulus is $O(XL^{-3})$. On $\E_A$ apply Cauchy's inequality to the smaller and the larger of $|G_1|,|F|$. By \eqref{eq:shiftmin} we get at most $\big(o(XL^{-5})O(XL^2)\big)^{1/2}=o(X)$.

Let $K^-(h)$ be the sum of $K(u,u+h)$ on eligible pairs with $u\in I$, and put $\overline S=|A|^{-1}\sum_{h\in A}\sr(h)\gg1$. By linearity, \eqref{eq:hm-model} and the preceding error estimate give
\[
            \frac{L^2}{|A|H\overline S}\sum_{h\in A}K^-(h)
                      =\kappa_0(K)+o(1).
\]
There is no factor two since the order of the primes is fixed by the sign of the difference. Lemma~\ref{lemma:sign} gives $K^-(h)\le R_H^-(h)$. If one half of the interval contained at least $X^t$ failures of the threshold in \eqref{eq:minus}, taking those failures as $A$ would bound the left side by $c(L/\log H)^2\to c<\kappa_0(K)$. This contradicts the uniform asymptotic. The two halves give \eqref{eq:minus}. Finally every missing difference fails the threshold in its block. Sum over $H=2^k\le Y$ and absorb the finitely many small blocks into the constant. Since $t>0$ the geometric sum is $O(Y^t)$.
\end{proof}
\beginpart{C}{C. Three consecutive primes}{C / Three consecutive primes}
\begingroup
\def\secmark#1#2{\section{#1}}
\def\src#1{\textcolor{Teal}{\texttt{\small #1}}}
\def\lead#1{\point{#1}}
\def\atSY#1#2{\href{https://hexagonmath.org/pdf/2612.09623v1\#page=#1}{#2}}
\def\markref#1{\label{tri:#1}}
\def\goref#1#2{\hyperref[tri:#1]{#2}}
\def\noat#1{\ref{tri:#1}}
\def\eqnoat#1{\eqref{tri:#1}}
\def\SY{\textup{SY}}
\def\ind{\mathbf{1}}
\def\dd{\,\mathrm{d}}
\def\E{\mathbb E}
\def\ls{\lambda_{\rm s}}
\def\Vs{V_{\rm s}}
\def\old{\mathcal P_0}
\def\ext{\mathcal A}
\def\allp{\mathcal P}
\def\HH{\mathcal H}
\def\UU{\mathsf U}
\def\sine{\mathcal S}
\def\cp{C_8}
\def\fp{F_0}
\def\nn{\mathcal N_X}
\def\diag{\operatorname{diag}}
\def\ii{\mathrm i}

\secmark{The span and the eight additional pairs}{The span}\markref{intro}
Maynard \cite{May} proved the finiteness of
$H_2=\liminf_{n\to\infty}(p_{n+2}-p_n)$.
Polymath \cite{Pol} gave $H_2\le398\,130$.
One can use a tuple wider than the target interval if the sieve also
controls how often two of the primes are too far apart. Kapila
\cite{Kap} used such penalties to give $H_2\le19\,844$.
Song and Yue \cite{SYprev,SY} obtained successively $16\,192$ and
$16\,158$. In Part C, \SY{} followed by a number refers to a definition
or result in version 1 of \cite{SY}.

\begin{mainresult}\markref{main}
There are infinitely many $n$ for which $p_{n+2}-p_n\le 16\,156$.
\end{mainresult}

The improvement is a refinement of the sieve calculation in \SY{}.
We use its analytic estimates as cited results, in particular the estimates
in arithmetic progressions, its uniform two-prime bound and its estimate
for the original pairs. We give the changes to the analytic argument in
Sections~\noat{reduction}--\noat{interp} and the finite estimates that make
the change of span possible in Sections~\noat{mass}--\noat{checks}.
The surplus over $2$ guaranteed by \SY{} \atSY{202}{7.23} is $0.0000121006$.
Our bound for the cost of the new pairs is just over $0.000040$.
We therefore sharpen the lower bound for the prime average while
keeping the Selberg weight fixed. We optimize the interpolation
fractions and the accuracy of the early lower masses jointly. We combine the contributions of a list of
prime factors before bounding its loss. This preserves cancellations
which can be lost when successive changes to a test are bounded separately.

\subsection{The tuple}
Use \SY{} \atSY{4}{2.11} and \atSY{167}{5.1}, following the narrow tuple construction in
\cite{Suth}. Start with $[401,8647]\cap\mathbb Z$ and remove the multiples
of $p_2,\dots,p_{47}$ and the classes $b\bmod p$ for
\[
\begin{gathered}
(p,b)=(251,0),(257,232),(269,137),(271,70),(311,6),\\
(337,117),(433,391),(443,206),(569,109).
\end{gathered}
\]
This leaves $1\,990$ integers. For each of $p_{48},\ldots,p_{295}$ in
order, if all classes occur, delete a class of minimum size, breaking ties
by its least element. Write the survivors as $\xi_1<\cdots<\xi_k$ and put
$a_i=2(\xi_i-401)$. We obtain $k=1941$, $a_1=0$ and $a_k=16\,492$.
The tuple $\HH=(a_i)$ is admissible. It misses the odd class modulo $2$,
a class by construction at each odd prime up to $k$, and a class by counting
at every larger prime.

\subsection{Two different sets of pairs}
Write $\allp(d)=\{(i,j):i<j,\ a_j-a_i>d\}$, and set
\[
 \old=\allp(16\,158),\qquad \allp=\allp(16\,156),\qquad
 \ext=\allp\setminus\old .
\]
There are $470$ pairs in $\old$ and $478$ in $\allp$. The trial function
continues to use $\old$ throughout. Only the quantity being averaged uses
$\allp$. In particular the types $\epsilon_i$ of \SY{} \atSY{4}{2.12} do not change.
If $d_i^+,d_i^-$ count pairs in $\old$ starting and ending at $i$, respectively,
then
\[
 \epsilon_i=\min\{13,\lfloor 2d_i^+/5\rfloor+\ind_{d_i^+>20}\}
 +\max\{0,\lfloor(2d_i^--4)/7\rfloor,\lfloor(9d_i^--50)/20\rfloor\}.
\]
The following is the complete list of $\ext$. The last column is an upper
bound in units of $10^{-12}$, proved in Section~\noat{checks}.
Indices of shifts in the text start at $1$.
\begin{center}
\small\renewcommand{\arraystretch}{1.09}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr@{\qquad}r}
\hline
$i$&$j$&$a_i$&$a_j$&$\epsilon_i$&$\epsilon_j$&pair cost\\ \hline
 2&1909&16&16174&13&0&408505\\
 5&1915&76&16234&11&0&1869421\\
 6&1917&84&16242&10&0&3193455\\
10&1920&114&16272&9&2&4326873\\
14&1923&132&16290&7&3&6383288\\
16&1928&172&16330&5&4&11169166\\
18&1930&196&16354&4&5&11167742\\
31&1940&322&16480&0&11&1872730\\ \hline
\end{tabular}
\end{center}
The tuple and the list can be checked by the deletion algorithm and two
nested loops over $i<j$ (\src{instance.py}).
For $P_i(n)=\ind_{\{n+a_i\ {\rm prime}\}}$ consider
\begin{equation}\markref{score}
 C(n)=\sum_{i=1}^k P_i(n)-\sum_{(i,j)\in\allp}P_i(n)P_j(n).
\end{equation}
If $C(n)>2$, list the $r\ge3$ hits as $z_1<\cdots<z_r$.
If every $z_{j+2}-z_j$ exceeded $16\,156$, we would have subtracted
at least $r-2$ distinct pairs. Thus some interval of length $16\,156$
contains at least three primes. Its first three primes are consecutive
in the full sequence, even if some of them are outside the tuple.
It remains to obtain $C(n)>2$ for arbitrarily large $n$.

\secmark{Reduction to two finite estimates}{Sieve reduction}\markref{reduction}
We first describe the numerical margin needed. All terminating decimals
in inequalities are exact. Put
\[
 b=k-1,\qquad \lambda=0.2713925,\qquad \ls=0.2714175,\qquad
 T=3400/8192,\qquad m=4060.
\]
Write $S(y)=\sum_j y_j$, $I(G)=\int G^2$, and write $M_i,M_{ij}$ for
integration in the indicated coordinates. Integrals in the sieve variables
use Lebesgue measure on the nonnegative orthant.

\subsection{Trial function and its restriction}
Use precisely $\fp$ of \SY{} \atSY{3}{2.1}--\atSY{5}{2.16}, with its numerical data from
\SY{} \atSY{203}{7.25}--\atSY{204}{7.27}. Section~\noat{tensor} gives the formulas used in our
calculation. It is supported in $[0,T]^k$ with $S\le1$.
For any number of remaining variables set
$Y(r)=\sum_{y_j<r}y_j$. Use the eight pairs $(r,h)$ of \SY{} \atSY{141}{4.38}--\atSY{141}{4.40},
namely $(r_j,a_j^*)$ for $0\le j<7$ and $(0.0007,0.10)$.
In $[0,T]^n$ set
\[
 R_n(t)=\{y:S(y)\le t,\ S(y)-Y(r)+h\le t\ \text{for all eight pairs}\},
 \qquad E=\bigcup_{r,h}\{Y(r)<h\}.
\]
Define
$F=\fp\ind_{R_k(1)}$, $V(x)=F(x/\lambda)$ and $\Vs(x)=F(x/\ls)$.
For $0\le l\le m$ let $t_l=(61476+l)/65536$, $I_0=[0,t_0]$,
$I_l=(t_{l-1},t_l]$ for $l>0$. In the remaining $b$ variables let
$G_l=\{y\in[0,T]^b:S(y)\in I_l\}\setminus E$ for $l<m$ and let $G_m$
be the rest of the cube. Write
\[
 Q_l=\frac{\sum_i\int_{S(y)\in I_l}(M_i\fp(y))^2\dd y}{I(\fp)},\qquad
 Q_l^*=\frac{\sum_i\int_{G_l}(M_i F(y))^2\dd y}{I(\fp)} .
\]
For \emph{any} numbers $-250<p_l\le1$ for $0\le l\le m$ we have
\begin{equation}\markref{cut}
 0<I(F)\le I(\fp),\qquad
 \sum_l p_l Q_l^*>\sum_l p_l Q_l-5\cdot10^{-8}.
\end{equation}
Indeed, in the proof of \SY{} \atSY{142}{4.45} the integrands agree off $E$ since
inserting a variable cannot decrease $Y(r)$. On $E$ only the upper bound
$1$ for the old coefficient and the lower bound $-250$ for the new one
are used. The Cauchy--Schwarz estimate there, using \SY{} \atSY{132}{4.25} and \atSY{141}{4.42},
bounds the loss by
\[
 \frac{251(1889\cdot0.0046^2+52\cdot0.0072^2)\,1.5\cdot10^{-11}}
 {0.0039\cdot0.95}<5\cdot10^{-8}.
\]
Positivity of $I(F)$ is part of \SY{} \atSY{142}{4.45}.

\subsection{A common sequence of weights}
Use \SY{} \atSY{7}{2.30}--\atSY{8}{2.32}. Thus $W_X=\prod_{p\le\log\log\log X}p$,
$\nn$ consists of $n\in[X,2X)$ in a class $\nu_X\bmod W_X$ on which
each $n+a_i$ is coprime to $W_X$, and
$D_X=(X/W_X)(W_X/(\varphi(W_X)\log X))^k$.
By \SY{} \atSY{146}{4.62} at scale $\ls$ as in \SY{} \atSY{188}{7.3} there are sums $U$
of smooth real tensors, with marginal decompositions
$M_i U=\sum_l B_{i,l}$, such that in $L^2$
\begin{equation}\markref{approx}
 U\longrightarrow\Vs,\qquad
 B_{i,l}(x)\longrightarrow H_{i,l}(x)=(M_i\Vs)(x)\ind_{G_l}(x/\ls).
\end{equation}
Each tensor for $U$, respectively $B_{i,l}$, has a box of upper endpoints
bounded coordinatewise by $\ls y+10^{-12}\ind$ for one $y\in R_k(1)$,
respectively $y\in R_b(t_l)$. These are the boxes used below.
Indeed the support conditions follow from the restrictions just defined.
One approximates on boxes of mesh below $10^{-12}$, defining the last
piece by subtraction.

For a tensor sum $U$ put $\psi_U(x)=\int_{z\ge x} U(z)\dd z$ with
coordinatewise order, and use the square $w_U(n)=A_U(n)^2$ of
\[
 A_U(n)=\sum_{d_j\mid n+a_j\ (1\le j\le k)}
       \left(\prod_j\mu(d_j)\right)\psi_U((\log_X d_j)_j).
\]
Here $\mu$ is the M\"obius function. The sum with position $i$ missing
is written $A_{i,B}$ for a function $B$ of $b$ variables.
For each fixed $U$, \SY{} \atSY{8}{2.35} and \atSY{144}{4.57} give
$D_X^{-1}\sum_{\nn}w_U\to I(U)$ since $2(\ls+k10^{-12})<1$.
For any quantity $f(n)$ let $P_U(f)$ denote the lower limit as $X\to\infty$
of its weighted mean on $\nn$. Take the limits in \eqnoat{approx} only
after this lower limit.

\begin{proposition}\markref{single}
The coefficients $p_l$ of Section~\noat{interp} lie in $(-250,1]$ and satisfy
\begin{equation}\markref{singlebound}
 \liminf_{U\to\Vs}P_U\Big(\sum_iP_i\Big)
 \ \ge\ \ls\,\frac{I(\fp)}{I(F)}\sum_{l=0}^m p_l Q_l^* .
\end{equation}
\end{proposition}

\begin{proposition}\markref{numbers}
With $\Omega$ from \SY{} \atSY{155}{4.69} and
$T_{ij}(G)=2\int_{S(x)\le0.28}\Omega(x)(M_{ij}G(x))^2\dd x$, we have
\begin{equation}\markref{cert}
 \sine:=\sum_{l=0}^m p_l Q_l>7.371757375737,\qquad
 \cp:=\sum_{(i,j)\in\ext}\frac{T_{ij}(V)}{\lambda^k I(\fp)}<0.000040391180 .
\end{equation}
\end{proposition}

\noindent Proposition~\noat{single} follows from the test and matrix arguments
below. Proposition~\noat{numbers} is the computer-assisted part of the proof.
For comparison, inserting the earlier lower bound $7.37163490495$ from
\SY{} \atSY{202}{7.22} into the following calculation with the eight additional costs
would leave the lower estimate below $2$.

\begin{proof}[Proof of Theorem~\noat{main} from the two propositions]
Put $\rho=\lambda/\ls$ and $\widehat U(z)=U(z/\rho)$.
By \SY{} \atSY{164}{4.74}, for \emph{every} $i\ne j$,
\[
 \limsup_{X\to\infty}D_X^{-1}\sum_{n\in\nn}P_i(n)P_j(n)w_U(n)
 \le 1.0005\,\rho^{-k}T_{ij}(\widehat U).
\]
Here $\widehat U\to V$ in $L^2$. Integration over two bounded fibres is
continuous in $L^2$ by Cauchy--Schwarz, and $\Omega$ is bounded on
$S\le0.28$. Thus $T_{ij}(\widehat U)\to T_{ij}(V)$. By \SY{} \atSY{138}{4.37} and \atSY{166}{4.77},
$\sum_{(i,j)\in\old}T_{ij}(V)/(\lambda^k I(\fp))<C_*$
with $C_* = 0.000778213347$. All sums are finite.
Since $I(\Vs)=\rho^{-k}\lambda^k I(F)$, the lower limit of
$P_U(C)$ is at least
\begin{equation}\markref{balance}
 \frac{I(\fp)}{I(F)}
 \left\{\ls\left(\sine-5\cdot10^{-8}\right)-1.0005(C_*+\cp)\right\}
\end{equation}
by \eqnoat{cut} and \eqnoat{singlebound}.
With $C_*+0.000040391180=0.000818604527$, the expression in
braces exceeds
\[
 \begin{aligned}
 &0.2714175(7.371757375737-0.00000005)-1.0005\cdot0.000818604527\\
 &\hspace{20mm}=2.0000049301289586975>2 .
 \end{aligned}
\]
The ratio preceding it is at least one. Hence some fixed $U$ has
$P_U(C)>2$. Its weights are nonnegative and have positive total for all
large $X$, so \eqnoat{score} exceeds $2$ for arbitrarily large $n$.
Section~\noat{intro} gives the result.
\end{proof}

\secmark{Tests at the transition}{Distribution estimates}\markref{tests}
We use the functions of \SY{} but will need only one choice of their
auxiliary parameter and a simpler range of distribution estimates.
The modification in this section costs a small part of the final margin.

\subsection{Which distribution statements are used}
Fix $i$. We recall the meaning of a test at level $s$ (\SY{} \atSY{62}{2.151}--\atSY{62}{2.153}).
It is a uniformly bounded function $f$ supported in $[X+a_i,2X+a_i)$,
with all prime factors on its support greater than $X^{0.0598}$ for
large $X$, and total mass
$\sum_n f(n)=(\mu_f+o(1))X/\log X$. It satisfies
\[
 \sum_{q\in\mathcal Q^\natural(s)}\tau(q)^B
 \max_{a\in\HH_i(q)}
 \left|\sum_{n\equiv a\bmod q}f(n)-
       \frac1{\varphi(q)}\sum_{(n,q)=1}f(n)\right|
 \ll_{A,B} X(\log X)^{-A}
\]
for fixed $A,B>0$. Here $\tau(q)$ is the divisor function.
Use the modulus families of \SY{} \atSY{9}{2.41}, \atSY{46}{2.122} and \atSY{62}{2.151}.
The classes $\HH_i(q)$ reduce to $\nu_X+a_i$ at primes of $(q,W_X)$
and to nonzero differences $a_i-a_j$ at other primes of $q$.
An empty maximum is zero.
We use the following specific inputs from \SY{}.
\begin{itemize}
\setlength\itemsep{2pt}
\item The support, order and distribution statements of \atSY{171}{6.5} and \atSY{175}{6.9}
for the lower tests, and \atSY{190}{7.5} and \atSY{191}{7.6} for the selected differences.
We use the distribution assertion of \atSY{191}{7.6} as stated only from index
$1626$ onwards. Below that index we justify the levels separately.
\item The majorant $G_i^\#$ and the nonnegative functions
$\widetilde P_{i,j}^\#$ of \atSY{192}{7.7}--\atSY{196}{7.11}, with $d=4071$, including
the upper mass bounds $C_r^\#$ of \atSY{196}{7.11} without modification.
\item The passage from distribution to mixed divisor sums in \atSY{145}{4.58},
\atSY{178}{6.15}, \atSY{186}{6.48} and \atSY{188}{7.3}. We spell out the rows needed here in
Section~\noat{interp}.
\end{itemize}
These inputs retain the dependencies of \SY{}. In particular, \SY{} \atSY{8}{2.39}
asserts that every Dirichlet $L$-function is nonzero throughout
$\Re s>1/2$ apart from the principal pole. We use this result as cited
there. See also Sutherland's report \cite{GRH} on the verification
of the shorter proof.

\subsection{Repeating one lower test}
Let $-495\le w\le m$ and set
\[
 b^\circ_w=\lambda\left(1+\frac{61476+w}{65536}\right)+0.0000020004,
 \qquad
 b^{\rm s}_w=\ls\left(1+\frac{61476+w}{65536}\right)+0.0000020004 .
\]
Use the same formula for $b^\circ_{w+12}$ when it occurs.
Write $f_w=F^-_{i,w}(0)$ from \SY{} \atSY{174}{6.8} and $U_w=U_{i,w}$ from
\SY{} \atSY{189}{7.4}, extended by zero outside $1625\le w\le4059$.
The choice $c=0$ is available throughout since $j_{1941}(0)=4071$.
To distinguish these functions from the smooth approximation $U$
we always write the subscript on $U_w$.

\begin{lemma}\markref{shift}
Change only the following entries in the original sequences.
\[
 \widehat f_{1625}=f_{1626},\qquad
 \widehat U_{1624}=U_{1625},\qquad \widehat U_{1625}=0 .
\]
Then $\pi_{a_i}\ge\widehat f_{-495}\ge\cdots\ge\widehat f_m$,
where $\pi_{a_i}$ is the prime indicator in the shifted interval, and
$0\le \widehat U_w\le \widehat f_w-\widehat f_{w+1}$ for $w<m$.
Each $\widehat f_w$ and each nonzero $\widehat U_w$ is a test at
a level strictly exceeding $b_w^{\rm s}$. This assertion can be
obtained without \SY{} \atSY{60}{2.149} or \atSY{61}{2.150}.
\end{lemma}

\begin{proof}
The order is the pointwise part of \SY{} \atSY{175}{6.9} and \atSY{190}{7.5}. Indeed
$f_{1624}-f_{1626}\ge f_{1625}-f_{1626}\ge U_{1625}$,
and the next difference vanishes. The support and masses are unchanged
for each function used. For $w\ge1626$ use \SY{} \atSY{171}{6.5}, \atSY{175}{6.9} and \atSY{191}{7.6}
at $d_w^->b_w^{\rm s}$, and use $d^-_{1626}$ also for
$\widehat f_{1625}$. The cited parts of these proofs use the later
range of levels.

For $w\le1624$ keep the removal threshold of \SY{} \atSY{174}{6.8}. Write
\[
\begin{aligned}
 d_w^-&=\max(0.525,b^\circ_{w+12}+10^{-8}),&
 t&=d_w^-+2\cdot10^{-7},\\
 \tau_w&=\max(0.4000001,10^{-8}(\lceil10^8(4t-1.701611)\rceil+1)),\\
 d'_w&=\max(0.525,d_w^- -4\cdot10^{-7}),&
 t'&=d'_w+2\cdot10^{-7}.
\end{aligned}
\]
Only the level requested in the distribution estimate is reduced to $d'_w$.
Put $t_3=\max(0.53158,t')$ and, as in \SY{} \atSY{23}{2.84}, put
\[
 w_*(t)=\min\left\{0.145,\frac{1-t-8(2t-1)/3-0.000010}{2},
                  \frac{9-15t}{7}-0.000003\right\}.
\]
We need the following inequalities for $w\le1624$.
\begin{equation}\markref{early}
\begin{aligned}
 d'_w-b_w^{\rm s}&>2.32\cdot10^{-7},&
 \tau_w-(4t'-1.7016098)&\ge4.1\cdot10^{-7},\\
 \tau_w+0.1406796&<1-\tau_w,&
 1-\tau_w-0.215&>2t'-0.74997,\\
 \tau_w&<0.300004+4(t_3-0.5),&
 w_*(t_3)-(3\tau_w-1)/2&>0.0000285 .
\end{aligned}
\end{equation}
Indeed $d'_w-b_w^{\rm s}\ge b_{w+12}^\circ-b_w^{\rm s}-3.9\cdot10^{-7}$,
whose right side is minimized at $1624$. By the ceiling rule,
\[
 \max(0.4000001,4t'-1.70160939)\le\tau_w\le
 \max(0.4000001,4t'-1.70160938),
\]
since $t-t'=4\cdot10^{-7}$ unless $d'_w=0.525$, when $\tau_w=0.4000001$.
Use also the endpoint bounds $t_3<0.53274874$ and
$\tau_w\le\tau_{1624}=0.42938555$ and the monotonicity of $w_*$.
All $d'_w$ are below $s_0$ of \SY{} \atSY{62}{2.151}. The families
$\mathcal Q_0^*(s)$ increase with $s$ by \SY{} \atSY{9}{2.41} and \atSY{46}{2.122}.

Keep the decomposition, boundary and repeated-factor estimates,
and coefficient hypotheses of \SY{} \atSY{175}{6.9} (see also \SY{} \atSY{10}{2.52}, \atSY{69}{3.14}--\atSY{69}{3.15}).
Factor lengths are logarithms to base the integer being factored,
hence exponents to base $X$ up to $o(1)$ after separation.
Keep $a=\alpha_{1822}=0.4296602$, $s=s_{1822}=0.1406796$.
\begin{enumerate}
\setlength\itemsep{2pt}
\item A subset already balanced at $a$ or a low subset witnessing
removal gives a split with smaller exponent at least $\tau_w-o(1)$.
For the terms with a single free factor, start with the low product
of length at most $a+o(1)$. If necessary append successive small parts
of size at most $s+o(1)$ until the first crossing of $\tau_w$.
By \eqnoat{early} this gives an exponent at most $1-\tau_w+o(1)$.
In each split use \SY{} \atSY{48}{2.124} at $t'$ since its lower threshold is
$4t'-1.7016098$.
\item Without a crossing, a prime set aside in the one-factor case has
length at most $a/2<0.215$. The smooth factor has exponent at least
$1-\tau_w-0.215-o(1)$, sufficient for \SY{} \atSY{9}{2.48}.
\item In the three-factor case each pair of whole blocks has length
at least $1-a-o(1)>\tau_w$. For a smooth pair below $\tau_w$ restore
small parts until the first crossing. A pair between $\tau_w$ and
$1-\tau_w$ already gives a split. Otherwise every smooth pair has
exponent at least $1-\tau_w-o(1)$. Adding the three inequalities
bounds the remaining exponent by $(3\tau_w-1)/2+o(1)$.
Now \eqnoat{early} gives both hypotheses of \SY{} \atSY{23}{2.84} at $t_3$,
and $t_3-2\cdot10^{-7}\ge d'_w$.
\end{enumerate}

It remains to justify the level for $\widehat U_{1624}$.
Keep the actual region of $U_{1625}$ in \SY{} \atSY{189}{7.4}.
The subtracted term $J_{1626}$ already has the higher level by the
proof of \SY{} \atSY{171}{6.5}.
The three-block decomposition in the proof of \SY{} \atSY{191}{7.6} uses
$q(1626)=0.2891786>a-s$, $\bar A_{1626}=0.4294212<a$ and
$\bar H_{1626}>(4a-1)/3$. Both unions of the first block with
another are minimal high, and $z>(1-x)/2>2(a-x)$ makes the third
block a singleton in that decomposition. Subtract the counts with
the first block split, and with the first a singleton and the second
split. Removing the smallest prime of a split block leaves a low
product and the removed length is below $0.215$.
Use $\tau_{1624}=0.42938555$ for crossing in this argument.
This threshold occurs only in the distribution proof, so the region
has not changed. The full count uses step 3 and the two subtractions
use steps 1 and 2. This gives the level $d'_{1624}$ as required.
\end{proof}

\secmark{A lower bound for the prime average}{Quadratic forms}\markref{interp}
We follow the coupled quadratic forms of \SY{} \atSY{197}{7.13}--\atSY{201}{7.18}. We give
the argument because both the test indices and the mass bounds change.

\subsection{Data needed from the tests}
Use the functions in Lemma~\noat{shift}. Let $\nu_w$ be the lower
mass $b_w^{\rm p}$ of \SY{} \atSY{189}{7.4} for $1625\le w\le4059$ and zero otherwise.
Set $\nu'_{1624}=\nu_{1625}$, $\nu'_{1625}=0$ and
$\nu'_w=\nu_w$ elsewhere. Put
\[
 b_w=\sum_{v\ge w}\nu'_v,\qquad
 D_j=\min(d_j^++0.000078,d_{4071}^++0.000052),
\]
\[
 h(w)=\min\{j\in[1825,4071]:D_j>b_w^{\rm s}\}.
\]
Here and below the indices of tables are integers. The levels $d_j^+$
are those of \SY{} \atSY{64}{3.1} and \atSY{98}{3.41}. Since $D_{4071}>b_m^{\rm s}$ the minimum
exists. To distinguish the numerical levels $D_j$ from the function $D$
in the trial weight we always include $j$.
By \SY{} \atSY{193}{7.8}--\atSY{196}{7.11} the upper test $G=G_i^\#$ has level $D_{4071}$,
and the nonnegative tests $g_j=\widetilde P_{i,j}^\#$ have levels $D_j$.
Moving $U_{1625}$ has preserved their pointwise inequality
\begin{equation}\markref{uppertest}
 \pi_{a_i}+\tfrac12\sum_w\widehat U_w+
 \sum_{j=1825}^{4071}g_j\le G .
\end{equation}
We will use numbers $r_w,c_w$ independent of $i$ such that
\begin{equation}\markref{testsizes}
 r_w\le \mu_{\widehat f_w},\qquad 0\le\nu'_w\le\mu_{\widehat U_w},
 \qquad c_w\ge\mu_G-\sum_{j=h(w)}^{4071}\mu_{g_j}.
\end{equation}
We take $c_w=C^\#_{h(w)}$ from \SY{} \atSY{196}{7.11}.
Sections~\noat{mass}--\noat{geometry} give the remaining bounds.

\subsection{Which entries have limits}
Write $y_l=\|H_{i,l}\|_2^2$. For a test $f$, or the prime indicator,
form the matrix with $(l,p)$ entry
\[
 D_X^{-1}\sum_{n\in\nn} f(n+a_i) A_{i,B_{i,l}}(n)A_{i,B_{i,p}}(n).
\]
It is positive semidefinite whenever $f\ge0$. For a test of level $s$,
the entry tends for fixed approximation to $\mu_f\int B_{i,l}B_{i,p}$
provided
\begin{equation}\markref{level}
 v(t_l)+v(t_p)=b^{\rm s}_{l+p-m}<s,\qquad
 v(t)=\ls t+0.0000010002 .
\end{equation}
We extend the affine formula for $b^{\rm s}$ to all indices in this identity.
Here is why the mixed sum calculation applies. Expand the two sums.
For compatible divisor vectors the modulus is
$q=W_X\prod_{j\ne i}[d_j,e_j]$, with squarefree, pairwise coprime
least common multiples prime to $W_X$ for large $X$.
It belongs to $\mathcal Q^\natural(s)$ by the padding argument in
\SY{} \atSY{178}{6.15} and \atSY{188}{7.3}, now with exactly $1940$ entries per list.
The residue class is one of $\HH_i(q)$. The number of assignments per
prime outside $W_X$ is at most $3b$, so the discrepancy weighted by the
bounded primitives costs $o(D_X)$. Removing coprimality from the mean
costs $O(X^{1-0.0598}\log X)$ before division by $\varphi(q)$
for each $q$. Its total is $o(D_X)$ by
$\sum_{q\le X}\tau(q)^B/\varphi(q)\ll(\log X)^{O_B(1)}$.
The remaining totient sum is exactly the one in \SY{} \atSY{145}{4.58} and \atSY{186}{6.48},
with normalization
$X(W_X/(\varphi(W_X)\log X))^b/(D_X\varphi(W_X)\log X)=1$.
This proves the assertion. By disjointness in \eqnoat{approx} the
iterated limit of the entry is then $\mu_f y_l\ind_{l=p}$.
Call such entries prescribed.

For fixed $U$ choose a sequence in $X$ realizing the lower limit of
the mean of $\sum_i P_i$. On a prime at position $i$ the divisor
there must be $1$ in a nonzero term since $\ls T+10^{-12}<1$.
Thus $A_U=\sum_l A_{i,B_{i,l}}$ there.
All entries for $G$ are prescribed. By \eqnoat{uppertest} its diagonal
bounds those for the prime indicator and half of each $\widehat U_w$.
Cauchy--Schwarz bounds the remaining entries. As in \SY{} \atSY{187}{6.52} and \atSY{197}{7.13},
pass first to subsequences in $X$ and then along \eqnoat{approx}
realizing the outer lower limit. There are finitely many matrices, and
the inner limits stay bounded by \eqnoat{approx}. We obtain simultaneous
limits $R_i$ for the primes and $A_{i,w}$ for the selected functions.
In particular
\begin{equation}\markref{limits}
 I(\Vs)\liminf_{U\to\Vs}P_U\Big(\sum_iP_i\Big)
      =\sum_i R_i[\ind],\qquad B[z]=z^\top Bz.
\end{equation}

\subsection{Three inequalities}
Suppress $i$ and use $R=R_i$, $A_w=A_{i,w}$. For $0\le u\le495$
put $m_u=m-u$ and let $E_u$ be the subspace supported on
$0\le l\le m_u$. Set
\[
 L_u=\diag(r_{l-u}y_l),\quad B_u=\diag(b_{l-u}y_l),\quad
 C_u=\diag(c_{l-u}y_l),\quad
 M=\sum_w\frac{\nu'_w}{\mu_{\widehat U_w}}A_w ,
\]
using zero for a zero denominator. On $E_u$ we claim
\begin{equation}\markref{three}
 M\succeq B_u,\qquad R-M\succeq L_u-B_u,\qquad R+\tfrac12 M\preceq C_u.
\end{equation}
Indeed, for $p\le m_u$ and $l\le u+w$, \eqnoat{level} holds for
$\widehat f_w$ and $\widehat U_w$. Thus $A_w$ has prescribed rows
through $u+w$ on $E_u$. Its remaining principal block is positive
semidefinite. Summing the prescribed diagonals with the stated factors
gives $B_u$.

For the next inequality expand
$\widehat f_{-u}=\widehat f_{m_u-u}+
 \sum_{l=0}^{m_u-1}(\widehat f_{l-u}-\widehat f_{l+1-u})$.
The last test in the chain has every row prescribed. In the difference
at $l$, split off
$(\nu'_{l-u}/\mu_{\widehat U_{l-u}})\widehat U_{l-u}$.
Both parts are nonnegative, and rows through $l$ are prescribed for
each. Keep these rows and the remaining square of the split-off part.
The other remaining square is nonnegative even before taking limits,
so its convergence is unnecessary. The prescribed diagonal telescopes
at each $l$ to $\mu_{\widehat f_{l-u}}y_l$. The extra squares sum to
$M-B_u$. This proves the second inequality since
$\pi_{a_i}\ge\widehat f_{-u}$.
Finally apply \eqnoat{uppertest}. For each $g_j$ the prescribed rows
include all $l$ with $j\ge h(l-u)$. Discard the remaining nonnegative
square and use \eqnoat{testsizes}. The factors in $M$ lie in $[0,1]$,
which proves the last inequality.

\subsection{Scalar recursion}
Write $[x]_d=10^{-d}\lfloor10^d x\rfloor$ and
$\lceil x\rceil_d=-[-x]_d$. Put $B_{-1}=0$. Let $n_0,\dots,n_{495}$
be the integers of \src{interpolation.log}, in that order. They obey
$0<n_u<10^6$ for $u<495$, $n_{495}=10^6$ and $\sum n_u=4419306$.
Set
\[
 \chi_u=10^{-6} n_u,\qquad
 \sigma_u=\prod_{0\le j<u}(1-\chi_j),\qquad
 \zeta_u=\frac3{2+\sigma_u}.
\]
Define $P_u=R-M+\zeta_u(M-B_{u-1})$. For $u<495$ write
$x=\chi_u$, $Y=xZ+(1-x)W$, $D=Z-W$ for $Z\in E_u$,
$W\in E_{u+1}$. Since $N=M-B_u\succeq0$ and
$1/\zeta_{u+1}=(1-x)/\zeta_u+2x/3$, Cauchy--Schwarz gives
\[
 (1-x)\zeta_{u+1} N[Y-xD]\le\zeta_u N[Y]+\tfrac32 x(1-x)N[D].
\]
Expand $(R-M)[Y]$ by the quadratic identity for a convex combination.
Use \eqnoat{three} on $Z,D$ to obtain
\begin{equation}\markref{step}
\begin{aligned}
 P_u[Y]\ge {}&\zeta_u(B_u-B_{u-1})[Y]+x(L_u-B_u)[Z]\\
              &+(1-x)P_{u+1}[W]-x(1-x)(C_u-\tfrac32B_u)[D].
\end{aligned}
\end{equation}

Fix $l$, start at $u=s_l=\min(495,m-l)$ and descend to zero.
Write $w=l-u$, $a=r_w-b_w$, $d=c_w-\tfrac32 b_w$,
$\delta=b_w-\ind_{u>0}b_{w+1}$ with $b_{m+1}=0$, and $x=\chi_u$.
Set
\begin{equation}\markref{rec}
 H=\frac{x}{d-a}+
 \begin{cases}(1-x)/(d-p_{l,u+1})&u<s_l,\\0&u=s_l,\end{cases}
 \qquad
 p_{l,u}=[d-1/H+[\zeta_u]_{12}\delta]_{12}.
\end{equation}
All denominators are positive, checked by integer comparison at each
of $1\,891\,496$ steps (\src{prices.py}). Put $p_l=p_{l,0}$ for the sieve coefficients.

\begin{proof}[Proof of Proposition~\noat{single}]
We prove $P_u[Y]\ge\sum_{l\le m_u}p_{l,u}y_lY_l^2$ by descent.
For $u=495$, write
$P_u=R-M+\zeta_u(M-B_u)+\zeta_u(B_u-B_{u-1})$
and use \eqnoat{three} with $x=1$.
In \eqnoat{step} choose
\[
 Z_l=\frac{Y_l}{H(d-a)},\qquad
 W_l=\begin{cases}Y_l/(H(d-p_{l,u+1}))&u<s_l,\\0&u=s_l.\end{cases}
\]
Then $W\in E_{u+1}$ and $xZ+(1-x)W=Y$.
After the inductive bound the three terms involving $Z,W,D$
contribute at least $(d-1/H)y_lY_l^2$ in coordinate $l$.
Indeed $Y_l^2+x(1-x)D_l^2=xZ_l^2+(1-x)W_l^2$.
Both roundings in \eqnoat{rec} are downwards since $\delta\ge0$.
This proves the induction. Now $P_0=R$ and
$\sum_i y_l=\ls^{k+1}I(\fp) Q_l^*$ by scaling. Apply \eqnoat{limits}.
The minimum, maximum and sum of $10^{12}p_l$ obtained from the mass
bounds below are, respectively,
\[
 -212686006017233,\qquad 999999983012,\qquad 1715982333112499 .
\]
In particular \eqnoat{cut} applies.
\end{proof}

\secmark{Bounds for the test masses}{Test masses}\markref{mass}
The rest of the proof establishes the numerical inequalities used above.
We specify each finite sum, its direction of rounding and its connection
to the cited test. This avoids treating an optimized numerical value of a
sieve quotient as an analytic input.

\subsection{Coordinates and parameters}
For a squarefree integer $a$ in the shifted interval put
$x_i=\log_a q_i$ for its prime factors $q_1<\cdots<q_n$.
By \SY{} \atSY{10}{2.53} the measure for its mass is
\begin{equation}\markref{measure}
 \dd\omega_n(x)=\frac{\dd x_1\cdots\dd x_{n-1}}{x_1\cdots x_n}
 \quad\text{on}\quad 0<x_1<\cdots<x_n,\quad \sum_i x_i=1 .
\end{equation}
There is no factorial on this ordered simplex. The functions have support
bounded away from zero in each variable. The formula extends to the affine
pieces below by upper and lower step approximations. Boundaries of positive
codimension may be ignored.

Use the constants $d_j$ from \SY{} \atSY{9}{2.46}, \atSY{98}{3.41}, and write $\UU_a(b)$ for
the $a$ bits starting at offset $b$ in the binary expansion of the
constant in \SY{} \atSY{203}{7.25}, counted from zero. In \src{seed.log} each digit encodes six bits,
most significant first, in the order $0$--$9$, A--Z, a--z, $+$, $/$.
Explicitly
\[
 10^7d_j=\begin{cases}
 \lceil2708836(127030+j)/65536\rceil+39&0\le j\le4060,\\
 \UU_{23}(2000+23(j-4061))&4061\le j\le4071 .
 \end{cases}
\]
Put $d_j^+=d_j+0.000096\ind_{j\ge1706}$. For $1705\le j\le4071$
use $\theta_j=d_j+2\cdot10^{-7}$ and
\[
 \alpha_j=0.30+4(\theta_j-0.5)-0.000721,\qquad
 s_j=1-2\alpha_j,\qquad \beta_j=0.261719-6(\theta_j-0.5315).
\]
At threshold $a$ a set of positions is low if its sum is below $a$
and high if above $1-a$. A minimal high set is high with all proper
subsets low. A retained list at $j$ has $x_1>s_j$ and every subset
low or high at $\alpha_j$.

\subsection{The mass of a selected difference}
On three positions $x<v<z=1-x-v$ take the regions
$\mathcal V_w$ of \SY{} \atSY{189}{7.4}. They determine $U_w=2\ind_{\mathcal V_w}$.
For $w\le2107$ cut at $z=h/200$, $67\le h\le87$.
For larger $w$ use the whole region. With
$(A,X,Y)=\int_T(1,x,v)\dd x\dd v$ on each part of positive area,
convexity of $1/(xvz)$ gives the lower bound
\[
 \nu_w=\sum_T\left[\frac{2A^4}{XY(A-X-Y)}\right]_{12}
 \le\int_{\mathcal V_w}2\dd\omega_3 .
\]
In \src{triangles.py} clip the triangle with vertices
$(0,0),(1/3,1/3),(0,1/2)$ by the defining half-planes. For successive
vertices $(x,v),(y,u)$ in positive orientation add
$(xu-vy)(1,(x+y)/3,(v+u)/3)/2$ to the three integrals.
For unions and differences combine the integrals before applying the
bound. This gives
$\nu_{1625}=0.051906217845$ and $\sum_w\nu_w=0.188969446681$,
recovering \SY{} \atSY{191}{7.6}. The move in Lemma~\noat{shift} is made after
this calculation.

\subsection{The unchanged upper estimate}
For the last inequality in \eqnoat{testsizes} it suffices to apply
\SY{} \atSY{196}{7.11} at $h(w)$. We recall how to reproduce its numbers.
Put $a=\alpha_{4071}=0.4700578$, $B=0.2649$ and
\[
 \tau_j^+=\alpha_j-0.0001917,\quad
 b_j^\#=\max(B,2(s_{\max(1850,j)}+0.0003816)),\quad
 J(t)=2\sum_{d=0}^2\frac{(2t-1)^{2d+1}}{2d+1}.
\]
On the $37$ indices $q\in\mathcal R^\#$ of \SY{} \atSY{195}{7.10} use exactly
the simplices of that definition. On a simplex of volume $V$ with
$n$ vertices $v_i$ let $g_i$ be the values there of the affine piece
of $G$ from \SY{} \atSY{192}{7.7}. If $h=\sum_i g_i>0$ its contribution to $\eta_q$ is
\[
 \left[\frac{Vh}{n\prod_r\bar v_r}\right]_{12},
 \qquad \bar v=\frac{\sum_i(h+g_i)v_i}{(n+1)h}.
\]
This is Jensen's inequality for $1/\prod x_i$ at the centroid for
density $G$. For $h=0$ use zero. Then
\[
 C_j^\#=2.069815-\max_{q\in\mathcal R^\#,\,q\ge j}\eta_q
 -[J(a)-J(\tau_j^+)+J(b_j^\#)-J(B)]_{12}.
\]
The computation in \src{upper.py} uses rational arithmetic throughout.
At $j=1825,4071$ and in total it gives, in units of $10^{-12}$,
\[
 1765706024060,\qquad2068324015449,\qquad4345154252260049,
\]
as in \SY{} \atSY{196}{7.11}.

\secmark{Direct integration of the lower tests}{Lower masses}\markref{lists}
\subsection{The loss on ordered lists}
For $-495\le w\le1624$ keep the lower test of \SY{} \atSY{174}{6.8}.
We need a sharper lower mass for it. We adapt the classification in
\SY{} \atSY{175}{6.9} and use the exact volumes from
Section~\ref{clu:rho}. Write
\[
 a=\tau_w,\qquad r=1-2a,\qquad D=(7a-3)_+.
\]
Only the masses change. In particular the distribution proof in
Section~\noat{tests} uses the same removal threshold.

\lead{Why the smaller cutoff is legitimate.}
The original lower test $B_{i,1822}$ uses the cutoffs
$0.4296602$ and $0.1406796$. After removal every surviving negative list
has all its low sets of length at most $a$, and all its high sets of
length at least $1-a$ by complementation. Here length is the sum of
the logarithmic shares, and all assertions about lists are made off
the walls of the limiting integral. The low and high sets retain their
status at the new cutoff.

By the count in Section~\ref{clu:rho}, applied first at the original
cutoffs, there are four possible kinds of negative list. If all pairs
of a five-position list are low, delete any position. The remaining
four positions form two low pairs, so the deleted share is at least $r$.
In each other case the integer weights are ones and twos with sum seven.
For $n\ge6$ at least three ones remain after the deletion. For $n=5$
at least one position of weight one and one of weight two remain. Choose a subset of weight three
from these positions. It is low and becomes high on adjoining the
deleted position. Thus the deleted share is again at least $r$.
A low triple requires $3r\le a$. Equality contributes no volume.

Consequently we may bound the loss by the four regions at $a,r$
defined in Section~\ref{clu:rho}. Only $\mathcal A_5$ occurs if
$a\le3/7$. For $a>3/7$ the last three regions have total loss at most
\[
   T_w=\frac{D^4}{576r^5}+\frac{D^5}{8640r^6}
                     +\frac{D^6}{435456r^7}.
\]
This follows from their volumes and $x_i\ge b_i r$ there. The same
expression gives zero for $a\le3/7$.

\lead{Choosing the order separately for each test.}
On the ordered simplex $\mathcal A_5$ of Section~\ref{clu:mass} use
the normalized product $P$, $h=\min_iP(e_i)$, $Z=1-P$ and
$s=\prod_i m_i$ of Lemma~\ref{criterion}. The weighted volume is
$v=(5a-2)^4/720$. Use the following lower bounds, where the subscript
on $[\ ]$ denotes downward rounding.
\begin{equation}\markref{adaptive}
 r_w=\left[1-T_w-\frac{v}{s}\left(
             \sum_{j<q_w}\mathbb E Z^j+\frac{\mathbb E Z^{q_w}}h
                               \right)\right]_{12}.
\end{equation}
The $2120$ entries of \src{orders.log}, in increasing order of $w$,
give $q_w=0$ at $1276$ positions and $q_w=1$ at $844$ positions.
The program \src{moments.py} verifies $h>0.95$ for every row and
evaluates the moments by the integer method in
Section~\ref{clu:exact}. The program \src{direct.py} instead expands
the product of linear forms at each cutoff. The sum of $10^{12}r_w$
over these indices is $2119275044960292$.

\lead{Finding the two parameter lists.}
We searched first for interpolation fractions using the real recursion
underlying \eqnoat{rec}. At an interior step the derivative with respect
to $a$ is $x/(H(d-a))^2$ and that with respect to the next coefficient
is $(1-x)/(H(d-p_{l,u+1}))^2$. At the last step the first derivative
is $1/x$. These derivatives propagate the effect of a change in any
$r_w$ to the final sum. We varied the interpolation fractions by a
bounded quasi-Newton search and ranked local increases of the moment
order by the estimated increase of the sum. The two integer lists
are the resulting choices. The proof checks them by substitution and
requires no convergence or optimality of the search.

\subsection{The later tests}
Put $r_{1625}=r_{1626}$. For $1626\le w\le4060$ use
\[
\begin{aligned}
 j&=\iota(w)=\min\{j:d_j^+>b_w^\circ\},&
 a&=\alpha_j,\quad s=s_j,\\
 t&=\min(d_j^+,b_w^\circ+10^{-8})+0.0000502,&
 A&=a-\min(0.0006,[0.0003047+4(d_j^+-b_w^\circ)]_7).
\end{aligned}
\]
Let $\mathcal D_n(w)$ consist of ordered lists with $x_1>s$ and
every subset low or high at $A$. This is precisely the restriction
obtained by removing retained composites having a low sum above $A$.
The prime value is $1$ and the two-factor value is zero.
By \SY{} \atSY{169}{6.2}, \atSY{171}{6.4} and \atSY{174}{6.8} the remaining part outside $\mathcal D_n(w)$
can only be a nonnegative addition $J_w$ on triples.
Write $\ell_n=-f_w$ on $\mathcal D_n(w)$. We obtain
\begin{equation}\markref{loss}
 \mu_{f_w}\ \ge\ 1-\sum_{n=3}^{15}\int_{\mathcal D_n(w)}
                         \ell_n(x)\dd\omega_n(x).
\end{equation}
Indeed $8s>A$ on every row, so any eight positions must be high
and two disjoint high sets are impossible. We compute the losses of
this one test on these regions directly. This avoids separate estimates
for the changes in mass at successive stages of the construction.

\subsection{An explicit expansion for the calculation}
In this subsection the symbols on the right of \eqnoat{formula} have
their meanings in \SY{}. In particular the cutoffs $b_j,b'_j$ of
\SY{} \atSY{64}{3.1} are distinct from the masses $b_w$ in Section~\noat{interp}.
Let $W_w$ be the indicator of the addition of two in \SY{} \atSY{169}{6.2}.
Substitution in the definitions gives, suppressing the argument $0$,
\begin{equation}\markref{formula}
\begin{aligned}
 \ell_n={}&-\Omega_{a_i,j}-2\sum_{S\in\mathcal T_j}E_j(S)+\mathcal P_j^{\rm loss}\\
     &+2(D_j^-+D_j^*+D_j^{\rm w}+D_j^{\rm v}
                   +D_j^{(2)}+D_j^{(3)}-D_j^+) -2Y_j\\
     &-I^+_{i,j}+4P^*_{j,3}+24P^*_{j,4}
                   +2(M_j^- - M_j^+ -Y_j^{\rm m})\\
     &+2(X_j^- -X_j^+)+2(B_j^- -B_j^+)+2(N_j^- -N_j^+)-2W_w-J_w .
\end{aligned}
\end{equation}
Here $\mathcal P_j^{\rm loss}=18P_j$ through $4060$ and $9P_j+9P'$
afterwards. In order, the definitions to use are \SY{} \atSY{65}{3.3}--\atSY{66}{3.7}, \atSY{79}{3.28},
\atSY{98}{3.41}, \atSY{103}{3.43}, \atSY{104}{3.45}, \atSY{107}{3.49}, \atSY{110}{3.52}, \atSY{111}{3.54}, \atSY{126}{4.16}, \atSY{128}{4.18}, \atSY{169}{6.2} and \atSY{171}{6.4}.
Terms outside their defined ranges are zero. In particular use the
altered pair rule at $j>4060$, and the cut at $0.414$ in
$D^*,D^{\rm w},D^{(2)},D^{(3)}$ from $j=2601$ on. The length tested
in $D^*$ is the pair sum and in $D^{\rm w}$ the complementary length.
For a pair of sum $z$ eligible in $D^{(2)}$, a further position $p$
contributes $1$ to $2D^{(3)}$ when $p+z<a$, and $2$ when
\[
 1-a<p+z<0.586,\qquad p+3z<1.412,
 \qquad p+1<3z\quad\text{if }j>4060
\]
where the last condition alone is restricted to the extra indices.
These coefficients include the factor of two in \eqnoat{formula}.

For clarity we describe how to evaluate \eqnoat{formula}. One can
enumerate the choices of the marked positions or blocks in each count,
cut the ordered simplex by their defining comparisons, and integrate
the resulting constant with its sign. An existential condition for
a fixed marking is a union. To integrate it, take the accepted part
at each comparison and pass only its complement to the next alternative.
The following reductions specify the smaller calculation used in
\src{three.cpp} and \src{regions.hpp}. All enlargements are for losses
and all restrictions are for gains.

\lead{Three positions.}
Write $x<v<z$. With a high singleton $z$, only
$\mathcal P_j^{\rm loss}+2D_j^{(2)}$ remains.
Otherwise all pairs are high. The term $-\Omega_{a_i,j}$ is then
$2(1-A_j^*(x,v))$, replaced by $2$ if $j>4060$ and $z<a-s$.
Include $2B^-_j$ for the regions $\mathcal H_l$ of \SY{} \atSY{126}{4.16}
with $j\le l$ and $j\ge2971$.
Subtract the gains for the active regions $L_j,U_j$ in \SY{} \atSY{79}{3.28},
$I^+$, $\mathcal M_j$, $\mathcal X_j$, $\mathcal R_j$, $W_w$ and $J_w$.
All other markings require more positions or are empty. In particular the
three-position transition count would require
$1-4s_{1822}<3(\alpha_{1822}-3s_{1822})/2$, which fails.
For $1626\le w\le1643$ the condition for $J_w$ is
$x>0.2853$, $v>a-s$ and at least one of $x,v$ in the union
of the two intervals in \SY{} \atSY{171}{6.4}. The union is taken only once.
Round the right endpoint for the gain $W_w$ down to $10^{-8}$
and the two intervals for this occurrence of $J_w$ inwards to that
mesh. No such rounding is used in the selected masses $\nu_w$.

\lead{Four to seven positions.}
Start with the loosest conditions $s_{4071},A(4060)$ and classify each
subset and its complement together. At any thresholds $s,A$, sets
of size greater than $h_0=\lceil A/s\rceil-1$ must be high.
If $u<n-h_0$, it is sufficient to impose the low inequality on
the largest $u$ entries. Treat a high singleton separately. Split on
the remaining complementary pairs. This gives respectively $3,7,18,26$
initial cells. To tighten $A$ one need test only low sets which cannot
remain low after adjoining a position or replacing a position by the
next unused one to its right. Every other low sum is bounded by one of
these. A high set is minimal exactly when deletion of its smallest
position makes it low.

With a high singleton the ordinary term $\Omega_{a_i,j}$ vanishes.
Otherwise a centre is the largest position $y$ when its pair with the
smallest is high. By \SY{} \atSY{71}{3.18}--\atSY{71}{3.19} and the proof of \atSY{99}{3.42},
without a centre the ordinary loss starts with
\[
 -\sum_{S\ {\rm low}}(-1)^{|S|}
 -2\#\{S:S\text{ minimal high},\ |S|\ge4\text{ even}\}.
\]
For each minimal high $S$ of size at least three, and each position
of length $x$ in it, put $v=u(S)-x$, $y=1-u(S)$, where $u(S)$ is
its sum. Add $2R_j(S,i')\chi(x,v,y)$ for this choice of $i'$.
Triples in $\mathcal T_j$ give no such charge by cancellation in
\eqnoat{formula} and \SY{} \atSY{66}{3.8}. For four positions without a centre
there are three low pairs and no minimal high triple, so the ordinary
loss is zero.
With a centre the pair terms cancel the term of its complement $S$,
leaving $2E_j(S)$ subject to the same triple cancellation. At $j>4060$
allow another $2$ per $x<\beta_j$ with $x<v<y\le a-s$,
$v=1-x-y$, dropping the extra eligibility test. This covers the lost
pair cancellation in \SY{} \atSY{98}{3.41}.

\subsection{Earlier indices in the ordinary term}
We give the details for an upper bound on the charges just described.
In \SY{} \atSY{65}{3.3}--\atSY{65}{3.6} the factor $\chi$ selects $x<v<y$ with
$y>0.39928$ or $x<y<v$ with $v<0.39928$. The indicator
$A_l^*(x,\min(v,y))$ requires $x<b'_l$ or both $x<b_l$ and
$\min(v,y)>\alpha_l-s_l$. The record $R_j$ requires this indicator
now or at an earlier eligible index, with the extra conditions of
\SY{} \atSY{65}{3.5} in the latter case. The centred charge $E_j$ uses the
difference between the record and the current indicator.

For four positions with a centre take the last $l<j$ where the indicator
is one, imposing that it is zero at $l+1$. The conditions that $S$ is
minimal high, that its lengths exceed $s_l$, and that $C_l(S)=1$
persist as $l$ increases. Thus this last index suffices.
For a triple, sort the six nonempty proper subset sums as
$t_1<\cdots<t_6$. The condition $C_l(S)=1$ is precisely
\begin{equation}\markref{six}
 \max(1-2a',1-a'-t_{h+1})<\min(y/2,a'-t_h)
 \quad\text{for some }0\le h\le6,\quad a'=\alpha_l,
\end{equation}
omitting missing endpoints. Indeed the auxiliary length must make
the first $h$ shifted sums low and the rest high. Enforce the
smallest length of a marked triple below $\beta_j$ as required above.
For $|S|\ge4$ the condition $C_l$ is automatic.

For five or six positions we may bound each record by necessary
conditions. The alternative $x<\beta_l$ or
$x<s_l+\omega_l-10^{-6}$ from \SY{} \atSY{64}{3.1} (where $\omega_l$ is its
threshold parameter) implies
\[
 \alpha_l<A^*(x):=0.425279+
 \max\left(\frac{2(0.261719-x)}3,
           \frac{32(0.2931245-10^{-6}-x)}{91}\right).
\]
Thus $y$ and the sum of $S$ after deleting its smallest position are
both below $A^*(x)$. For $n=5$, $|S|=3$, when this bound is at most
$\alpha_{4071}$, also impose \eqnoat{six} at $a'=A^*(x)$.
For a current record the smaller of the two remaining positions is
a witness, and the condition only weakens with $a'$.
For $n=7$ omit the $A^*(x)$ restriction. With a centre, $E_j>0$
for the marked contribution requires $x>b'_j$ in all these cases.

We combine the $B^\pm$ terms before taking these upper bounds.
On $\mathcal H'$ of \SY{} \atSY{126}{4.16}, $B^+$ cancels the record charge
without a centre, and $B^+-B^-$ cancels the historical charge with
a centre, by the pair and set matching in the proof of \SY{} \atSY{126}{4.17}.
Here $\chi=1$, and in a marked triple the two positions besides $x$
cannot both be at least $\beta_j$, since their sum is below
$1-0.4487-0.2$. For four positions with a centre use that cancellation
at the last $l$ above. For $n=5,6$ omit a charge only on the following
subregion with $x<v<y$. Write $T_x=0.425279+2(0.261719-x)/3$ and require
\[
 0.2000252<x<\beta_{2971},\qquad
 \max(0.4487,2x+0.0000504,T_x-0.004)<y<T_x-0.0000168 .
\]
Indeed $\beta_{l+1}<x<\beta_l$ selects $l\ge2971$. The steps in
$\beta$ and $\alpha$ through index $4060$ are at most $0.0000252$
and $0.0000168$, respectively. Thus $\beta_{l+1}\ge0.2$ and
$\max(0.4487,2\beta_l,\alpha_l-0.004)<y<\alpha_l$.
Also $y>0.4487>\alpha_{2970}$ forces $j\ge2971$.
This proves inclusion in $\mathcal H'$. Subtract the same upper
cover on this subregion, leaving the upper cover of its complement.

\subsection{The other counts}
For a loss requiring a witness $l<j$, take the last eligible $l$ for
each fixed marking. Impose the witness inequalities of the indicated
definition at $l$ and the following exit at $l+1$.
\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{lll}
\hline
Count & \SY{} definition & Exit condition\\ \hline
$D^*,D^{\rm w},D^{\rm v}$&\atSY{79}{3.28}, \atSY{110}{3.52}&
$x>\xi_{l+1}^*$ or $\alpha_{l+1}>F(x,v)$\\
$M^-$&\atSY{107}{3.49}&$x>\xi^*_{l+1}$ or $z>2\beta_{l+1}$\\
$X^-$&\atSY{111}{3.54}&$x>B^*_{l+1}$ or $2x-2s_{l+1}>v$ or $l=2412$\\
$N^-$, second case&\atSY{128}{4.18}&$x>\Xi_{l+1}$ or $v>x+s_{l+1}$\\ \hline
\end{tabular}
\end{center}
To see exhaustiveness, $\alpha_l$ increases, $s_l,\beta_l,\xi_l^*$
decrease, $B_l^*,\Xi_l$ are nonincreasing on their ranges and
$A_l^*$ is nonincreasing for fixed arguments.
In $\mathcal R_l$ one can cross $\xi_l^*$ into the first alternative
while $x<\Xi_l$. In $\mathcal M_l$ the inequality $z<2\beta_l$
becomes impossible before the range ends. The regions $U_l$ of
\SY{} \atSY{79}{3.28} are empty on the extra indices. The other witness
inequalities are constant or weaken. For $D^*$ impose also $q<\beta_j$
at the current index. The union of exit conditions is counted once.
The current cases of $M^-,X^-$ with at least two complementary
positions are included separately, as is the first case of $N^-$.
In that case summing over all possible witnesses $p$ is an upper bound.
For the gains $Y_j,Y_j^{\rm m}$ the index is unique, given respectively
by $b_{l+1}<x<b_l$ and the change of $A_l^*$ from one to zero.
All current tests are retained, including the additional condition
$q<\beta_j$ on $Y_j$ after $4060$.

\subsection{Eight or more factors}
Dropping gains and counting the choices in \eqnoat{formula} gives
\[
 L_n=(5n+1)2^n+(2n+18)\binom n2+
       8n\binom{n-1}2+4\binom n3+24\binom n4 .
\]
Indeed the alternating sum costs at most $2^n$. The two marked
sums in the ordinary term and $D^-,M^-,N^-$ each cost at most
$2n2^{n-1}$. The pair penalties, $D^{(2)},D^{(3)},B^-$ use pairs,
with at most $n-2$ further choices in $D^{(3)}$.
The three historical $D$ terms and $X^-$ mark a position and a
disjoint pair. The last two terms are the transition counts.
Thus $\ell_n\le L_n$.

Let $I_n'=\int_{\mathcal D_n(w)}\dd\omega_n$.
Undo the ordering, dividing by $(n+1)!$, and merge two fixed
positions of a list of length $n+1$. Every sum on the new list
was a sum on the old one. For merged length $u>2s$ the splitting
factor is bounded by
\[
 \int_s^{u-s}\frac{u\dd t}{t(u-t)}
 =2\log((u-s)/s)\le u/s .
\]
It is zero otherwise. The mean of $u$ on the unordered $n$-variable
domain is $1/n$ by symmetry. Hence
$I_{n+1}'\le I_n'/(sn(n+1))$.
Using $s>0.0598$ successively gives
\begin{equation}\markref{tail}
 \sum_{n=8}^{15} L_n I_n'\le14696 I_8'+46699 I_9'.
\end{equation}

\secmark{Certification on polytopes}{Geometric integration}\markref{geometry}
We now bound the integrals in \eqnoat{loss} and \eqnoat{tail}.
Coordinates for volume omit the last entry, as in \eqnoat{measure}.

\subsection{Clipping and one-sided quadrature}
Start with the simplex $s\le x_1\le\cdots\le x_n$, $\sum x_i=1$.
Its vertices have an initial segment of entries $s$ and all remaining
entries equal. Intersect successively with the half-spaces of a term.
Store each vertex with its tight inequalities. Two vertices are adjacent
if no third vertex satisfies all their common equalities, since these
define the smallest face containing the two. Add intersections on crossing
edges, retaining the vertices on the required side. A cut leaving only a
boundary contributes zero. To triangulate, cone the first vertex to the
facets not containing it and recurse in each such facet. Those facets are
the maximal vertex sets of tight inequalities missing the chosen vertex.
The interiors are disjoint by projection along the rays from that vertex.

Let $f(x)=1/\prod x_i$. On a simplex with $m'$ vertices, the first
barycentric coordinate has density $(m'-1)(1-t)^{m'-2}$, $0<t<1$.
Conditional on $t$, divide the other barycentric coordinates by $1-t$
to obtain the uniform law on the face. Every even directional derivative
of $f$ is nonnegative in the positive orthant, since
\[
 f(x)=\int_{[0,\infty)^n}\exp(-x\cdot u)\dd u.
\]
Use the $K$-point Gaussian rule for this density for a lower bound
and the $(K+1)$-point Lobatto rule for an upper bound.
Both are exact through degree $2K-1$. Indeed the interior nodes are
the roots of the orthogonal polynomial of degree $K$ for the original
density, or of degree $K-1$ after multiplication by $t(1-t)$.
Polynomial division gives the exactness. In Hermite interpolation,
double the interior nodes, using the endpoints once in the second rule.
The remainder has the sign of a square, respectively of a square
times $t(t-1)$. Positive weights therefore allow this procedure to be
iterated in each variable. For $K=0$, use the value at the centroid
and the mean at the vertices, by convexity.

\subsection{Parameters and rounding}
The implementation in \src{rational.hpp} uses $u/(10^8 d)$ for a vertex.
It checks $d\le2\cdot10^6$ and
$|k|+10^8\max|a_i|<46000\cdot10^8$ for a cut $k+10^8\sum a_ix_i>0$.
Hence clearing denominators gives absolute values below
$9.2\cdot10^{18}<2^{63}-1$. The intersection uses signed 128-bit
products when either reduced multiplier exceeds $22000$.
Even before reduction the resulting numerators are below
$2\cdot 2\cdot10^{14}\cdot9.2\cdot10^{18}<2^{127}$.
The parameters $\xi^*,\Xi,B^*$ carry factors $32,32,42$, respectively,
in addition to $10^8$. The program \src{thresholds.py} recomputes
the comparisons in \src{levels.hpp} by fractions at all $2367$
indices and all $2435$ values of $w$ in the later range.

Only after clipping do we use binary64 with rounding to nearest, unit
roundoff $\varepsilon=2^{-53}$, without reassociation. The following
bounds explain the outward factors in the code.
\begin{itemize}
\setlength\itemsep{2pt}
\item For the volume, form the numerators of vertex differences as
integers before conversion. Expand the determinant of order at most
eight by minors, also computing the permanent of the absolute entries.
Each monomial traverses fewer than $200$ roundings, including conversion,
the sums of at most eight terms at each stage and division by $(n-1)!$.
By expanding the products of factors $1+\delta$, $|\delta|\le\varepsilon$,
the error is at most $200\varepsilon/(1-200\varepsilon)$ times the
permanent divided by $(n-1)!$. There is no underflow in the expansion.
Nonzero coordinate differences have size at least $1/(4\cdot10^{20})$,
so the binary64 inputs are multiples of $2^{-121}$. By induction the
minors of order $j\le8$ are multiples of $2^{-121j}$ even after rounding.
Thus $2^{-42}$ times the computed
permanent quotient covers this error and the rounding of the bound.
Use zero if the lower endpoint is negative.
\item \src{cubature.py} brackets the shifted Jacobi roots by rational sign
tests and integrates the Lagrange basis by interval arithmetic, with
moments $1/\binom{m'-1+d}{d}$ in degree $d$. It checks absolute errors
below $2^{-52}$ for the nodes and relative errors below $2^{-50}$ for
the weights. The coordinate error on a branch is below $10^{-13}$
by summing at most nine products of at most nine factors in $[0,1]$.
Each coordinate exceeds $0.05$. Hence the relative errors in their
reciprocal product are below $(1-2\cdot10^{-12})^{-9}-1$ before the
final products and division. Fewer than $100$ positive operations on
any summation path, together with the weight errors, leave the total
relative error below $2^{-34}$.
\item For each polytope, fewer than $10^6$ simplices are summed.
Use relative expansion $2^{-30}$, greater than the positive summation
error $10^6\varepsilon/(1-10^6\varepsilon)$ plus the product errors.
For the integral of each signed multiple, interchange endpoints for a
negative sign and round outwards to units of $2^{-55}$.
For $n=3$ we first sum in twelve fixed-sign groups. Each has fewer
than $1100$ terms, and the sum of absolute endpoints is checked below
$2$. Hence adding $10^{-10}$ to the final upper endpoint before
rounding covers the summations. For $I'_8,I'_9$ take $K=0$ at each
$w$ and increase the upper sum over fewer than $10^6$ cells by the
factor $1+2^{-24}$ before rounding.
\end{itemize}

For a fixed cell, the constraints on $x_1$ and the low sums become
weaker with $w$. The additional test $x_i<\beta_j$, if present,
becomes stronger. To reuse a bound on a block of rows use the weaker
endpoint of \emph{each} condition for a loss and the stronger for a
gain. For a centred term $x_i>b'_j$ becomes weaker with $w$.
Bisect a block until the conditions are settled or its length is at
most the stated block size, then use these endpoint rules.
For $n=3$ use $K=5$ except for $B^-$, where $K=3$.
For $4\le n\le7$ the triples in the table specify
$(K,\text{block size},\text{mask})$ in \src{bounds.cpp}.
\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{cl}
\hline
$n$ & Parameters\\ \hline
4 & $(3,1,127)$\\
5 & $(3,1,1)$,\quad$(2,1,132)$,\quad$(2,1,58)$,\quad$(2,1,64)$\\
6 & $(2,1,1)$,\quad$(1,48,254)$\\
7 & $(0,3,1)$,\quad$(0,96,254)$\\ \hline
\end{tabular}
\end{center}
Bits of weights $1,2,4,8,16,32,64,128$ select, respectively, the
ordinary and $B^\pm$ terms, the local pair and transition counts,
both $Y$ terms, $M^-$, $X^-$, $N^-$, the three historical $D$
terms, and $D^-$. The last is impossible for $n=4$ since two
nonsingleton blocks and a separate singleton are needed.

Let $e_w$ be the resulting upper bound on the loss in \eqnoat{loss},
including \eqnoat{tail}. Use
\begin{equation}\markref{rfinal}
 r_w=[1-e_w]_6\qquad (1626\le w\le4060).
\end{equation}
This proves \eqnoat{testsizes}. The $2435$ integers $10^6r_w$ in
\src{bounds.log} sum to $1505210159$. The least $r_w$ is $-0.027893$.
One can also certify this table without relaxing any endpoints.
With all block sizes set to one, \src{rows.py} gives $1311$ unchanged
and $1124$ larger lower bounds, with integer sum $1505231509$.

\secmark{Tensor calculation of the two quotients}{Marginal integrals}\markref{tensor}
We now prove Proposition~\noat{numbers}. A key distinction is that
no pair in $\ext$ is an edge of the graph in the trial function.
This removes the mixed monomial in the two coordinates being integrated.
The cost still depends on the positions of their neighbours.

\subsection{Data of the fixed weight}
Use $N=8192$, $L=3400$, $T=L/N$, $b=1940$. To avoid confusion with
the upper masses, denote the type constant of \SY{} \atSY{3}{2.3} by
$\mathfrak c_r=b\UU_{14}(14r)/193100000$.
Use independent coordinates of densities $f_r$ for the respective types,
where
\[
 g_r(u)=\frac{\ind_{[0,T]}(u)}{\mathfrak c_r+bu},\qquad
 m_r=\int g_r^2=\frac{T}{\mathfrak c_r(\mathfrak c_r+bT)},\qquad
 f_r=g_r^2/m_r .
\]
For a position $i$ of type $r=\epsilon_i$ put
$\eta_i=\UU_7(200+7r)/1000$ and $\lambda_r^*=\UU_8(300+8r)$.
Write $T_p$ for the Chebyshev polynomial of the first kind.
In the notation of \SY{} \atSY{3}{2.4}--\atSY{5}{2.16} put $Z(u)=1.18u/(0.18T+u)$ and
\[
 X^{(r)}(u)=\lambda_r^*
 \frac{156Z(u)-352Z(u)^2+400Z(u)^3-192Z(u)^4}{12500},
\]
\[
 \psi_v(z)=1+2^{-26}z\sum_{p=0}^{10}B_{v,p}T_p(2z-1),\qquad
 Y_v(t)=2^{-s_v}\prod_i\psi_v(Z(t_i)).
\]
With $X_i=X^{(\epsilon_i)}(t_i)$ and $\gamma=266/8$, write
\[
 R(t)=\sum_{(i,j)\in\old}X_iX_j-\sum_i\eta_i X_i,\qquad
 D(t)=\sum_{v=0}^{30}H_v(S(t))Y_v(t),
\]
\[
 \fp(t)=(1-\gamma R(t))D(t)\prod_i g_{\epsilon_i}(t_i).
\]
Here $R$ denotes a polynomial. The product in $Y_v$ uses just the
coordinates present. $H_v$ has value $h_{j,v}$ on
$((4096+j)/N,(4097+j)/N]$ for $0\le j<4096$, and is zero elsewhere.
Use \SY{} \atSY{3}{2.5}--\atSY{4}{2.10}, \atSY{204}{7.26}--\atSY{204}{7.27} for the coefficients and normalizations.
In particular $s_v$ is the least nonnegative integer for which
$(\int\psi_v(Z)^2 f_0)^k\le4^{s_v}$.
The program \src{tensorinput.py} extracts the $31$ rows of $1199$
bits at offset $5200$, subtracting the half-range in each signed
field. It checks every normalization and forms the heights in units
of $2^{-57}$. With zero heights outside the index range one has
\begin{equation}\markref{heights}
 \max_j\sum_v h_{j,v}^2<15500000,\quad
 \sum_v\max_j|h_{j,v}|<15400,\quad
 \sum_{v,j}|h_{j-1,v}-h_{j,v}|<33300.
\end{equation}

\subsection{The integrals needed}
Let $D_0^*=\E[(1-\gamma R)^2D^2]$, so that
$I(\fp)=D_0^*\prod_i m_{\epsilon_i}$. From \SY{} \atSY{132}{4.25} we use
\begin{equation}\markref{normbound}
 1.0638487812<D_0^*<1.0638487822,\qquad
 m_r>0.0039,\qquad \int g_r<0.0072 .
\end{equation}
Omit a position $i$ or two positions $i,j$ in $\ext$.
Divide the corresponding marginal of $\fp$ by the product of $g$
over the remaining coordinates $y$ and write $\mathcal M_i$ or
$\mathcal M_{ij}$ for the result. Add a star for the same operation
on $F$. For type $a$ of multiplicity $k_a$ and for a fixed pair of
types $a,a'$ at $i,j$, define
\[
 N_{l,a}=\frac1{k_a}\sum_{\epsilon_i=a}
 \E[\ind_{S(y)\in I_l}\mathcal M_i^2],\qquad
 B_{ij,r}=\E[\ind_{r-1<NS(y)\le r}\mathcal M_{ij}^2]\quad(1\le r\le N).
\]
Cancelling the common factors gives
\begin{equation}\markref{factor}
 Q_l=\sum_a\frac{k_a N_{l,a}}{m_a D_0^*},\qquad
 \frac{T_{ij}(V)}{\lambda^k I(\fp)}
 =\frac{2\lambda^2}{m_a m_{a'}D_0^*}
 \E[\ind_{S(y)\le1}\Omega(\lambda y)\mathcal M_{*,ij}^2] .
\end{equation}
In the second formula the square of the integral contributes $\lambda^4$
and the remaining variables $\lambda^{k-2}$.

\subsection{An upper bound for a new pair}
Off $E$ the double marginals of $F$ and $\fp$ agree by the same
insertion argument as in \eqnoat{cut}. On $E$ use Cauchy--Schwarz,
inserting the omitted coordinates with densities $g_a/\int g_a$ and
$g_{a'}/\int g_{a'}$ and retaining $f$ for the others. Write $\E_*$
for this law on all $k$ coordinates, with the event $E$ tested only
on the remaining $k-2$. Then
\[
 \E[\ind_E\mathcal M_{*,ij}^2]\le
 0.0072^4\,\E_*[\ind_E(1-\gamma R)^2D^2].
\]
The expectation on the right is below $0.00023$ for each of the eight
pairs. In fact $|1-\gamma R|^2<810000$ by the polynomial bounds in
Section~\noat{spectrum}. By \eqnoat{heights}, Cauchy--Schwarz and
$\ind_{\{Y(r)<h\}}\le e^{z(h-Y(r))}$ for $z>0$, an upper bound is
\begin{equation}\markref{chernoff}
 15500000\cdot810000
 \sum_{r,h,z} e^{zh}\sum_v 4^{-s_v}
 \prod_p\E_*\!\left[\psi_v(Z(t_p))^2
 e^{-zt_p\ind_{\{p\notin\{i,j\},\ t_p<r\}}}\right].
\end{equation}
For $0\le j'<7$ take $r_{j'}=\UU_{33}(2600+33j')/25600000000$
(also define $r_7$ this way),
$h=3r_{j'+1}/2$ except $h=0.0004$ at $j'=3$,
and $z=\UU_{22}(2900+22j')$. The eighth triple is
$(0.0007,0.10,4600)$. Using the moment formulas below,
\src{tensorinput.py} bounds the term at $r=0.17$ by $0.000223$
and each of the others by $2\cdot10^{-8}$.

For $S(y)\le1$, $\Omega(\lambda y)<30$ by \SY{} \atSY{155}{4.69}.
Off $E$ the entries $r_3=2^{-16}$, $r_5=2^{-6}$, $r_6=0.17$ and
$r_7=0.2105$ give
\[
 Y(2^{-16})\ge0.0004,\quad Y(0.0007)\ge0.10,\quad
 Y(2^{-6})\ge0.255,\quad Y(0.17)\ge0.31575.
\]
Thus $\lambda S(y)>0.08$, and for $\lambda S(y)\ge0.165$ the
point $\lambda y$ is regular.
For $d=1/2-\lambda S(y)$ put
\[
 b_0(d)=\min((3d-0.50075)/11,\,0.02495+(d-0.275)/12).
\]
If $\lambda S(y)\ge0.165$, then $A_+(d)\ge(d+b_0(d))^2$ in
\SY{} \atSY{155}{4.69}. Indeed in \SY{} \atSY{135}{4.33} we have $0.22\le d\le0.335$ and
$0.014<b_0(d)\le b_1(d)\le0.0355$. For $b_0<t<b_1$,
$11t\le3d-0.50075$ gives $12t+0.4414-d\le(25t+0.82345)/3$.
Hence $L(d,t)<0.042$ and $Y_+(d,t)>0.19$. As $\Psi\le1$,
$W_+(d,t)\ge0.38-d-t>0$, so the extra integral is nonnegative.
Below $0.165$ the denominator off $E$ is $(d-0.032)^2$.
Both lower bounds increase with $d$. Put $d_r=1/2-\lambda r/N$ and use
\[
 \omega_r=\begin{cases}
 \lceil (d_r-0.032)^{-2}\rceil_{12}&\lambda(r-1)/N<0.165,\\
 \lceil (d_r+b_0(d_r))^{-2}\rceil_{12}&\lambda(r-1)/N\ge0.165 .
 \end{cases}
\]
The first bound also covers the cell straddling $0.165$.
We have $\omega_r<30$. Extend the nonnegative contribution off
$E$ to the full cell and use \eqnoat{chernoff} on $E$ to get
\begin{equation}\markref{pairup}
 \frac{T_{ij}(V)}{\lambda^k I(\fp)}
 \le\frac{2\lambda^2}{m_a m_{a'}D_0^*}
 \left(\sum_{r=1}^N\omega_r B_{ij,r}
              +30\cdot0.0072^4\cdot0.00023\right).
\end{equation}

\subsection{Separating the omitted positions}
Let $U$ now denote $R$ with the omitted $X$'s set to zero.
Use the graph $\old$ and sum only over remaining neighbours in
$V_p=\sum_{l\sim p}X_l-\eta_p$. For a new pair,
$R=U+X_iV_i+X_jV_j$, since $(i,j)\notin\old$.
Write $Z_0=1-\gamma U$, $Z_1=-\gamma V_i$, $Z_2=-\gamma V_j$.
For $h=0,1,2$ let $M_{v,h}(s)$ be the integral over $0\le u,z\le T$
of
\[
 H_v(s+u+z)\psi_v(Z(u))\psi_v(Z(z))\,g_a(u)g_{a'}(z)
\]
times $1,X^{(a)}(u),X^{(a')}(z)$, respectively. For a single
omission drop $z$ and all its factors, using only $h=0,1$.
Then for either marginal
\begin{equation}\markref{marg}
 \mathcal M(y)=\sum_{v=0}^{30}Y_v(y)\sum_h Z_h(y)M_{v,h}(S(y)).
\end{equation}
Consequently we need densities, with respect to $s$, of the measures
\begin{equation}\markref{dens}
 B\ \longmapsto\
 \E\left[\ind_{\{S(y)\in B\}}Y_v(y)Y_w(y)Z_h(y)Z_{h'}(y)\right].
\end{equation}
For singles average these measures over positions of the given type.
For each of the $496$ choices $v\le w$ there are three choices
$h\le h'$ for a single and six for an additional pair.
Multiply the density by $M_{v,h}M_{w,h'}$, add the product with
$h,h'$ interchanged when distinct, and double for $v<w$.
This precisely expands the square in \eqnoat{marg}.

\secmark{Fourier densities and marginal functions}{Fourier calculation}\markref{spectrum}
\subsection{Moments on the graph}
Take $\xi=q\pi/8$ and fix $v,w$. At each type $a$ calculate
\[
 L_{a,j}=\int_0^T e^{\ii\xi u}\psi_v(Z(u))\psi_w(Z(u))
 X^{(a)}(u)^j f_a(u)\dd u\qquad (j=0,1,2).
\]
Divide out $2^{-s_v-s_w}\prod_{p\ {\rm remaining}}L_{\epsilon_p,0}$.
Nonvanishing of the divisors is checked by the inverse test below.
The remaining calculation uses a product of complex linear functionals
of mass one, without conjugation. Put
\[
 x_p=L_{\epsilon_p,1}/L_{\epsilon_p,0},\quad
 h_p=L_{\epsilon_p,2}/L_{\epsilon_p,0}-x_p^2,\quad
 g'_p=\sum_{l\sim p,\ l\ {\rm remaining}}x_l-\eta_p .
\]
Expand in the centred variables $X_p-x_p$. In a product of two
different squarefree monomials at least one centred variable occurs
exactly once. Hence, summing over the remaining positions and edges,
\begin{equation}\markref{mom}
\begin{aligned}
 \E U&=\sum_{p\sim l,\ p<l}x_px_l-\sum_p\eta_p x_p,&
 \operatorname{var}U&=\sum_p h_p(g'_p)^2+\sum_{p\sim l,\ p<l}h_ph_l,\\
 \E V_i&=g'_i,&
 \operatorname{var}V_i&=\sum_{p\sim i}h_p,\qquad
 \operatorname{cov}(U,V_i)=\sum_{p\sim i}h_pg'_p .
\end{aligned}
\end{equation}
For $(i,j)\in\ext$ the two neighbour sets are disjoint, as the graph
is bipartite with the first $33$ and last $35$ positions on its two
sides. Hence $\operatorname{cov}(V_i,V_j)=0$.
This determines every transform in \eqnoat{dens}.
For efficiency \src{spectra.hpp} first computes on the full graph.
Deleting $i$ subtracts $x_i g'_i$ from the full mean, removes
$h_i((g'_i)^2+\sum_{p\sim i}h_p)$ from the variance and changes each
neighbouring gradient by $-x_i$. The two corrections for a new pair
add because the positions are nonadjacent with disjoint neighbours.
Average the single-position transforms only after making these corrections.
The $1873$ isolated positions are of type zero with $\eta_i=0$.

\subsection{One-dimensional moments}
For reproducibility, put $t=u/T$, $a=\mathfrak c_r/(bT)$, $d=0.18$.
Use $\omega=\ii\xi T$ for Fourier moments or the corresponding real
exponent times $T$ in \eqnoat{chernoff}. For an upper limit $y\le1$ let
\[
 K_j(c)=\int_0^y\frac{\exp(\omega t)}{(t+c)^j}\dd t,\qquad
 R_j=\int_0^y\frac{\exp(\omega t)}{(t+a)(t+d)^j}\dd t,\qquad
 B_j=\int_0^y\frac{\exp(\omega t)}{(t+a)^2(t+d)^j}\dd t .
\]
Then $R_0=K_1(a)$, $B_0=K_2(a)$, and
\begin{align*}
 K_1(c)&=e^{-\omega c}
 \{\operatorname{Ei}(\omega(c+y))-\operatorname{Ei}(\omega c)\},&
 jK_{j+1}(c)&=\omega K_j(c)+c^{-j}-e^{\omega y}(c+y)^{-j},\\
 R_j&=(R_{j-1}-K_j(d))/(d-a),&
 B_j&=(B_{j-1}-R_j)/(d-a).
\end{align*}
Use $\log(1+y/c)$ in the first formula at $\omega=0$ and the real
exponential integral for a negative real exponent. These relations
follow by integration by parts and partial fractions. Expand
$Z^p=(1+d)^p(1-d/(d+t))^p$ for $0\le p\le30$.
For density $f_r$ multiply the $B_j$ combination by $a(1+a)$.
For normalized $g_r$ multiply the $R_j$ combination by
$1/\log(1+1/a)$. These evaluations use Arb balls in
\src{tensorinput.py} and \src{tensorcheck.py}.

\subsection{Period and truncation}
We justify the Fourier bounds of \SY{} \atSY{123}{4.7} for each fixed new pair.
Expand first with a factor $\theta$ equal to $1$, $U$, $V_i$, $V_j$
or a product of two of them in place of $Z_hZ_{h'}$ in \eqnoat{dens}.
Let $\Phi_\theta(\xi)$ be the resulting transform with positive phase.
An expanded monomial involves at most four positions.
The Bernstein coefficients of $\psi_v,\psi'_v$ in degree $96$ are
bounded in modulus by $3,93$, respectively. For the polynomial of
$X^{(r)}$ in $Z$ the degree-$128$ bound is $0.30096$.
These rational checks use the coefficient
$\sum_{j\le l}a_j\binom lj/\binom nj$ in degree $n$ for $\sum a_jz^j$.
Using the type counts on the edges, the sum of absolute bounds for
$U$ is below $27$ and that for $V_i$ below $11$.
Thus the majorant for $\theta$ is at most $729$.

Put $A_{v,r}(\nu)=\int_0^T e^{\nu u}\psi_v(Z(u))^2 f_r(u)\dd u$.
The moment check gives
\[
 0.9979<A_{v,r}(0)<1.005,\quad A_{v,r}(8)>1,\quad
 4^{-s_v}\prod_r A_{v,r}(8)^{k_r}<3.9\cdot10^{15}.
\]
Periodize with period $16$. On $[0,1]$ only shifts to the right
contribute an error. For each shift use the exponential tilt $8$,
Cauchy--Schwarz for the factors $v,w$, and a supremum bound on one
unused type-zero density, writing $f=f_0$. Since removed factors
$A_{v,r}(8)$ exceed one, the error is at most
\[
 \frac{729\cdot16 f(0)e^{8T}\cdot3.9\cdot10^{15}}{e^{128}-1}
 <5\cdot10^{-31}.
\]

At least $1889-2-4=1883$ unused positions of type zero remain in
each monomial. Put $\mu(\xi)=\int e^{\ii\xi u}f(u)\dd u$ and
$\psi_v(z)=1+zB_v(z)$. The moment calculation gives, with law $f$,
\[
 2\sqrt{\E[Z]\E[Z B_v(Z)^2]}+\E[Z^2 B_v(Z)^2]<0.008 .
\]
Averaging these inequalities for $v,w$ and using Cauchy--Schwarz
bounds $\E|\psi_v(Z)\psi_w(Z)-1|$ by $0.008$.
Alternatively integrate by parts, using the variation of $Z$ equal
to one and the monotonicity of $f$. Thus the modulus for each
unused position is at most
\[
 b(\xi)=\min\left(|\mu(\xi)|+0.008,\frac{2(16+4\cdot93)f(0)}{|\xi|}\right).
\]
Apply Cauchy--Schwarz to the remaining factors. The two tails of
$16^{-1}\sum_q\Phi_\theta(q\pi/8)e^{-\ii q\pi s/8}$ past $|q|=2048$
are bounded in total by
\[
 \frac{729\cdot1.005^{58}}8\sum_{q>2048} b(q\pi/8)^{1883}
 <2.01\cdot10^{-41}.
\]
For the last inequality, start at $q=2049$. Through $200000$ use
blocks starting at $a$ of length
$2^{3+\min(3,\lfloor\log_2(a/2000)\rfloor)+\ind_{a\ge60000}}
 (3+\ind_{a\ge8000})$, stopping the last block at $200000$.
In each of the $674$ blocks evaluate $\mu$ at the left endpoint and
use $|\mu'|\le\int u f(u)\dd u$.
Up to $q_1=2\cdot10^8$ use $b\le0.508$ from
$|\mu(\xi)|\le2 f(0)/|\xi|$, then $b\le q_1/(2q)$ and the integral
test. This also proves absolute convergence. The continuous convolution
densities are therefore recovered by the Fourier series of their
periodization. Replacing $\theta$ by $Z_hZ_{h'}$ costs at most
$(1+\gamma)^2$ in these errors. The modes $1024\le q\le2048$
are bounded by direct evaluation in Section~\noat{error}.

\subsection{Primitives for one and two omissions}
Write $s=(r-z)/N$, $1\le r\le N$, $0<z<1$. Integrating the steps of
$H_v$ in \eqnoat{marg} gives
\begin{equation}\markref{diff}
 M_{v,h}(s)=\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})\,
             K_{v,h}(4096+j-r+z).
\end{equation}
For one omission $K_{v,h}(t)$ integrates
$\psi_v(Z) (X^{(a)})^h g_a$ up to $t/N$, clipped to $[0,T]$.
To compute $J_p(w)=\int_0^w Z(u)^p g_a(u)\dd u$, let
$\nu=1.18$, $d=0.18$, $a_0=\mathfrak c_a/(bT)$,
$c_*=\nu a_0/(d-a_0)$. Substitution of $Z=Z(w)$ gives
\[
\begin{aligned}
 bJ_p&=L_p+R_p,& L_0&=\log(1+w/(dT)),& R_0&=\log(1+Z/c_*),\\
 && L_p&=\nu L_{p-1}-Z^p/p,& R_p&=-c_* R_{p-1}+Z^p/p\quad(p>0).
\end{aligned}
\]
The polynomials $\psi_v X^h$ in $Z$ have degree at most $15$,
coefficient norm $\ell^1$ below $2^{22}$ and denominator dividing
$12500\cdot2^{26}$.

For two omissions use products of these polynomials and the primitives
\[
 K_{pq}(t)=b^{-2}\!\!\int_{\substack{0\le u,y\le L\\u+y\le t}}
 \frac{W(u)^p W(y)^q}{(d_a+u)(d_{a'}+y)}\dd u\dd y,\qquad
 W(u)=\frac{\nu u}{612+u},\qquad d_a=N\mathfrak c_a/b.
\]
They vanish at $t\le0$ and equal the products of full integrals for
$t\ge2L$. For $0<t<L$ integrate the derivative along $u+y=t$
with $u$ from $0$ to $t$ and for $L<t<2L$ from $t-L$ to $L$.
Writing $H_{pq}=b^2K'_{pq}$, polynomial division as in \SY{} \atSY{137}{4.36}
gives for $p,q\ge1$
\[
 (1224+t)H_{pq}=\nu(612+t)(H_{p-1,q}+H_{p,q-1})-\nu^2tH_{p-1,q-1}.
\]
The row and column of index zero follow by replacing the product
of reciprocal denominators by their sum divided by $t+d_a+d_{a'}$.

On each of the two branches use local coordinate $t$ or $t-L$, with
breaks $(2^j-1)/1024$ for $0\le j\le21$ and $3400$.
For each of these $44$ intervals with centre $x$ and half-length $\rho$,
$\rho/(x+1/1024)\le1/3$. In the complex disc of radius $x+1/1024$
the line of integration has length at most $6800$ and both variables
have real parts at least $-1/1024$. Each denominator has modulus above
$0.00215$ and $|W|<1.20$. Hence
\[
 |K'_{pq}|<\frac{6800\cdot1.20^{30}}{0.00215^2 b^2}<10^5 .
\]
In \src{pairkernel.py} expand the derivative through degree $124$ on
the scaled interval $[-1,1]$. By Cauchy's estimate the total error
after integration, matching constants and combining the polynomials
is below $2^{44}\cdot6800\cdot10^5\,3^{-125}/(1-1/3)<10^{-37}$.
Coefficients of $b^2K'_{pq}$ have error below $2^{-224}$.
Combine by integer arithmetic, rounding the integrated coefficients
in units of $2^{-172}$ and matching the constants before reducing
precision. These two rounding errors total less than
$2^{44}6800\cdot125\cdot2^{-224}+2\cdot125\cdot44\cdot2^{-172}
<10^{-46}$. Store the resulting polynomials in units of $2^{-112}$.
Their coefficient norms are below $1$.
At $6800$ the high precision values are checked against the products
of full integrals within $10^{-29}$.

\secmark{Error bounds for the marginal integrals}{Numerical certification}\markref{error}
The coefficients $p_l$ have both signs, so absolute error bounds are
needed before summation. The final comparison uses rational arithmetic.

\subsection{Calculation of the Fourier coefficients}
For each frequency $0\le q\le2048$ the input program encloses the
real and imaginary parts of the moments of $Z^p$ by Arb and rounds
with error below $2^{-240}$. The change to $T_p(2Z-1)X^j$ for
$p\le22$, $j\le2$ has coefficient norm below $2^{100}$ per polynomial.
Thus rounding to the nearest multiple of $2^{-112}$ gives error below
$2^{-112}$ per component.
For the remaining operations put $\delta=2^{-108}$. Signed integers
in units of $\delta$ give exact addition and subtraction. Multiplication,
positive integer division and right shifts have error at most $\delta$
per real operation, with range checks in \src{fixed.hpp}.
The coefficients of $\psi_v\psi_w$ in the Chebyshev basis have
denominator $2^{57}$ and norm below $10$. Thus the $23$ terms for
$L_{a,j}$ after rescaling have error below
$2(10\cdot17/16+23)\delta<80\delta$ in the norm
$|z|_1=|\Re z|+|\Im z|$.

In \eqnoat{mom} propagate errors as radii. For centres $a,b$ with
radii $e,f$ add radii for sums and use
$|a|_1 f+(|b|_1+f)e+4\delta$ for a product.
For the inverse of $a$ with radius $e$, check that the computed
candidate $r$ satisfies $|r|_1<2$, $e<0.001$ and
$|1-ar|_1<84\delta$, allowing for the product rounding.
The true residual is at most $84\delta+2e$, so the Neumann series
bounds the inverse norm by $3$ and its error by $3(84\delta+2e)$.
For the positive binary64 expressions bounding radii, add $10^{-70}$
and multiply by $1+2^{-38}$ at every short update. For the norm of
a centre use the high word with one extra unit of that word and
a factor $1+2^{-46}$. Both allowances exceed the roundoff of fewer
than twenty operations per update.

For each density \eqnoat{dens}, the programs check that the sums of
norms of centres and radii over $0\le q\le2048$, divided by $8$,
are below $21$ and $2\cdot10^{-25}$ respectively. The centre sum
from $1024$ onwards, also divided by $8$, is below $2\cdot10^{-26}$.
Allowing for summing $2049$ binary64 numbers and the two tails in
Section~\noat{spectrum}, we may use the finite series $|q|<1024$ with
coefficient norm below $22$ and total density error below $10^{-24}$.

\subsection{Quadrature in a cell}
In $s=(r-z)/N$ the index of the single-position interval $I_l$ is
\[
 l=\max(0,4060-8(N-r)-\lfloor8z\rfloor).
\]
The single marginal vanishes for $r\le696$. For both calculations
subdivide $[0,1]$ in $z$ at
\[
 0,\ 2^{-9},\ 2^{-8},\ldots,2^{-4},\ 1/8,\ 2/8,\ldots,8/8 .
\]
Use $24$ Gauss--Legendre nodes on each of the $14$ subintervals.
We first bound the quadrature error for the exact primitives and
the finite Fourier series. Each primitive in \eqnoat{diff} is on one
analytic branch, since its original breakpoints in $t$ are integers.
For a subinterval of centre $x$ and half-length $\rho$, the disc
$|z-x|\le2\rho$ has $\Re z\ge-1/1024$ and $|z-x|\le1/2$.
The Fourier sum there has modulus below
$22\exp(2048\pi/(16N))<24$.

The integrating segments in the derivatives of the primitives move
by at most $|z-x|$. Their $W$ values lie within
$1.18\cdot612/(2(612-1/1024)^2)<0.001$ of $[0,1]$.
For any such value $w$, $|w|+|1-w|\le1.002$.
The Bernstein bounds above give $|\psi_v|<4$ and $|X|<0.4$
by multiplication by $1.002^{96}$ and $1.002^{128}$.
For one omission the derivative of the primitive in $t$ is bounded
by $4/(0.002b)$ before a factor $X$. For two, the partial fractions
in Section~\noat{spectrum} bound it by $32/(0.002b^2)$.
Indeed the segment length $|t|$ or $|2L-t|$ does not exceed
$|t+d_a+d_{a'}|$ on the respective branch. Each $X$ contributes
a factor at most $0.4$.

Evaluating at the real centre and integrating the derivative for
a distance at most $1/2$, we obtain from \eqnoat{heights} bounds
$C$ for $\sum_{v,h}|M_{v,h}|$ on the disc given by
\[
 33300\left(3\cdot0.0072+\frac2{0.002b}\right)1.4<30000,\quad
 33300\left(9\cdot0.0072^2+\frac{16}{0.002b^2}\right)1.8<157.
\]
The ellipse with parameter $7/2$ lies in that disc after rescaling.
The integrand is bounded by $24C^2$. Expanding under
$z=x+\rho(w+w^{-1})/2$ and using Cauchy's estimate, the Chebyshev
coefficient of index $j>0$ has modulus at most $48C^2(2/7)^j$.
The integral mean and the positive quadrature mean agree through
degree $47$ and have norm one. The error in the mean is at most
\[
 4\cdot24 C^2\frac{(2/7)^{48}}{1-2/7},
\]
below $10^{-15}$ for a single and $10^{-19}$ for a pair.

\subsection{The two convolutions}
We use ordinary complex modulus from here on.
For a circular convolution of length a power of two at most $16384$,
suppose the two input vectors have $\ell^1$ norms at most $A,B$
and component errors at most $e\delta,f\delta$. With phase errors
at most $4\delta$ from Arb, a bound for the error at each output is
$\delta\,\mathcal C(A,B,e,f)$ where
\begin{equation}\markref{conv}
\begin{aligned}
 d&=16384(e+5A+6),\qquad g=16384(f+5B+6),\\
 \mathcal C(A,B,e,f)&=dB+gA+dg\delta+4+14(5AB+9).
\end{aligned}
\end{equation}
In the direct radix-two transform, exact intermediate values are bounded
by $A$ or $B$. Each stage at most doubles the previous error and
adds $(5A+6)\delta$ or $(5B+6)\delta$ for phase and product errors.
The resulting errors are below $0.1$ in the applications, as used in
this induction. Pointwise multiplication gives the first four terms
of $\mathcal C$. Halving at each inverse stage leaves at most
$(5AB+9)\delta$ additional error per stage.

For the Fourier evaluation take $y=2z-1$ and
$\omega=\exp(-\ii\pi/131072)$. The identity
\[
 e^{-\ii q\pi(r-z)/(8N)}=
 \omega^{q(q-1)}\overline\omega^{(r-q)^2}\omega^{r^2}
 \exp(\ii\pi qy/131072)
\]
reduces the calculation to a convolution for each degree through
nine in the last exponential. Use the real part with factor $1/8$
for $q>0$ and $1/16$ for $q=0$. The indices $0\le q<1024$ and
$-1023\le r-q\le8192$ fit length $16384$ without wraparound on the
outputs used. In \eqnoat{conv} take $(A,B,e,f)=(22,9216,600,4)$
for the retained centres. A coefficient before the factor $1/8$
has modulus below $176$, so the first phase and division cost
less than $500\delta$. At each subsequent degree the multiplier
$\ii\pi q/131072$ has modulus below $1/40$ and error below
$2\delta$, followed by division by the degree.
Thus $600\delta$ suffices throughout. Including the output phase
costs less than $2\cdot10^{11}\delta$ per degree.
The Taylor remainder on the real axis is at most
$22(1/40)^{10}/10!$. Including Horner evaluation and the omitted
modes gives an error below $2\cdot10^{-20}$ per density.

For \eqnoat{diff} put $L'=3400$ or $6800$ for one or two omissions.
Convolve $K_{v,h}(m+z)$ for $0\le m<L'$ with the vector having
$(h_{j-1,v}-h_{j,v})/64$ at $4096-j$.
Use lengths $8192$ and $16384$, respectively. Multiply the result
at $k'=N-r$ by $64$ and, for $k'\ge L'$, add the full integral
times $h_{4095-k'+L',v}$ by telescoping. Two real inputs may be
packed in the real and imaginary parts. For the rounded inputs
use $A=160,B=521$ since
$3400\cdot2\cdot3\cdot0.0072<147$,
$6800\cdot2\cdot9\cdot0.0072^2<7$ and $33300/64<521$.

\subsection{Primitive values and total error}
Gauss nodes are enclosed and rounded with error at most $2^{-192}$
in $z$, and the rescaled weights have error below $2\delta$.
For a single primitive, \src{primitive.hpp} uses MPFR with $256$
bits, rounding to nearest. In the recurrence for $bJ_p$,
$10^{-6}<c_*<0.01$ and the denominator in
$c_*=1.18u_a/(0.18\cdot193100000\cdot3400/8192-u_a)$,
$u_a=193100000\mathfrak c_a/b$, exceeds $10^7$.
The intermediates before encoding have modulus below $2^{38}$,
so each rounding costs less than $2^{-218}$.
This gives errors below $2^{-210}$ for $c_*$, $2^{-189}$ for
$t$ and $W(t)$, and $2^{-166}$ for $W(t)/c_*$.
Use the Lipschitz constant $1$ for $\log(1+x)$ on $x\ge0$,
the error $2^{-184}$ for the first fifteen powers and
$1.18^{15}<12$ in the recurrence. The error in $J_p$ is below
$2^{-150}$. Truncate the nonnegative values in units of $2^{-133}$,
clamping negative approximations to zero.
The signed dot product with the integer polynomial may be calculated
modulo $2^{192}$ since its absolute value is below $280\cdot2^{133+26}$
by $12500\cdot3\cdot0.0072=270$ and the coefficient bound.
After rescaling, the error is at most
$(2^{-133}+2^{-150})2^{22}+2\delta<4\delta$.

For a pair, choose the panel containing the rounded argument, with
argument error below $2\delta$. Its effect is below $4\delta$ by the
derivative bound. Normalizing to $[-1,1]$ costs less than
$(2048\cdot2+3400+1)\delta<7600\delta$.
The polynomial degree is at most $125$, each coefficient error at
most $2\delta$, and the coefficient norm below one. Thus Horner
evaluation including the argument and approximation errors costs
less than $10^6\delta$. In either case \eqnoat{conv} and
\eqnoat{heights} give an error in each $M_{v,h}$ below
\[
 \big(64\mathcal C(160,521,0,0)+33300\cdot10^6+20\big)\delta
 <4\cdot10^{-21}.
\]
On the real axis $\sum_{v,h}|M_{v,h}|$ is below $666$ or $22$
respectively, by the first two bounds of \eqnoat{heights} and
\eqnoat{normbound}. The errors of the integrands in the two cases
are bounded by
\[
\begin{aligned}
 22\cdot2\cdot666\cdot62\cdot10^{-20}
     +667^2\cdot2\cdot10^{-20}+10^{-19}&<10^{-13},\\
 22\cdot2\cdot22\cdot93\cdot10^{-20}
     +23^2\cdot2\cdot10^{-20}+10^{-19}&<10^{-14}.
\end{aligned}
\]
The final $10^{-19}$ covers products of errors and local rounding
(fewer than $10^5$ products per node with error multipliers below
$10^3$). The integrand has modulus below $10^7$ and each cell uses
$336$ weight multiplications and divisions by $8192$. Thus even
$336\cdot8192(2\cdot10^7+2)\delta<2\cdot10^{-19}$ suffices for
these last errors in a cell mean. For a short interval of length
$1/65536$ allow eight times this amount.
Together with the quadrature error this gives absolute error bounds for the
stored values as follows.
\begin{equation}\markref{abs}
 |\widehat N_{l,a}-N_{l,a}|\le10^{-12}h_l^*,\qquad
 |\widehat B_{ij,r}-B_{ij,r}|\le10^{-13}/8192,\qquad
 h_0^*=1,\quad h_l^*=1/65536\ (l>0).
\end{equation}

\secmark{Final sums and reproducibility}{Final sums}\markref{checks}
\subsection{The numerical bounds}
\begin{proof}[Proof of Proposition~\noat{numbers}]
Let $D_-=1.0638487812$, $D_+=1.0638487822$.
For each type put
\[
 u_a=\sum_l p_l\widehat N_{l,a},\qquad
 e=10^{-12}\sum_l |p_l|h_l^* .
\]
In each case $u_a>e$. By \eqnoat{factor}, \eqnoat{normbound} and
\eqnoat{abs}, the contribution of this type to $\sine$ lies between
\[
 L_a=\frac{k_a(u_a-e)}{m_a D_+}\qquad\text{and}\qquad
 U_a=\frac{k_a(u_a+e)}{m_a D_-}.
\]
The following integer entries give $\lfloor10^{12}L_a\rfloor$ and
$\lceil10^{12}U_a\rceil$.
\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrr@{\qquad}rrrr}
\hline
$a$&$k_a$&lower&upper&$a$&$k_a$&lower&upper\\ \hline
0&1889&7268569932616&7268570896001&7&2&2485416989&2485417215\\
1&6&22181990226&22181993123&8&5&5151565145&5151565588\\
2&6&20326575485&20326578060&9&3&2271049127&2271049307\\
3&3&9211675140&9211676260&10&4&2025936918&2025937063\\
4&7&20165102167&20165104562&11&2&587698892&587698929\\
5&5&11807416537&11807417845&12&2&244012860&244012874\\
6&4&6542205620&6542206267&13&3&186798015&186798024\\
\hline
\end{tabular}
\end{center}
Their sums give $7.371757375737\le\sine\le7.371758351118$.
For each pair the last column in Section~\noat{intro} is the ceiling
of $10^{12}$ times
\[
 \frac{2\lambda^2}{m_a m_{a'}D_-}
 \left(\sum_{r=1}^N\omega_r\widehat B_{ij,r}
       +30\cdot10^{-13}+30\cdot0.0072^4\cdot0.00023\right).
\]
The first error term follows from \eqnoat{abs} and $\omega_r<30$,
even for a negative rounded cell. By \eqnoat{pairup} the sum of the
eight ceilings gives $\cp\le0.000040391180$. In fact, adding before
rounding gives $\cp\le0.000040391177$ and $\sine\ge7.371757375743$.
Both bounds imply
\eqnoat{cert}, completing the proof.
\end{proof}

\clearpage
\subsection{How to check the computation}
The directory \src{anc/triad} contains the parameter lists, two tables
and the programs. The commands below are run in that directory.
\begin{itemize}
\setlength\itemsep{2pt}
\item \src{python -B -S balance.py} uses only the Python standard
library. It constructs the tuple, recomputes the selected masses,
the original upper bounds and all of \eqnoat{rec}, then checks both
printed tables and the final inequalities by exact arithmetic.
This verifies the implication from the input tables and parameters.
\item \src{python -B -S audit.py} verifies the file digests and repeats
the early mass calculation by direct expansion. It also checks
the recursion by maximizing in the difference $Z_l-W_l$ at fixed $Y_l$.
\item \src{python -B run.py -{}-work ../rebuild -j 6} regenerates both
tables from the defining data in a new directory and performs the
final check on the new values. The supplied \src{bounds.log} and
\src{cells.log} are not inputs. The build script uses \src{generate\_cpp.py} to generate the C++17 files named above. For compiler and library details run \src{python -B -S ../guide.py triad}. Keep assertions enabled.
\end{itemize}
The $122390$ entries of \src{cells.log} are signed
numerators in units of $2^{-108}$ for the $14\cdot4061$ single
integrals and $8\cdot8192$ double integrals of \eqnoat{abs}.
The error allowances are applied after reading these integers.
Regeneration verifies the finite estimates under the stated arithmetic
model. The distribution results cited from \SY{} are separate inputs.

\lead{What is checked independently.}
The final column of the extra-pair table and the two columns of the
single-prime table are outputs of the computation. For an explicit
comparison run \src{python -B -S audit.py ../rebuild} after regeneration.
This compares all $2435$ lower bounds and all $122390$ integer numerators
entry by entry. The separate script \src{anc/check\_article.py} reads the typeset tables in the source files, checks them
against the data and recomputes the strict inequality in
\eqnoat{balance} from the rounded entries.

\lead{What the margin measures.}
The excess over two obtained after charging the eight extra pairs is
just over $4.93\cdot10^{-6}$. The comparison uses the original
admissible tuple, so it only tests the chosen span and this choice of
parameters. For a smaller even span the set of pair costs changes
again. No assertion about an optimal span follows from this margin.

\endgroup
\beginpart{D}{D. Clusters of primes}{D / Clusters of primes}
\begingroup
\def\E{\mathbb E}
\def\one{\mathbf 1}
\def\dd{\,\mathrm d}
\def\ee{\mathrm e}
\def\reals{\mathbb R}
\def\An{\mathcal A_5}
\def\Bn{\mathcal B}
\def\basis{\mathcal E}
\def\Dq{\mathop{\rm disc}\nolimits}
\def\prc{\preccurlyeq}
\def\xlen{\log_X}
\def\dt{d_{\rm e}}
\def\cth{c_{\rm s}}
\def\ct#1{\par\begingroup\centering\renewcommand{\arraystretch}{1.17}#1\par\endgroup}
\def\sya{\cite{SY}}\def\syb{\cite{SY2}}\def\syr{\cite{SY1}}
\def\BI{\cite{BI}}\def\PM{\cite{Pol}}\def\RS{\cite{RS}}
\section{Bounds for all cluster sizes}\label{clu:start}
Here $m$ counts gaps, so a cluster consists of $m+1$ consecutive primes. We use $K$ for the number of shifts, unrelated to the binary kernel in Part A. For the work of Song and Yue we write SY1, SY2 and SY3 for \cite{SY1,SY2,SY}, respectively. In particular SY3 is the paper called SY in Part C.

\begin{mainresult}\label{thm:clusters}
Using the convolution and dispersion estimates specified below, for every integer $m\ge1$ we have
\begin{equation}\label{clu:three}
  \begin{aligned}
 H_m&<1\,800\,000\,\exp(3.75978622\,m),\\
 H_m&<1\,000\,000\,\exp(3.759789\,m),\\
 H_m&<\phantom{1\,}675\,000\,\exp(3.759791\,m).
 \end{aligned}
\end{equation}
Moreover $\limsup_{m\to\infty}m^{-1}\log H_m<3.7597846266$.
\end{mainresult}

The first problem is to increase the product of the mass $\mu$ of a minorant and its level of distribution $d$. This gives the asymptotic threshold $2/(d\mu)$. Explicit constants for every $m$ require a trial function for the Maynard sieve and a bound on the number of shifts. The better exponent matters for large groups, while a smaller prefactor helps with small ones. We will not appeal to a distribution theorem for our minorant as an extra assumption. Instead we derive the range from stated estimates for convolutions and dispersion.

\subsection{The distribution condition}
Put $\ell=\log X$ for large $X$ and call $\log_X L$ the length exponent of a number or scale $L$. Fix
\[
 d=0.5329885,\qquad \delta=4\cdot10^{-7},\qquad \eta=10^{-6}.
\]
Choose one nonzero class $b_p$ at each prime $p$. For squarefree $q$ they specify $b_q$ by the Chinese remainder theorem. For a finitely supported function set
\[
 \Dq_q(f)=\sum_{n\equiv b_q\bmod q} f(n)
      -\frac{1}{\varphi(q)}\sum_{(n,q)=1} f(n).
\]
Write $\basis(d,\delta;f)$ if for every $A>0$, uniformly in those choices,
\begin{equation}\label{clu:1}
 \sum_{\substack{q\le X^d,\ q\ {\rm squarefree}\\p\mid q\Rightarrow p<X^\delta}}
                 |\Dq_q(f)|\ll_A X\ell^{-A}.
\end{equation}
This includes all divisors in the specified range of any product of distinct primes below $X^\delta$, for an arbitrary fixed unit class modulo the product.

\subsection{The sieve criterion}
Suppose for now that $\rho\le\one_{\mathbb P}$ is bounded, supported on $[X,2X)$ with no prime factors below $X^\delta$ on its support, satisfies \eqref{clu:1}, and has sum $(\mu+o(1))X/\ell$ with $\mu>0$. Let $F\ne0$ be a real $L^2$ function supported on
\[
  \sum_{i=1}^{K}t_i\le1,\qquad 0\le t_i\le\alpha:=2\delta/d .
\]
By Baker and Irving \cite[Lemmas 14 and 15]{BI}, the criterion
\begin{equation}\label{clu:2}
 B(F):=\frac{\sum_{i=1}^K\int(\int F\dd t_i)^2\dd t_{\ne i}}
                     {\int F^2\dd t_1\cdots\dd t_K}
      >\frac{2m}{d\mu}
\end{equation}
ensures infinitely many translates of any admissible $K$-tuple with at least $m+1$ prime entries. The strict margin permits approximation by smooth functions supported in the interior. Each coordinate integration is continuous in $L^2$ by Cauchy's inequality on the bounded fibre. After scaling by $d/2$ each coordinate is below $\delta$ and their sum below $d/2$, with a fixed margin. Consequently the square of the sieve weight requires only moduli below $X^d$ with prime factors below $X^\delta$, including the preliminary modulus of size $X^{o(1)}$.

A tuple is admissible if it misses some residue class for every prime. We may choose $K$ consecutive primes larger than $K$. They miss zero modulo each $p\le K$ and cannot cover every class for $p>K$. An interval containing $m+1$ or more primes contains $m+1$ consecutive primes in the full sequence. We fix $m,K$ before letting $X$ tend to infinity.

\subsection{Why one choice of classes at each prime suffices}\label{clu:classes}
For each $p$ let $C_p$ be a set of between one and $K$ unit classes. Write $D_q$ for the maximum absolute discrepancy for $\rho$ over classes whose reductions belong to $C_p$ for $p\mid q$. Choose one class at each prime independently and uniformly in $C_p$. The probability of hitting a fixed maximizing class is at least $K^{-\omega(q)}$. Averaging \eqref{clu:1} gives
\[
 \sum_q K^{-\omega(q)}D_q\ll_A X\ell^{-A}.
\]
Here and below the sums are over the moduli of \eqref{clu:1}. Since $\rho$ is bounded and $q<X$, counting in one class gives $D_q\ll X/q$. For fixed $B>0$,
\[
 \left(\sum_q\tau(q)^B D_q\right)^2
 \le\left(\sum_q K^{-\omega(q)}D_q\right)
     \left(\sum_q K^{\omega(q)}\tau(q)^{2B}D_q\right).
\]
The second parenthesis is $\ll X\ell^{O_{K,B}(1)}$, by $\tau(q)=2^{\omega(q)}$ for squarefree $q$ and the Euler product $\prod_{p<X}(1+K2^{2B}/p)$. The first supplies any logarithmic saving.

In the square of the weight with $n+h_i$ distinguished, assigning $p$ to another shift $n+h_j$ imposes $h_i-h_j\bmod p$. Small primes, including those dividing nonzero differences of shifts, are in the preliminary modulus with one admissible class. The number of options per remaining prime is bounded by $K$, and the multiplicity for a fixed modulus is at most a fixed power of $\tau(q)$ depending on $K$. Fixed displacements of the endpoints cost a total $O(X^{d+o(1)})$. The same argument applies with the modified parameters used for the smallest $m$.
\section{A minorant and its four loss regions}\label{clu:rho}
Fix
\[
 a=0.429060001,\quad r=1-2a=0.141879998,\quad D=7a-3=0.003420007.
\]
We have $a=3r+D$. Consider squarefree $N\in[X,2X)$ all of whose prime factors exceed $z=(2X)^r$. Write $x_i=\log_N p_i$ for their shares, so that $x_i>r$ and $\sum x_i=1$. A set of positions is small if the sum of its shares is less than $a$ and large if that sum exceeds $1-a$. Retain a list only when every subset is small or large. Set $\rho=0$ on all discarded integers, including integers off the specified support.

\subsection{The five terms}
Following \cite[Definition~3.43]{SY}, on a retained list put
\begin{equation}\label{clu:3}
                  \rho=U+2J-6K_3-6V-12K_4 .
\end{equation}
Here $U$ is the sum of $(-1)^{|S|}$ over the small subsets $S$, including the empty set. The integer $J$ counts partitions into three nonempty small blocks. The integer $K_i$ counts large sets of $i$ positions all of whose proper subsets are small. For $V$ single out one position and partition the rest into three nonempty blocks such that the union of every two blocks is large. Blocks of a partition are unordered.

If one share is large, its complement is small. Only $U$ can contribute, and inclusion--exclusion on the complement gives the prime indicator. Otherwise every singleton is small. There are between three and seven positions since $2a<1<8r$. For three positions all pairs are large and $U=-2$, $J=1$, with the other counts zero. For four positions exactly one of each complementary pair of edges is large. The three large edges form a star or a triangle. In either case $U=0$, $J=3$. In the first case $K_3=1,V=0$ and in the second $K_3=0,V=1$. Thus $\rho=0$ in both sizes.

For five positions with no small triple, every pair is small by complementation. Call this region $\An$. We have $U=1-5+10=6$. The partition sizes for $J$ must be $1,2,2$, giving five choices of a singleton and three pairings of the rest, so $J=15$. All ten triples are minimally large and $V=K_4=0$. Hence $\rho=-24$. For six or seven positions, two disjoint triples cannot both be large. It remains to treat lists with a small triple.

\subsection{Small triples}
Let $n\ge5$ and let $x,y,z'$ form a small triple. Each of its shares lies in $(r,r+D)$. For an additional share $u$, the alternative $u+x+y<a$ implies $u<r+D$, while $u+x+y>1-a$ implies $u>r+z'>2r$. In the latter case $u+x<a$ gives $u<2r+D$, and $u+x>1-a$ gives $3r<r+y+z'<u<a$. Consequently
\[
 x_i=b_i r+D z_i,\quad b_i\in\{1,2,3\},\quad 0\le z_i\le1,\quad
 \sum b_i=7,\quad\sum z_i=2 .
\]
Indeed $6r+7D<1<8r$ and $1-7r=2D$. As $3r+3D<1-a$ and $4r>a$, among retained lists a subset is small exactly when its $b_i$ sum to at most three. Inserting that rule into \eqref{clu:3} gives
\ct{\small\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$b_i$ & $U$ & $J$ & $K_3$ & $V$ & $K_4$ & $\rho$\\
\midrule
$1,1,1,1,3$&$-2$&7&0&0&1&0\\
$1,1,1,2,2$&4&13&6&3&0&$-24$\\
$1,1,1,1,1,2$&0&45&10&15&5&$-120$\\
$1,1,1,1,1,1,1$&$-20$&175&0&105&35&$-720$\\
\bottomrule
\end{tabular}}
This proves $\rho\le\one_{\mathbb P}$. Denote the last three regions by $\Bn_n$ for $n=5,6,7$. There are $s=2n-7$ ones and $7-n$ twos. Sort $z_i$ increasingly within each group. Up to boundary sets of measure zero, in addition to the consecutive spacings in the two groups we need the nonnegativity of
\[
             1-z_s-z_{s-1}-z_{s-2},\qquad 1-z_s-z_n\quad(s<n).
\]
These give the largest sums for weight three. Weight at most two is harmless since $2D<r$, and larger weights are treated by complementation.

\ct{\small\begin{tabular}{@{}clrl@{}}
\toprule
$n$ & Multipliers of spacings, then slacks & $j_n$ & $|\rho|\operatorname{vol}(\Bn_n)$\\
\midrule
5&$2,4,3,\ 1,6$&$1/144$&$D^4 j_5$\\
6&$3,6,5,4,\ 4,3$&$1/4320$&$D^5 j_6$\\
7&$3,6,9,12,8,4,\ 7$&$1/435456$&$D^6 j_7$\\
\bottomrule
\end{tabular}}
The indicated combination of the forms is $7-3\sum_i z_i=1$. Setting the vector of scaled forms to successive coordinate vectors gives vertices in $[0,1]^n$. Thus the other bounds on the $z_i$ are redundant. The absolute edge determinant in the first $n-1$ coordinates is $j_n$, computable by elimination as in the function \texttt{vertices} in the accompanying scripts. The volume factor $1/(n-1)!$ cancels $|\rho|$.

\subsection{The limiting measure}
On ordered lists $x_1\le\cdots\le x_n$ with $\sum x_i=1$, after normalizing by $X/\ell$ the limiting measure for $n>1$ is
\[
              \frac{\dd x_1\cdots\dd x_{n-1}}{x_1\cdots x_n}.
\]
For a product $v$ of the first $n-1$ factors, the last prime has $(1+o(1))X/(v x_n\ell)$ possibilities away from the boundary, by the prime number theorem. Partial summation over the other primes gives $\dd x_i/x_i$. First use boxes away from all walls, then approximate from inside and outside. The density is bounded and changing the base of the logarithm and the cutoff $z$ moves the boundaries by $O(1/\ell)$. Equivalently one can use the change of variables of Part A with $X\le N<2X$. The atom of primes has mass one. Write $1-\mu$ for the total positive loss from composites.

In $\An$, putting $v_i=x_{i+1}-x_i$, the condition $x_4+x_5\le a$ gives $2v_1+4v_2+6v_3+3v_4\le5a-2$. It already forces $x_1\ge1-2a$ since $x_2+x_3\le x_4+x_5$. The absolute Jacobian from $v$ to the first four $x_i$ is $1/5$. Hence
\[
  |\rho|\operatorname{vol}(\An)=
       \frac{24(5a-2)^4}{5\cdot 4!\cdot 2\cdot4\cdot6\cdot3}
       =\frac{(5a-2)^4}{720}.
\]

\point{Range of the geometry.}
The classification, including the zero values for the smaller lists,
holds for all $0.4000001\le a\le0.4296602$ with $r=1-2a$.
For $a\le3/7$ there is no small triple and the only loss is on
$\An$. For $3/7<a\le0.4296602$ we have $0<D\le0.0076214$.
The inequalities $6r+7D<1<8r$, $3r+3D<1-a$, $4r>a$ and $2D<r$
used above hold throughout this interval, as is seen by checking
the endpoints of the affine inequalities. The same volume formulas
therefore apply in \eqref{tri:adaptive}. We return to $a=0.429060001$
for the rest of Part D.

\subsection{Local orders for the mass}\label{clu:mass}
For each of $\An$ and $\Bn_5$ let $W=(w_{ji})$ be the vertex matrix, $m_i=\sum_j w_{ji}/5$ and $x_i=\sum_j\lambda_j w_{ji}$. By the simplex identity preceding Lemma~\ref{criterion}, as used in \cite{HG},
\[
   |\rho|\operatorname{vol}\,\E_\lambda\frac1{\prod x_i}
    = w\E_t\frac1P,\qquad
   w=\frac{|\rho|\operatorname{vol}}{\prod m_i},\quad
   P=\prod_j\sum_i \frac{w_{ji}}{m_i}t_i .
\]
The five linear forms sum to five, so $1\ge P\ge\min_i P(e_i)>0.96$ by the vertex computations below. With $Y=1-P$ we have
\begin{equation}\label{clu:4}
   \sum_{j=0}^qY^j\le\frac1P\le
     \sum_{j=0}^{q-1}Y^j+\frac{25}{24}Y^q \qquad(q\ge1).
\end{equation}
Use $q=3$ on $\An$ and $q=1$ on $\Bn_5$. For $\Bn_6,\Bn_7$ the volume bound $D^{n-1}j_n/(2^{7-n}r^n)$ suffices.

On $\An$ the first vertex has every $x_i=1/5$. Obtain the other four by assigning the whole budget $5a-2$ to one spacing. For $\Bn_5$ use $x_i=b_i r+D z_i$ where the rows give the values of $z$.
\[
 \left(\begin{array}{ccccc}
 0&1/2&1/2&1/2&1/2\\
 1/4&1/4&1/2&1/2&1/2\\
 1/3&1/3&1/3&1/3&2/3\\
 0&0&0&1&1\\
 1/3&1/3&1/3&1/2&1/2
 \end{array}\right).
\]
Write $M_j=\E P^j$ on $\An$ and $N_1=\E P$ on $\Bn_5$. Expanding and using
$\E\prod_i t_i^{\alpha_i}=4!\prod_i\alpha_i!/(4+\sum_i\alpha_i)!$ gives the following outward bounds.

\ct{\small\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Lower bound & Upper bound\\
\midrule
\(\min P\) on \(\An\)&0.965451746717079&0.965451746717080\\
\(\min P\) on \(\Bn_5\)&0.999952221603037&0.999952221603038\\
\(w_A\)&0.001952949833901&0.001952949833902\\
\(w_B\)&0.000000003994610&0.000000003994611\\
\(M_1\)&0.997863529403151&0.997863529403152\\
\(M_2\)&0.995737221350860&0.995737221350861\\
\(M_3\)&0.993620982577030&0.993620982577031\\
\(N_1\)&0.999993035547319&0.999993035547320\\
\bottomrule
\end{tabular}}

Substituting in \eqref{clu:4} gives
\[
\begin{aligned}
 L_A&\le w_A\left(3-3M_1+M_2+\tfrac{25}{24}(1-3M_1+3M_2-M_3)\right)\\
     &<0.001957142290473,\\
 L_{B,5}&\le w_B\left(1+\tfrac{25}{24}(1-N_1)\right)<0.000000003994640,\\
 L_{B,6}+L_{B,7}&\le D^5/(8640r^6)+D^6/(435456r^7)<0.000000000006643.
\end{aligned}
\]
Subtracting these four losses from one yields
\begin{equation}\label{clu:5}
 \mu>0.998042853708,\qquad
 \frac2{d\mu}<3.7597846266<3.759784627=:b .
\end{equation}
It therefore suffices to obtain $B(F)>bm$ once \eqref{clu:1} is proved for \eqref{clu:3}.

\point{Effect of the third moment.}
Keeping the other bounds fixed, the order-two upper estimate for the mean on $\An$ is $2-M_1+\frac{25}{24}(1-2M_1+M_2)$. With the same $0.96$ in \eqref{clu:4}, this puts the resulting upper estimate for $2/(d\mu)$ between $3.75978462899$ and $3.75978462900$. It would not certify $b$. The third moment gives \eqref{clu:5}. This calculation compares two particular enclosures. There is no minimality claim about the order.
\section{Distribution of the minorant}\label{clu:conv}

\subsection{External convolution estimates}
Throughout Part D, $u*v$ denotes Dirichlet convolution. A coefficient sequence at scale $N\ge1$ has support in $[cN,CN]$ for fixed $0<c<C$ and is bounded in absolute value by $O(\tau(n)^C\ell^C)$. A smooth factor is $\psi(n/N)$ with fixed compact support in $(0,\infty)$ in the scaled variable, and derivatives of each fixed order bounded by powers of $\ell$. Property $S$ of a coefficient $\beta$ of scale $N$ means, for some $C$ and every $A>0$,
\[
 \left|\Dq_q(\beta\,\one_{(\cdot,v)=1})\right|
       \ll_A\tau(qv)^C N\ell^{-A}
\]
for $v,q\ge1$ and any unit class, including nonsquarefree $q$ as in \cite[Definitions~2.2 and 2.3]{SY1}. In this display the discrepancy is extended to an arbitrary specified unit class modulo $q$.

We use $(d_0,\dt)=(d,0.53298971)$ or $(0.532,0.532002)$. The moduli in \eqref{clu:1} up to $X^{d_0}$ belong to $\mathcal Q^*(\dt)$ of \cite[Definitions~2.40 and 2.41]{SY}. Indeed, append each prime factor to the currently shorter of two lists, so their total length exponents differ by at most $\delta$. To each list append copies of $2$ with combined length exponent $1.5\delta+O(1/\ell)$ per list, rounding upwards. Multiplicities are allowed in the lists and $q$ need only divide the product. The combined exponent is below $\dt$ since $d_0+3\delta<\dt$. Each list has total exponent $v<0.2852$ and no entry of length exponent $\ge0.057$. Let $A(y)$ sum lengths at least $y$. For $10^{-9}\le y\le\delta$, the appended twos have smaller length when $X$ is sufficiently large, so $A(y)+1.5y\le v$. For $\delta<y<0.057$ we have $A(y)=0$ and $1.5y<0.23977$. These verify every list condition.

The convolutions have support in $[X/2,3X]$ with product of scales $\asymp X$. Write $t=\dt+2\cdot10^{-7}$. In \cite[Definitions~2.43 and 2.44]{SY} one choice per prime suffices for \eqref{clu:1} and the extra divisor weight may be dropped. We use the following ranges.
\begin{enumerate}[label=\textup{Type \Roman*.},leftmargin=18mm]
\item One coefficient and a smooth factor whose length exponent is at least $2\dt-0.74997$, by \cite[Lemma~2.48]{SY}.
\item Two coefficients, the shorter with property $S$ and exponent $4t-1.699997\le\gamma\le1/2$, by \cite[Lemmas~2.55 and 2.60]{SY}.
\item One coefficient and three smooth factors, by \cite[Lemmas~2.83 and 2.84]{SY}. We check the numerical conditions below.
\end{enumerate}

\subsection{Separation of variables and boundary errors}\label{clu:edge}
Use a smooth nonnegative partition of unity on intervals of relative width $\varepsilon=\ell^{-L_0}$. The number of variables after grouping is bounded independently of $X$, so the number of cells is at most a fixed power of $\ell$. We first choose $L_0$ sufficiently large in terms of the saving sought, and then choose sufficiently strong logarithmic savings in the convolution estimates. Each partition factor has derivatives of order $j$ bounded by $O_j(\varepsilon^{-j})$ in its scaled variable.

At the boundary of a test $v\mid N$, $v=N^a(1+O(\varepsilon))$, fixing $v\asymp X^a$ confines $N$ to an interval of length $O(X\varepsilon)$. In a unit class modulo $q$ there are $O(1+X\varepsilon/(qv))$ multiples if $(q,v)=1$ and none otherwise. Summing over $q,v$ costs
\[
             \ll X\varepsilon\ell+X^{d+a},\qquad d+a<1.
\]
This holds for every class and hence for the mean. At $1-a$ use the complementary divisor, and at the endpoints $X,2X$ take $v=1$. Impose $p>z$ directly on marked primes.

To accommodate divisor weights apply Cauchy's inequality with doubled exponent. For fixed $B>0$, any unit class and $q\le X^d$,
\[
 \sum_{\substack{N\asymp X\\N\equiv b_q\bmod q}}\tau(N)^B
                 \ll_B (X/q)\ell^{O_B(1)} .
\]
Indeed $O(1)$ factors exceed $X^{0.1}$, counting multiplicity. Greedily group the others into products up to $X^{0.1}$. Consecutive completed groups together have product exceeding $X^{0.1}$, so there are $O(1)$ groups. Choose the group with the most divisors. Submultiplicativity gives
$\tau(N)^B\ll_B\sum_{v\mid N,\ v\le X^{0.1}}\tau(v)^{B'}$
for a fixed $B'$. Now $qv<X$ and $\sum_{v\le X^{0.1}}\tau(v)^{B'}/v$ is at most a power of $\ell$ by the Euler product. The partition of unity is summed before this estimate on the boundaries. In particular there is no multiplier for the number of cells in this error.

For a repeated prime $z<p\le X^{0.32}$ sum $O(1+X/(qp^2))$ over $p,q$. For larger $p$ write $N=vp^2$ with $v\ll X^{0.36}$. For a fixed $v$ there are at most $2^{\omega(q)}$ square roots in a unit class by squarefreeness and the Chinese remainder theorem. Thus
\[
  \sum_{v\ll X^{0.36}}\sum_{q\le X^d} 2^{\omega(q)}
       \left(1+\frac{\sqrt{X/v}}q\right)
       \ll X^{o(1)}(X^{d+0.36}+X^{0.68}).
\]
Including any fixed powers of divisor functions, the total error is bounded by
\[
 X^{o(1)}(X^{1-r}+X^{d+0.32}+X^{0.68}+X^{d+0.36}).
\]
All exponents are below one. Averaging over the unit classes has the same bound.

\subsection{Opening the blocks}
First drop the requirement that every subset be small or large in
\eqref{clu:3}. Keep the defining tests in each term. The excess is
supported on lists with a subset of length in $[a,1-a]$. Subdivide the
full prime list and on each cell with such a subset choose the first
one in a fixed order. The indicators of the tests are then constant
off the boundary cells of Section~\ref{clu:edge}. Subtract the excess
as a convolution of two groups of prime variables. We may sum over all
orders with divisor $n!$ for a list of $n$ distinct primes. Thus no
comparisons between neighbouring primes are needed. Both groups have
length exponent at least $a-o(1)$ and have property $S$, so this
subtraction uses the extension of Type II proved below.

For the remaining terms, $U,K_3,K_4$ require separate prime labels
only for the chosen subset. There is one remaining block of integers
with prime factors above $z$. In $J,V$ there are three nonempty
blocks of this kind and in $V$ there is a further distinguished prime.
Divide by the factorial of the number of labels in the first case,
and by $3!$ in the second. Dropping the distinctness requirements
costs only the repeated prime estimate in Section~\ref{clu:edge}.

Let $R_z(n)$ denote the indicator that all prime factors exceed $z$,
including $R_z(1)=1$. Set $C(p^j)=-1/j$ for $p\le z$, $j\ge1$, and
zero elsewhere. Comparison of the formal Euler factors gives
\[
 R_z=\mathbf 1*\exp_*C,\qquad
 \exp_*|C|=\one_{\{n:\,p\mid n\Rightarrow p\le z\}},\qquad
 \exp_*C=\sum_{h\ge0}\frac{C^{*h}}{h!}.
\]
Here $\mathbf 1$ is the constant sequence, and the convolution unit
is the zeroth power. For example, exponentiating
$-\sum_{j\ge1}u^j/j$ gives $1-u$. For each integer these sums are
finite. If a label $p^j$ exceeds $z$, then $N$ has a divisor
$p^i\in(z,z^2]$ with $i\ge2$. On a dyadic scale $Y$ there are
$O(\sqrt Y\ell)$ such powers. Counting $O(1+X/(qp^i))$ multiples per
class gives a total
$X^{o(1)}(X^{1-r/2}+X^{d+r})$ in \eqref{clu:1}. We omit those labels.

Split $C=C_>+C_{\le}$ at $X^{0.02}$ and use
$\exp_*C=(\exp_*C_>)*(\exp_*C_{\le})$. Keep the $g$ larger labels
separate with factor $1/g!$. In the ordered sequence of smaller labels
close each part when its product first reaches $X^{0.02}$. Its
length exponent is then at most $0.04$. There is at most one final
part of exponent below $0.02$ per block. Once we prescribe the counts
$h_i$ in the parts, the conditions on each part are internal to it.
Attach $1/h_i!$ to its sequence. The remaining scalar is
$\prod_i h_i!/(\sum_i h_i)!\le1$. Absolute values of the coefficients
of each part are at most one by the identity for $\exp_*|C|$.

Before subdivision the sum of absolute contributions from one block
is bounded by $\mathbf 1*\exp_*|C|\le\tau$. For a fixed number of
blocks and labels their factorizations at $N$ cost at most a fixed
power of $\tau(N)$. This justifies the boundary estimates even after
the expansions. There are boundedly many parts. The choices of their
counts cost a power of $\ell$ because $h_i\ll\ell$. Each block yields
a smooth free factor from the sequence $\mathbf 1$ on localization.
The nonempty requirement excludes only the choice of all factors
equal to one. At bounded scale one can isolate the integer one by
a smooth cutoff separated from all other integers.

\subsection{The short factor and its distribution in small moduli}
We give the argument for the closed parts, individual labels and
smooth factors of exponent at least $0.019$, following the proof of
\cite[Lemma~3.890]{SY1}. A bounded coefficient on scale $Y$ costs
$O(1+Y/q+Y/\varphi(q))$ by direct counting. Since
$q/\varphi(q)\le\tau(q)$, only $q\le\ell^B$ for sufficiently large
fixed $B$ require proof. For smooth factors use partial summation,
removing common factors with $v$ by inclusion--exclusion. For marked
primes use Siegel--Walfisz.

Let $Y\ge X^{0.019}$ be the scale of a part and
$P_0=\exp(\sqrt\ell)$. Terms having no prime base $\ge P_0$ cost
$\ll Y\exp(-0.019\sqrt\ell)\ell^{O(1)}$. Indeed Rankin's bound with
exponent $1-1/\sqrt\ell$ gives this since
$p^{1/\sqrt\ell}\le\ee$ for $p\le P_0$ and the Euler product costs
only a power of $\ell$. Higher powers of bases $\ge P_0$ cost
$O(Y/P_0)$ by summing multiples of squares. In the remaining terms
mark the first label with prime base $p\ge P_0$. Holding all the other
labels fixed, of product $v'$, leaves an interval for $p\asymp Y/v'$.
Indeed all conditions for closure are lower or upper bounds on
partial products. The condition of being first refers only to the
earlier bases. Since $\log p\ge\sqrt\ell$, Siegel--Walfisz supplies
arbitrarily large powers of $\ell$ in saving, also after the smooth
cutoff by partial summation. The exclusion of $p\mid v$ costs at
most $\tau(v)$ prime choices per $v'$. After removing a marked
label the sum of the remaining absolute weights for fixed $v'$ is
bounded by the exponential identity. Sum harmonically over $v'$ and
over the $O(\ell)$ positions. For the exclusions $v'\ll Y/P_0$,
so the cost is $\ll\tau(v)(Y/P_0)\ell^{O(1)}$.

A group containing one factor with $S$ has $S$. Fix its other factors.
Those not coprime to $qv$ contribute zero. For the others only the unit
class changes, and summing their absolute weights divided by their
scales costs a power of $\ell$. The three final short parts together
with three free factors of exponent less than $0.019$ have total
exponent below $0.12$. A group of exponent at least $a-o(1)$ must
therefore contain a factor with $S$.

\subsection{One block}
For $U$ begin with all marked labels. For $K_3,K_4$ set aside a
label of smallest \emph{scale} on the cell, breaking ties by index.
This choice is constant on the cell and introduces no comparison
of two prime variables. Each pair is a proper subset and is small,
so the omitted exponent is at most $a/2+o(1)<0.215$. Start with
the remaining labels, a small set. In both cases adjoin the parts
from $\exp_*C$ until the exponent first reaches $a$. Each part
has exponent at most $r+o(1)$, so a crossing gives Type II since
$a+r=1-a$.
If there is no crossing the smooth factor has exponent at least
$1-a-0.215-o(1)>2\dt-0.74997$, giving Type I.

\subsection{Three free factors}
In $J,V$ each pair of entire blocks has a large sum. For $J$ use
the small complementary block. If two free factors have a small
sum, restore nonfree parts of those blocks until crossing $a$.
Since each added exponent is at most $r+o(1)$ we get Type II.
A pair already in $[a,1-a]$ gives Type II directly.

In the remaining case all three pairs of free factors have length
exponents at least $1-a-o(1)$. Adding the inequalities leaves
exponent $0\le w\le(3a-1)/2+o(1)$ for the rest. No free factor has
exponent above $a+o(1)$, by the inequality for the opposite pair.
Take $\dt=0.53298971$ and $t=\dt+2\cdot10^{-7}$. In
\cite[Lemma~2.84]{SY} we use
\[
\begin{aligned}
 a_3&=0.300004+4(t-1/2),\qquad N_iN_j\ge X^{1-a_3-o(1)}\quad(i\ne j),\\
 w_*&=\min\left(0.145,\frac{1-t-8(2t-1)/3-10^{-5}}2,
                       \frac{9-15t}7-3\cdot10^{-6}\right).
\end{aligned}
\]
Here $0.53158\le t\le0.53749$, $a<a_3<0.45$ and hence
$N_i\le X^{0.45}$, where $N_i$ denote the three free scales.
Moreover $w_*-(3a-1)/2=97/(2\cdot10^9)>0$.
This verifies Type III, including the scale conditions of
\cite[Lemma~2.83]{SY}.

\subsection{The remaining range of Type II}
Let $\gamma=\xlen N$ for the shorter scale. When the scales are
comparable, use $\sqrt X$ for both, adjusting the fixed constants of
support. Then $a-o(1)\le\gamma\le1/2$. For $\gamma\ge0.432$ apply
\cite[Lemma~2.60]{SY} since $4t-1.699997=0.43196264$. For all
$q\le X^{0.532}$ take $t=0.5320022$ instead, with threshold
$0.4280118<a$. Split the remaining moduli into dyadic blocks
$q\asymp X^\theta$ starting at the lower end. It suffices to prove
\eqref{clu:1} in the range
\begin{equation}\label{clu:6}
     0.532\le\theta\le d,\qquad a-o(1)\le\gamma<0.432 .
\end{equation}
We have $a-(4d-1.702894)=10^{-9}$. We now use
\cite[Definitions~3.230--3.233]{SY2} with arbitrary consistent
residue classes. The eighth moment below is used only in this step.
It does not replace the preceding check for three smooth factors.

\subsection{Choosing the factors of the modulus}\label{clu:factors}
Fix coefficients $\alpha_1,\beta_1$ at scales $X/N,N$, independent of
the modulus, with $\beta_1$ satisfying $S$. For each $q$ in a block of
\eqref{clu:6} choose a decomposition
$q=B_1B_2B_3B_4$, writing $\mathfrak r=B_1B_2$ and $s_0=B_3B_4$.
Set $\beta=0.27\eta$. In any fixed order read the prime factors,
taking the longest unused prefix that stays below or at the target
at each step. The first unused prime starts the next step.
\begin{enumerate}
\item Choose $B_1$ up to exponent $0.2971015$.
\item Fill the exponent of the whole $\mathfrak r$ up to $\gamma-\beta$.
The shortfall $b_2$ satisfies $f_0:=\gamma-\xlen\mathfrak r=\beta+b_2$.
\item Choose $B_3$ up to exponent $1/2-\gamma+(f_0-\beta)/2$
with shortfall $b_3$. The rest is $B_4$.
\end{enumerate}
Each shortfall is in $[0,\delta]$. Every prime has exponent less than
$\delta$, and the combined exponent after the third step is at most
$1/2<\theta$. Consequently
\[
 \xlen B_4=\theta-1/2+(f_0+\beta)/2+b_3+O(1/\ell).
\]

Group $\mathfrak r\asymp R=X^\sigma$ and $B_1\asymp\Delta=X^\zeta$
dyadically. For each fixed $\mathfrak r$ within a group choose one of
the resulting divisors $B_1$ for every completion. This leaves both
$\mathfrak r$ and $z_0:=B_4\mid s_0$ unchanged. Put
$f=\gamma-\sigma$ and $h=2\theta-1+f$. If $X^u$ is the product
scale of the two $z_0$ in two copies with common $\mathfrak r$, then
\[
    u-h=\beta+b_3^{(1)}+b_3^{(2)}+O(1/\ell).
\]
In particular the shortfall $b_2$ cancels. Before dyadic errors we
have $f/\eta\in[0.27,0.67]$ and $(u-h)/\eta\in[0.27,1.07]$.
For all sufficiently large $X$ we may use the closed ranges
\begin{equation}\label{clu:ranges}
 \zeta/\eta\in[297101,297102],\quad f/\eta\in[0.25,0.7],\quad
 (u-h)/\eta\in[0.25,1.1].
\end{equation}
\section{Dispersion at the lower end of Type II}\label{clu:dispers}
We write $A\prc B$ for $|A|\ll_\epsilon X^\epsilon B$ for every $\epsilon>0$. Work in one of the groups of Section~\ref{clu:factors} and put
\[
  \mathcal D=\sum_q\lambda_q\Dq_q(\alpha_1*\beta_1),\qquad |\lambda_q|\le1.
\]
We seek $\mathcal D\ll_A X\ell^{-A}$ uniformly in these complex coefficients. The freedom of choice in \cite[Definitions~3.230--3.233]{SY2} allows the phase of each coefficient to undo that of the corresponding discrepancy. We use precisely the consistent unit classes of \eqref{clu:1}.

\subsection{Separation by conductor}
In the character expansion let $F_1$ be the part of the conductor on $s_0$ and $E_0=s_0/F_1$. Put $\xi=10^{-8}$ and separate $\mathcal D_-$, where $F_1\le X^\xi$, from $\mathcal D_+$, where $F_1>X^\xi$. The reduction of \cite[Lemmas~3.234, 3.237 and 3.262]{SY2} applies provided
\[
       \sigma+\xi\le1/2-0.97\eta,\qquad f\ge\xi,\qquad h<\gamma .
\]
In its notation, with $\mathcal B_{E_0}$ the nonnegative dispersion squares,
\begin{equation}\label{clu:7}
\begin{aligned}
 \mathcal D_-&\ll_A X\ell^{-A},&
 |\mathcal D_+|/X&\prc\sum_{E_0}\sqrt{\mathcal B_{E_0}}/\varphi(E_0),\\
 \mathcal B_{E_0}&\prc R/N+X^{-\xi}+\mathcal R_{E_0}+X^{-100}.
\end{aligned}
\end{equation}
The hypotheses include one split per modulus, a divisor $B_1\mid\mathfrak r$ depending only on $\mathfrak r$ and a fixed $z_0\mid s_0$ for each split. All three choices precede squaring.

More precisely take $M=X/N$ and a nonnegative compactly supported smooth $\psi$ on $(0,\infty)$ majorizing one on the normalized support of the longer factor. In \cite[Definitions~3.235--3.236]{SY2} the square is
\[
 \frac R{MN^2}\sum_{\mathfrak r\asymp R,\,w}
 \psi(w/M)\left|\sum_{F_1,n}
 \lambda_{\mathfrak r E_0F_1}\beta_1(n)\one_{(n,E_0)=1}
 \one_{wn\equiv b_{\mathfrak r}\bmod\mathfrak r}
 D_{F_1}(wn)\right|^2
\]
where the inner sum uses only the chosen splits with $s_0=E_0F_1$ and $F_1>X^\xi$, and
\[
 D_{F_1}(v)=\prod_{p\mid F_1}
       \big(\one_{v\equiv b_p\bmod p}-\one_{p\nmid v}/(p-1)\big).
\]

\subsection{Scales in the remainder}
Pair $F_1,F_2\asymp X^{\theta-\sigma}/E_0$ and put $g=(F_1,F_2)$.
Take $v_i\mid F_i/g$, $V=v_1v_2$, $c_0\mid V$. Write $b_i'=F_i/(gv_i)$, $z_i'=(z_{0,i},b_i')$.
Let $U$ be the dyadic scale of $z_1'z_2'$ and $G$ the scale of its greatest common divisor with a second such product. By \cite[Definitions~3.242, 3.247--3.248, 3.253 and Lemma~3.256]{SY2},
\[
 \frac{X^u}{E_0^2g^2 V}\ll U\ll X^u,\quad 1\le G\ll U,\qquad
 Z_0=\frac{X^{2\theta-2\sigma}}{E_0^2g^2 V},\quad
 J=\frac{c_0 X^{h+\epsilon_0}}{E_0^2gV},\quad \epsilon_0=10^{-11}.
\]
Only nonempty ranges with $J\ge1$ occur. Use the scales of \cite[Definitions~3.253--3.255, 3.257, 3.261 and 3.263]{SY2},
\[
 T_0=R/\Delta,\quad Q=T_0Z_0U/G,\quad T=JU/G,\quad
 P=N/\Delta,\quad L=TP/Q,\quad H_G=JG/U .
\]

We use the completion average of \cite[Definition~3.255]{SY2} in both of the next estimates. In particular its family $\mathcal P_G$ of distinct tuples is exactly that of Definition~3.253. In the notation above,
\[
 \mathcal S_G=\frac1Q\sum_{\mathcal P_G}\sup_{|c_y|\le1}
 \frac1{\Delta N}\sum_{D_*\asymp\Delta}
 \left|\sum_{0<|y|\ll T,\,n}c_y\Psi(n/N)K_{D_*}(n,y)\right| .
\]
Here $q_*\asymp Q$ is the squarefree modulus of the tuple, $D_*$ runs over squarefree integers coprime to $q_*gc_0$, $\Psi$ is the fixed smooth majorant of Definition~3.248 and $K_{D_*}$ is the product of the two additive characters of Definition~3.254, extended by zero at nonunit denominators. For each tuple the sequence $c_y$ is independent of both $n$ and $D_*$. The remainder in \eqref{clu:7} is
\begin{equation}\label{clu:8}
 \mathcal R_{E_0}=\sum_{g,v_1,v_2}\sum_{c_0\mid V}\frac1{c_0g^{3/2} V}
       \sup\left(\sum_G\frac{H_G+(1+H_G)\mathcal S_G}{G}\right)^{1/2}.
\end{equation}
The supremum covers the occurring scales, shifts and colourings in \cite[Lemma~3.252]{SY2}. The scales $G$ are dyadic.

\subsection{The eighth moment with all losses retained}
Use \cite[Lemma~3.426 in the notation of Lemma~3.352]{SY2}. If $1\ll T\ll P$, put $R'=Q^{7/8}/\Delta$. Then
\begin{equation}\label{clu:9}
 \mathcal S_G^2\prc\frac{(1+L)T}{\Delta N}(\Delta^2+Q^{3/2}\mathcal G),
\end{equation}
\[
 \mathcal G=\min\left(1,Q^{-1/8}+(R')^{-1/4}
              +(L^2P/T_0)^{1/8}
              +(R')^{1/2}\big(P^4/(Q^2T_0)\big)^{1/8}\right).
\]
We keep the factor $(R')^{1/2}$. The argument below does not require the shorter last term of Lemma~3.732 or the range in Lemma~3.357.

Set
\[
 p=\gamma-\zeta,\quad
 \lambda=2\theta-\sigma-\zeta+u,\quad
 l=1-2\gamma-\epsilon_0,\quad \nu=7\lambda/8-\zeta .
\]
Since $U\ll X^u$ and $G\ge1$,
\[
 \begin{aligned}
 Q&\ll\frac{X^\lambda}{E_0^2g^2V},&
 T&\ll\frac{c_0X^{h+u+\epsilon_0}}{E_0^2gV},\\
 L&=\frac{JN}{RZ_0}=c_0g X^{-l},&
 P/T_0&=X^f,\qquad P=X^p .
 \end{aligned}
\]
In particular $T\gg1$ since $J\ge1$ and $G\ll U$. To bound $T$ from above we use $c_0\le V$ and a positive margin for $p-h-u$.

\subsection{Five affine tests}
Define
\[
 \omega=\tfrac18\min\{\lambda,2\nu,2l-f,2\lambda-3p-f-4\nu\}.
\]
We claim that
\begin{equation}\label{clu:10}
 p-h-u\ge1.5\eta,\qquad
 \gamma+\zeta-3\lambda/2-h-u+\omega\ge(241/64)\eta .
\end{equation}
Introduce $(A,C,I,E,Z)=(\theta,f,\zeta,u-h,\gamma-4\theta+1.702490)/\eta$.
Equations \eqref{clu:6} and \eqref{clu:ranges} put this point in
\[
 [532000,532988.5]\times[1/4,0.7]\times[297101,297102]
 \times[1/4,1.1]\times[-404,6500].
\]
Indeed the lower bound for $Z$ is $-403.999$ before the $o(1)$ error, and the upper bound is $6490$. The three relevant identities are
\[
 \gamma/\eta=4A-1702490+Z,\qquad h/\eta=2A-10^6+C,\qquad
 \lambda/\eta=702490+2C+E-I-Z .
\]
Each form after fixing a branch of the minimum is affine. Choose the left endpoint for each positive coefficient and the right endpoint for each negative one. This yields the following exact minima over the enclosing box, in units of $\eta$.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Test & First & \multicolumn{4}{c@{}}{Second, indexed by $8\omega$}\\
\cmidrule(l){3-6}
& & $\lambda$ & $2\nu$ & $2l-f$ & $2\lambda-3p-f-4\nu$\\
\midrule
Minimum & $3/2$ & $579771/16$ & $241/64$ & $8392464999/400000$ & $1358461/160$\\
\bottomrule
\end{tabular}
\end{center}
Also $l>0.128$, $h<0.067$, $\gamma>0.425$, $\sigma<0.436$.
As $f\ge\eta/4$, all conditions for \eqref{clu:7} hold. The first test gives $T\ll P$, so \eqref{clu:9} applies.

To see the relevance of the second test, multiply the four terms defining the upper bound on $\mathcal G$ by $Q^{3/2}$ and substitute for $R'$. The powers of $Q$ have exponents
\[
                 11/8,\quad 41/32,\quad 3/2,\quad 27/16.
\]
In the last term $3/2+7/16-1/4=27/16$ and $P^4/T_0=P^3 X^f$.
All the exponents are positive, so we may use the upper bound for $Q$ in every term. In the third term the extra factor $(c_0g)^{1/4}$ is bounded by $(E_0^2g^2V)^{3/2}$. The resulting four exponents of $X$ are $3\lambda/2$ minus, respectively, the four quantities in the minimum defining $\omega$, each divided by eight. Hence
\[
                    Q^{3/2}\mathcal G\ll X^{3\lambda/2-\omega}.
\]

\subsection{Summing the savings}
Using $1+L\ll c_0g$ in \eqref{clu:9} gives
\[
\begin{aligned}
 \mathcal S_G^2
 &\prc\frac{c_0^2}{E_0^2V}
 \left(X^{h+u+\epsilon_0-p}
      +X^{h+u+\epsilon_0+3\lambda/2-\omega-\gamma-\zeta}\right)\\
 &\prc\frac{c_0^2}{E_0^2V} X^{-0.7\eta}.
\end{aligned}
\]
Both powers suffice by \eqref{clu:10}, since $\epsilon_0/\eta=10^{-5}$.
Independently the lower bound on $U$ yields
\[
 J/U\ll c_0 g X^{h-u+\epsilon_0}\ll c_0g X^{-0.24\eta}.
\]
As $H_G/G=J/U$ and there are $O(\ell)$ scales $G$,
\[
 \sum_G H_G/G\prc c_0g X^{-0.24\eta},\qquad
 \sum_G(1+H_G)/G\prc c_0 g .
\]
These estimates are uniform over the data in the supremum of \eqref{clu:8}. Splitting the square root there, we obtain
\[
 \mathcal R_{E_0}\prc\sum_{g,v_1,v_2}\sum_{c_0\mid V}
 \left(\frac{X^{-0.12\eta}}{\sqrt{c_0}\,gV}
       +\frac{X^{-0.175\eta}}{\sqrt{E_0}\,gV^{5/4}}\right)
 \prc X^{-\eta/10}.
\]
For the last step use $V=v_1v_2$, harmonic summation and $\tau(V)\ll X^{o(1)}$, as all ranges are polynomial in $X$.

Now $R/N=X^{-f}$ with $f\ge\eta/4$. Thus \eqref{clu:7} gives
$\mathcal B_{E_0}\prc X^{-\xi}$. Since $n/\varphi(n)\le\tau(n)$ we have
$\sum_{E_0\ll X}1/\varphi(E_0)\ll\ell^2$. Therefore
\[
                       |\mathcal D_+|/X\prc X^{-\xi/2}.
\]
The first bound in \eqref{clu:7} handles the small conductors. Choosing the phases of $\lambda_q$ and summing the dyadic groups proves Type II throughout \eqref{clu:6}.

Summing over the cells of the separation of variables and restoring the boundaries proves $\basis(d,\delta;\rho)$. Each prime divisor on the support of $\rho$ exceeds $X^\delta$ since $r>\delta$. This proves the arithmetic hypotheses for \eqref{clu:2}. It remains to exhibit trial functions with sufficiently large quotient and control the diameter of the tuples.
\section{A trial function for the Maynard quotient}\label{clu:quotient}
Fix $K\ge2$, $T>0$, $s=\log(1+T)$, $0<\lambda<1$ and $S>0$. From now on $\lambda$ denotes a parameter of the weight. Put $g(v)=(1-\lambda v/T)/(1+v)$ on $[0,T]$ and zero elsewhere. With $v_i=KSt_i$ take
\[
  F(t_1,\ldots,t_K)
   =\sqrt{\left(KS-\textstyle\sum_i v_i\right)_+}\prod_{i=1}^{K}g(v_i).
\]
Its support satisfies $\sum_i t_i\le1$ and $0\le t_i\le T/(KS)$. Put $B_0=\int g^2\le1$ and let $Y_i$ be independent with density $g^2/B_0$. Define
\[
 R=\left(KS-\textstyle\sum_{i<K}Y_i\right)_+,\qquad
 A(R)=\int_0^T\sqrt{(R-v)_+}\,g(v)\dd v .
\]
Changing variables, the denominator in \eqref{clu:2} is $(B_0/(KS))^K\E(R-Y_K)_+$. Each of the $K$ terms in the numerator equals $B_0^{K-1}(KS)^{-K-1}\E[A(R)^2]$. As $(R-Y_K)_+\le R$, we obtain
\begin{equation}\label{clu:11}
                   B(F)\ge\frac{\E[A(R)^2]}{B_0S\E R}.
\end{equation}
Both expectations in the denominators are positive, since all $Y_i$ can be small at once.

For $u>0$ define the last-coordinate loss
\[
 H_\lambda(u)=\int_0^1(1-\lambda x)
                 \frac{1-\sqrt{(1-ux)_+}}{x}\dd x .
\]
For $R>0$,
\begin{equation}\label{clu:12}
 s-\frac{A(R)}{\sqrt R}
 \le\frac{\lambda}{T}\int_0^T\frac{v\dd v}{1+v}
          +H_\lambda(T/R)\le\lambda+H_\lambda(T/R).
\end{equation}
Indeed, starting from the integral of $1/(1+v)$, subtract first the loss due to $1-\lambda v/T$ and then that due to the square root. In the latter integral use $1/(1+v)\le1/v$ and set $x=v/T$.
We first control $H_\lambda$ by a line. To obtain the sharper estimate for $m\ge172\,000$ we will retain its dependence on $R$.

\subsection{The intermediate range}
Take $\lambda=0.51$, $S=s-2\lambda$, $s\ge15$. We show that when $s>1.2T/K$,
\begin{equation}\label{clu:13}
                       B(F)>s-1.2T/K.
\end{equation}
For $0<u\le1$ the ratio $H_\lambda(u)/u$ is increasing, by rationalizing the numerator. For $u\ge1$ split at $ux=1$ and integrate to get
\[
 H_\lambda(u)=2-2\log2+\log u-\lambda+\frac{2\lambda}{3u}.
\]
For $k_0=63/128$ the derivative of $k_0u-H_\lambda(u)$ times $u^2$ equals $k_0(u-8/5)(u-136/315)$. The minimum on $[1,\infty)$ is $\log(5/2)-183/200>0$, since for $w=3/7$ we have $2(w+w^3/3+w^5/5)>183/200$. Hence $H_\lambda(u)\le k_0u$ for every $u>0$.

Expanding $g^2$ gives
\[
 B_0\ge1-\frac{1+2\lambda s}{T},\qquad
 B_0\E Y_i\le s-1-2\lambda+\lambda^2/2+\frac{1+4\lambda s}{T}.
\]
Indeed for $I_j=\int_0^T v^j(1+v)^{-2}\dd v$,
$I_1=s-T/(1+T)$, $I_2\ge T-2s$ and $I_3\le T^2/2$.
The exponential series gives $T>s^5$, using $\sum_{j=5}^{15}15^{j-5}/j!>1$.
After division by $B_0$ the excess over $s-1-2\lambda+\lambda^2/2$ is at most $2s^2/(T-1-2\lambda s)\le4/s^3$. Thus
\[
                  \E R\ge KS-(K-1)\E Y_i>0.86K.
\]
By \eqref{clu:12} and $A(R)\ge0$, also at $R=0$,
\[
                 A(R)^2\ge R(s-\lambda)^2-2k_0(s-\lambda)T .
\]
When the right side is positive the lower bound on $A(R)$ is positive and may be squared. Otherwise the claim is immediate. Since $(s-\lambda)^2=sS+\lambda^2$ and $2k_0(s-\lambda)/(0.86S)<1.2$, \eqref{clu:11} gives \eqref{clu:13}. For $s\ge1900$ we have $\E R/K\ge1-\lambda^2/2-4/s^3>0.8699$. As $2k_0(1+\lambda/(1900-2\lambda))/0.8699<1.132$, the same argument gives $B(F)>s-1.132T/K$ whenever the right side is positive.

\subsection{Large clusters}
Now choose
\[
  t=0.965,\quad T=tK,\quad s=\log(1+T)\ge600\,000,\quad
  \lambda=0.21,\quad S=s-r_0,\quad r_0=1.13 .
\]
We will prove
\begin{equation}\label{clu:14}
     B(F)>\frac{(s-0.91)^2}{S}=s-0.69+\frac{0.0484}{S}.
\end{equation}
Set $Z=(KS-\sum_{i<K}Y_i)/T$, so $R=TZ_+$, and put
\[
 \Phi(z)=
 \begin{cases}
   z\big(1.4-2H_\lambda(1/z)\big)& z>0,\\
   0 & z\le0 .
 \end{cases}
\]
Equation \eqref{clu:12} gives
$\sqrt R\,A(R)\ge(s-0.91)R+T\Phi(Z)/2$.
If $\E\Phi(Z)>0$, then $\E[\sqrt R\,A(R)]>(s-0.91)\E R$.
Cauchy's inequality and \eqref{clu:11} give \eqref{clu:14}.

For $0<z\le1$,
\[
 H_\lambda(1/z)=2-2\log2-\log z-\lambda+2\lambda z/3.
\]
Thus $\Phi''(z)=2/z-8\lambda/3>0$. By continuity at zero, each interior tangent gives a lower bound throughout $[0,1]$.
For $z\ge1$ put $u=\sqrt{1-1/z}$. Integration gives
\[
 H_\lambda(1/z)=2(1-u)+2\log((1+u)/2)
                 -\lambda\big(1-\tfrac{2z}{3}(1-u^3)\big).
\]
In the power series for $1-\sqrt{1-y}$ the coefficients of $y^j$ for $j\ge1$ are positive. Monotone convergence expresses $zH_\lambda(1/z)$ as a sum of nonnegative multiples of $z^{1-j}$. It is convex and nonincreasing. Hence $\Phi$ is concave and increasing on $[1,\infty)$ and $\Phi(1)>0$. Chords here give lower bounds.

\subsection{A polynomial certificate on the whole line}\label{clu:polynomial}
Put $P(z)=10^{-14}\sum_{j=0}^{16}c_j z^j$ with the following integer coefficients.
\begin{center}
\small\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(j\)&\(c_j\)&\(j\)&\(c_j\)&\(j\)&\(c_j\)\\
\midrule
0&\(-41841042678115\)&6&\(-9727187274830\)&12&\(210838079192\)\\
1&\(-87281270523006\)&7&\(42775885085976\)&13&\(-1598972640\)\\
2&\(67028845383942\)&8&\(6839369861207\)&14&\(-8613375732\)\\
3&\(197560792805970\)&9&\(-7286596735531\)&15&\(-1241654163\)\\
4&\(-8291609411406\)&10&\(-1807125348211\)&16&\(-55535013\)\\
5&\(-128468707985680\)&11&\(540852298869\)&&\\
\bottomrule
\end{tabular}
\end{center}
To prove $P\le\Phi$, start with the three intervals $[-10,0]$, $[0,1]$, $[1,10]$. On each subinterval $[a',b']$ of these take the line $L$ to be, respectively, zero, the midpoint tangent or the chord of $\Phi$. Then $L\le\Phi$. Write $P(a'+(b'-a')x)=\sum_{j=0}^{16}q_jx^j$. Check that
\[
 \sum_{j=0}^k q_j\frac{\binom{k}{j}}{\binom{16}{j}}
       \le \frac{16-k}{16}L(a')+\frac{k}{16}L(b')\qquad (0\le k\le16).
\]
These are coefficient comparisons in the Bernstein basis $\binom{16}k x^k(1-x)^{16-k}$, nonnegative on $[0,1]$. Bisect if a comparison fails. This gives $20,20,15$ final intervals respectively, at maximum depths $6,6,8$. On each final interval the right side exceeds the left side by more than $0.00016$ for every $k$. The coefficients in both expansions $P(\pm(10+y))$ are all negative, so for $y\ge0$ the two tails follow from $\Phi\ge0$ there.

For the tangents we round the slope down, as $z\ge0$ and the intercept is rational. For the chords round both endpoint values down. The formula for $H_\lambda$ at fixed $z\ge1$ is decreasing in $u$. Round $u$ down to a multiple of $10^{-12}$ using an integer square root and the logarithm in $H_\lambda$ up. Extracting powers of two reduces logarithms to $1\le v\le2$. With $w=(v-1)/(v+1)$ use
\[
 0\le\log v-2\sum_{j=0}^{20}\frac{w^{2j+1}}{2j+1}
                   \le\frac{2w^{43}}{43(1-w^2)} .
\]

\subsection{The sign of an expectation at finite dimension}
Work modulo $y^{17}$ using the sum of absolute coefficients as a submultiplicative norm. Let $p=1/T$, $V=Y_1/T$, $U_j=T\E V^j$. For $s\ge600\,000$ we have $ps^2<10^{-200}$ since $T\ge s^{100}/100!$. Set
\[
 h_0=1+2\lambda-\lambda^2/2,\qquad
 u_j=\frac1{j-1}-\frac{2\lambda}{j}+\frac{\lambda^2}{j+1}\quad(j\ge2).
\]
We have $1-2ps\le B_0\le1$ and
\[
 B_0 U_j=\int_0^1\frac{x^j(1-\lambda x)^2}{(x+p)^2}\dd x .
\]
For $j\ge2$ replacement of $(x+p)^{-2}$ by $x^{-2}$ gives $u_j$ with error at most $2ps$ since $1-x^2/(x+p)^2\le2p/(x+p)$. For $j=1$ the term independent of $\lambda$ is $s-1/(1+p)$. Replacing the denominator in the other two terms gives $-2\lambda+\lambda^2/2$ with error at most $2ps(2\lambda+\lambda^2)$.
Thus $|B_0U_1-(s-h_0)|<2ps$. As $B_0^{-1}-1\le4ps$, we have
$|U_1-(s-h_0)|<10ps^2$ and $|U_j-u_j|<8ps$ for $j\ge2$.

Let $D_1(y)=\sum_{j=1}^{16}(-y)^jU_j/j!$, so $\|D_1\|<3s$. By independence,
\[
 A(y):=\log\E\ee^{yZ}=\frac{s-r_0}{t}y+
                   (1/(tp)-1)\log(1+pD_1(y)).
\]
Set $A_0(y)=\sum_{j=1}^{16}v_j y^j/j!$ with
$v_1=(h_0-r_0)/t$ and $v_j=(-1)^ju_j/t$ for $j\ge2$.
Replacing the logarithm by $pD_1$ costs at most $2p\|D_1\|^2/t$ in $A$. The terms containing $s$ cancel and our bounds for $U_j$ give
\[
 \|A-A_0\|\le\frac{2p\|D_1\|^2}{t}+p\|D_1\|
      +\frac{10ps^2+8ps\sum_{j=2}^{16}1/j!}{t}<100ps^2 .
\]
Direct summation gives $\|A_0\|<1$. Integrating along the line between the exponents now yields $\|\ee^A-\ee^{A_0}\|\le\ee^2\|A-A_0\|$.

Starting from $M_0=1$, compute $M_j=j![y^j]\ee^{A_0}$ by formal differentiation,
\[
 M_j=\sum_{i=1}^{j}\binom{j-1}{i-1}v_i M_{j-i},\qquad
 0.0229543927741<10^{-14}\sum_{j=0}^{16}c_jM_j<0.0229543927742 .
\]
Since $\max_j |c_j|10^{-14}<2$, replacing the middle expression by $\E P(Z)$ costs less than $2\cdot16!\cdot9\cdot100ps^2<10^{-180}$.
Consequently $\E\Phi(Z)\ge\E P(Z)>0$, proving \eqref{clu:14}.

\section{Explicit bounds for every cluster size}\label{clu:sizes}
For fixed $F_0,c>0$ put $Y=F_0\ee^{cm}$. We seek $K$ primes in $(K,Y]$. By \cite[Corollary~1]{RS}, $\pi(Y)>Y/\log Y$ for $Y\ge17$ and $\pi(K)<1.25506K/\log K$ for $K>1$. Thus it is enough to prove
\begin{equation}\label{clu:15}
             (1+1.25506/\log K)K\log Y <Y .
\end{equation}
The criterion \eqref{clu:2} then gives span strictly below $Y$.

\subsection{Up to 520 gaps}
We first prove $H_m<675\,000\,\ee^{c_1m}$, with $c_1=3.759791$.
For $1\le m\le3$ use $H_m\le H_3\le24\,797\,814<675\,000\,\ee^{c_1}$ by \cite[Theorem~1.4(iii)]{Pol}.

For $4\le m\le520$ keep $\rho$ and $\mu$ and in \eqref{clu:1} and \eqref{clu:2} replace $d,\delta$ by
\[
 d'=0.532225,\qquad \delta'=0.000012 .
\]
Indeed $d'+3\delta'=0.532261<0.532262$. The two lists of Section~\ref{clu:conv} have length exponents below $0.2852$, since $(d'+\delta')/2+1.51\delta'<0.2852$. The constraints for $A(y)$ hold as before. Types I and III retain $\dt=0.53298971$ since the total exponent is still smaller. In Type II take $\dt=0.532262$, $t=0.5322622$. Then $4t-1.699997=0.4290518<a$, so \cite[Lemma~2.60]{SY} suffices for all shorter factors. The boundary and separation estimates hold with smaller $d'$ and we have $\delta'<r$. This proves $\basis(d',\delta';\rho)$.

Choose $c_0=3.7655$, $L=7000$, $s=c_0m$, $S=s-1.02$, $T=\ee^s-1$, $K=\lceil L\ee^s/m\rceil$. Then $s>15$. By \eqref{clu:13} and \eqref{clu:5},
\[
 \frac{T}{KS}<\frac1{L(c_0-1.02/4)}<\frac{2\delta'}{d'},\qquad
 \frac{B(F)}m>c_0-\frac{1.2}L>3.7653>\frac2{d'\mu}.
\]
The function $c_0m+\log(L/m)$ increases and exceeds $22$ at $m=4$, so $\log K>22$. Also $K\le(L+1)\ee^s/m$. Since $\log(675\,000)<14$, the left side of \eqref{clu:15} divided by $\ee^{c_1m}$ is bounded above by
\[
           1.06(L+1)(c_1+14/m)\exp((c_0-c_1)m).
\]
Its logarithm is convex since $(\log(c_1+14/m))''=1/m^2-c_1^2/(c_1m+14)^2>0$. At the endpoints the expression is below $55\,120$ and $547\,029$, respectively. Both values are below $675\,000$.

\subsection{Two bounds from the linear loss estimate}
For $m\ge520$ take $d=0.5329885$, $\delta=4\cdot10^{-7}$ and $b=3.759784627$ from \eqref{clu:5}. In the next table put $s=cm$, $S=s-1.02$, $T=\ee^s-1$, $K=\lceil L\ee^s/m\rceil$.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$c$ & $L$ & $F_0$ & Upper bound for the left side of \eqref{clu:15} divided by $\ee^{cm}$\\
\midrule
3.759791&$178\,000$&$675\,000$&$674\,688$\\
3.759789&$260\,000$&$1\,000\,000$&$985\,496$\\
\bottomrule
\end{tabular}
\end{center}
For both rows $s>1900$. The sharper form of \eqref{clu:13} yields
\[
 \frac{T}{KS}<\frac1{L(c-1.02/520)}<\frac{2\delta}{d},\qquad
 \frac{B(F)}m>c-\frac{1.132}L>b.
\]
We have $\log K>1900$ by monotonicity of $cm+\log(L/m)$. Using $\log F_0<14$ and $1.25506/1900<1/1040$, the last column follows by rounding up
\[
               (L+1)(1+1/1040)(c+14/520).
\]
This proves both bounds $H_m<F_0\ee^{cm}$ for $m\ge520$. The first already covers smaller $m$, and in that range the second follows since $675\,000\exp(0.000002\cdot520)<1\,000\,000$.

\subsection{The smaller exponential rate}
Let $c=3.75978622$, $m_0=172\,000$. For $m\le m_0$ the first row suffices, as
\[
     675\,000\exp((3.759791-c)m_0)<1\,535\,902<1\,800\,000 .
\]
For $m\ge m_0$ take $K=\lceil2.067\ee^{bm}\rceil$ and the weight of \eqref{clu:14}. As $\log(2.067t)>0.69$, we have
\[
  s>bm+0.69>640\,000,\quad
  \frac{T}{KS}=\frac{t}{s-1.13}<\frac{t}{bm_0-0.44}<\alpha,\quad
  B(F)>s-0.69>bm .
\]
Now $K<2.068\ee^{bm}$ and $\log K>640\,000$.
Taking $F_0=1\,800\,000$ gives $\log F_0<15$. After division by $\ee^{cm}$ the left side of \eqref{clu:15} is less than
\[
  2.069(c+15/m_0)m\ee^{-(c-b)m}
       <\frac{7.79}{\ee(c-b)}<1\,798\,984 ,
\]
using $x\ee^{-ux}\le1/(\ee u)$ for $u,x>0$. This proves all three bounds in \eqref{clu:three}.

The same choice of $K$ works upon replacing $b$ by any $\beta_0\in(2/(d\mu),b]$. For the support condition use $\beta_0>2/d>3.75$, since $t/(3.75m_0-0.44)<\alpha$. Taking $Y=7.79m\exp(\beta_0m)$, we still have $\log Y<cm+15$ by the same bound on $x\ee^{-ux}$. Thus the left side of \eqref{clu:15} is less than $2.069(c+15/m_0)m\exp(\beta_0m)<Y$. Letting $m\to\infty$ and then $\beta_0$ decrease to $2/(d\mu)$ gives
\[
        \limsup_{m\to\infty}\frac{\log H_m}{m}\le\frac2{d\mu}<3.7597846266 .
\]
This completes the proof of Theorem~\ref{thm:clusters}.\hfill$\square$
\section{Checks on the dispersion input}\label{clu:matrix}
For clarity we give the calculation that leads to the last factor in \eqref{clu:9}. The numbers in this section refer to \cite{SY2}. This is a derivation using the intermediate estimates in that paper, including the matrix estimate in Lemma~3.425.

\subsection{Quadratic forms}
Use $T,T_0,P,Q,L,\Delta,N$ of Section~\ref{clu:dispers}. Here $q\asymp Q$ is the modulus after the second squaring, as in Definitions~3.253--3.255. Brackets $\langle\cdot\rangle$ denote the sum over $\mathcal P_G$ divided by $Q$. Each modulus occurs $\prc1$ times by Lemma~3.256. As $P/T_0=X^f\ge1$, we need consider only $R'=Q^{7/8}/\Delta>1$ and $L<1$. Otherwise $\mathcal G=1$ and Lemma~3.323 gives \eqref{clu:9}.

In Definitions~3.264--3.266 take $w,b\ge1$, $wb\ll T$, $(wb,q)=1$, $Y=T/(wb)$. Let $1\le v\ll Y$ have all its prime factors dividing $q$.
Use $s$ locally for $(v,q)$, and set $m_*=q/s$. The vector $F$ on the residues modulo $m_*$ is a sum of unit vectors with weights of absolute value at most one at the points
\[
  (k+B)/(vu)\bmod m_*,\quad 0<|u|\ll Y/v,\quad (u,q)=1,\quad
  |k|\ll P,\quad(k+B,s)=1 .
\]
Here $B$ is the shift of Definition~3.254. Extend the vector by zero to the product of projective lines. For the matrix $\mathcal M$ of Definition~3.321, Lemmas~3.267--3.268 and 3.322 give
\[
 \begin{aligned}
 \|F\|_2^2&\prc(1+L)PY/v,\qquad \|\mathcal M\|_{\rm op}\prc1,\\
 \mathcal S_G^2&\prc N^{-2}\sum_{w,b}\left\langle\sum_v\sup_{F,a_*}
 \left(\Delta^2\|F\|_2^2+m_*^{3/2}
 |F^{\mathsf T}\mathcal M\overline F|\right)\right\rangle .
 \end{aligned}
\]
The phase parameter $a_*$ is a unit modulo $m_*$. The first term contributes $\prc(1+L)T\Delta^2/(\Delta N)$ by three harmonic sums and $P/N^2=1/(\Delta N)$.

For the second define
\[
 A_*=\min(Q,(R')^2),\qquad
 \Omega=A_*^{-1/8}
 +\big((L^2+A_*^2 P^3/Q^2)(1+P/T_0)\big)^{1/8}.
\]
Fix $s$ and the allocation of its prime factors among $r_0,q_1,q_2$ in Definition~3.253. Write $\E_s$ for the sum over these tuples divided by $Q/s$, so $\E_s1\prc1$.
If $A_*\le\ell^3$ then $\Omega^{-1}\prc1$ and the direct estimate suffices. Otherwise choose a prime $t\asymp A_*$ not dividing $m_*$. As in Lemma~3.350 a list of $O(\ell)$ candidates suffices, since $m_*$ has $O(\ell)$ prime divisors. Group tuples according to the first admissible choice.

\subsection{Intersections}
For each line modulo $t$ take a reduced basis $g$ of its inverse image in $\mathbb Z^2$ as in Definition~3.341. Group the bases with first vector of length $\asymp\sqrt t/W$ into $\mathcal B_W$ and set $J_W=t/W^2$ for $1\le W\le\sqrt t$. Lemma~3.343 gives $|\mathcal B_W|\ll J_W$. For $g,h$ giving different image lines modulo $t$ and $W\le c_*\sqrt t$ with $c_*>0$ sufficiently small, use the coincidence count $C(g,h)$ in the proof of Lemma~3.345. It counts coincident pairs under $g^{-1},h^{-1}$ acting on fractions with unit denominators of size $O(Y)$ and numerators $k+B$, $|k|\ll P$. Then
\begin{equation}\label{clu:16}
             \E_s C(g,h)^2\prc W^{12}s^2(PY)^2\Omega^8 .
\end{equation}
Indeed, as in Lemma~3.345 the exceptional part in Lemma~3.337 is $\prc W^2PY/\sqrt t$. If $PYt\le Q$, the first moment of the remainder is $\prc(PY)^2s/Q$ and the maximum is $\prc PY(1+PY/m_*)\ll sPY$ up to subpower factors, by the count of Lemma~3.267. Their product is $\prc s^2(PY)^2/t$. If $PYt>Q$, the estimates of 3.338--3.339 use
\[
  1+M_2/(DP)\ll1+P/T_0,\qquad
  D\ge tY/P,\quad M_2\ll Q/T_0 .
\]
The second moment divided by $(PY)^2$ is now
$\prc W^4/t+W^8s^2(L^2+A_*^2P^3/Q^2)(1+P/T_0)$, using $Y\le T$. This proves \eqref{clu:16} in both cases. Fixed multiples of the box sizes are harmless.

\subsection{Interpolation of Schatten norms}
Put $F_g(X')=F(gX')$ and
$\rho_W=J_W^{-1}\sum_{g\in\mathcal B_W}\xi_g\overline{F_g}F_g^{\mathsf T}$
for $|\xi_g|\le1$. Write $S_p$ for the $\ell^p$ norm of the singular values. The proof of Lemma~3.347 gives $\|\rho_W\|_{S_1}\prc PY$. For $W\le c_*\sqrt t$ we have
\[
 \E_s\sup\|\rho_W\|_{S_2}^2\prc
 W^4(PY)^2/J_W+W^{12}s^2(PY)^2\Omega^8 .
\]
The first term counts repeated lines and the second follows from \eqref{clu:16}. As $W^4/J_W=W^6/t$ and $\Omega^8\ge 1/A_*$, the second dominates up to a constant.

Take $D_W=\sup\|\rho_W\|_{S_{8/7}}$ with the supremum over admissible data as in Definition~3.346. Applying H\"older first to the singular values and then to the average over tuples,
\[
 \|\rho_W\|_{S_{8/7}}\le\|\rho_W\|_{S_1}^{3/4}\|\rho_W\|_{S_2}^{1/4},
 \qquad
 \E_sD_W\prc W^{3/2}s^{1/4}PY\Omega .
\]
For $W>c_*\sqrt t$, the bound on $S_1$ suffices as $W^{3/2}\Omega\gg1$.

\subsection{Rectangles of frequencies}
Set $H=m_*/\Delta$ and $K'=H/\sqrt t$. We have $K'\gg Q^{1/8}/s$ by $t\ll(R')^2$. If $K'<1$, the operator norm suffices as $s\Omega\gg1$. For $K'\ge1$ use the decomposition in the proof of Lemma~3.349. The axes and multiply counted vectors cost $\prc PY(t^{-1}+(K')^{-1})$. For the rest, separating the smooth factor by Fourier series and using 3.304 gives the trace of the product of $\rho_W$ with the matrix sum of 3.309, with multiplier $J_W/H^2$. The coefficients have modulus at most one with support up to constant factors in $0<|z_1|\le K'W$, $0<|z_2|\le K'/W$.

Use the $S_8$ estimate of Lemma~3.425, bounded by $(K')^2+K'm_*^{1/8}$ up to subpower factors. Pairing with $S_{8/7}$, since $J_W/H^2=1/(W^2(K')^2)$,
\[
 |F^{\mathsf T}\mathcal M\overline F|\prc
 PY(t^{-1}+(K')^{-1})+
 (1+m_*^{1/8}/K')\sum_W W^{-2}D_W .
\]
As $m_*\asymp Q/s$ we have $m_*^{1/8}/K'\ll s^{7/8}$. Applying $\E_s$ and summing $W^{-1/2}$ over dyadic scales bounds the result by $\prc PYs^{9/8}\Omega$, including the supremum over inputs.

There are $\prc1$ possible $v$ per tuple by the Rankin argument of 3.268. The number of allocations of $s$ is also $\prc1$. Converting $\E_s$ to $\langle\cdot\rangle$ supplies $1/s$. Hence the sum over $s$ gives
\[
 \sum_{s\ll Q}s^{-1}(Q/s)^{3/2}PYs^{9/8}\Omega
 \ll Q^{3/2}PY\Omega,\qquad \sum_{s\ge1}s^{-11/8}<\infty .
\]
Sum $Y=T/(wb)$ harmonically. Using $A_*^2\le(R')^4$ and $P/T_0\ge1$ we get
\[
 \left(\frac{A_*^2P^3}{Q^2}(1+P/T_0)\right)^{1/8}
 \ll (R')^{1/2}\left(\frac{P^4}{Q^2T_0}\right)^{1/8}.
\]
Since $A_*^{-1/8}=\max(Q^{-1/8},(R')^{-1/4})$, we have $\min(1,\Omega)\ll\mathcal G$. Combining with Lemma~3.323 gives \eqref{clu:9}.

\subsection{Why the sixth moment falls short in this calculation}
Consider estimating each term separately and requiring positive slack throughout \eqref{clu:6}. In Definition~3.351 and Lemma~3.352, $R'_6=Q^{5/6}/\Delta$ occurs through $(R'_6)^{-1/3}$. In Lemma~3.426 the corresponding terms are $R'_8=Q^{7/8}/\Delta$ and $(R'_8)^{-1/4}$. Writing $j=6$ or $8$, multiply by $Q^{3/2}$ and use $Q\ll X^\lambda$. Before losing $\epsilon_0$ the slack on this branch is
\[
 Z_j=\gamma+A_j\zeta-C_j\lambda-h-u,\qquad
 A_j=1-2/j,\qquad C_j=3/2-2(j-1)/j^2.
\]
Indeed the exponent of $Q$ is $C_j$, and the factor $\Delta^{2/j}$ reduces the contribution of $\zeta$ from the denominator in \eqref{clu:9}. To allow maximal flexibility, keep only the relaxed conditions
$f\ge0$, $u\ge h$, $\gamma-\zeta\ge h+u$, from \eqref{clu:7}, the bound on $J/U$ and the first test of \eqref{clu:10}.

With $k_*=2f+(u-h)\ge0$ the identities for $h,\lambda$ yield
\[
 h+u=4\theta-2+k_*,\quad
 \lambda=4\theta-1-\gamma-\zeta+k_*,\quad
 \zeta\le\gamma-4\theta+2-k_* .
\]
The coefficient of $\zeta$ in $Z_j$ is $A_j+C_j>0$. Substituting its upper bound leaves $k_*$ with coefficient $-(1+A_j+2C_j)<0$. Setting $k_*=0$ gives
\[
 Z_6\le\frac{37(\gamma-4\theta)+63}{9},\qquad
 Z_8\le\frac{138(\gamma-4\theta)+235}{32}.
\]
At $\theta=d$, $\gamma=a$ the first upper bound is $-2359321/3000000000<0$. A positive sixth-moment margin requires $\gamma>4d-63/37>0.42925129$, whereas the Type III condition at the chosen $t$ allows at most $a\le(1+2w_*)/3<0.42906004$. For the eighth moment a separate lower bound is essential. With our chosen split the minimum for that branch on the enlarged box is $241\eta/64>0$ by \eqref{clu:10}. This comparison is specific to the stated estimation procedure.

\section{Reproducing the finite bounds}\label{clu:exact}
\subsection{Two ways to compute the simplex moments}
In Section~\ref{clu:mass} and in the integrated losses in Part C one may expand the polynomial in monomials and apply the simplex integral. An alternative calculation uses finite differences. Let $C_{ji}=w_{ji}/m_i$ for the five vertices of Section~\ref{clu:mass}, and let $h_s(v)=\sum_{|\alpha|=s} v^\alpha$. Here $P$ again denotes the product of the five forms. For $s=5q$,
\[
  \E P^q=\frac{24}{(s+4)!}
    \sum_{k\in\{0,\ldots,q\}^5}(-1)^{s-\sum_j k_j}
       \left(\prod_j\binom q{k_j}\right)
       h_s\left(\sum_j k_j C_{j,\bullet}\right).
\]
To see this, apply the order-$q$ finite difference in each of five variables to $(\sum_j k_j C_{j,\bullet}t)^s$ at the origin. Every monomial vanishes except the one of multi-degree $(q,q,q,q,q)$, whose multinomial coefficient times $(q!)^5$ is $s!$. The mean of the $s$-th power of a linear form with coefficients $v$ is $24s!\,h_s(v)/(s+4)!$. Adjoining a coordinate $v_i$ to the list uses the recurrence $h'_s=h_s+v_i h'_{s-1}$ with $h'_0=1$.

\subsection{Verification of the numerical inequalities}
From \texttt{anc/clusters/} run the following with Python 3.10 or later and its standard library.
\begin{center}\small
\texttt{python -X utf8 -B -S sprawdz\_E.py}\\
\texttt{python -X utf8 -B -S druga\_kontrola.py}
\end{center}
The first program uses differences and the second uses monomial expansion. They also use different checks of the inequality on the whole line in Section~\ref{clu:polynomial} and of the limiting expectation. The five affine tests in \eqref{clu:10} can be checked at the $2^5=32$ corners or by collecting their coefficients. For comparisons of exponentials with $0\le x<62$ it suffices to use
\[
 0\le\ee^x-\sum_{j=0}^{60}\frac{x^j}{j!}
 \le\frac{x^{61}}{61!}\frac1{1-x/62}.
\]
The checks are finite numerical verifications. The deductions from \eqref{clu:7} to \eqref{clu:10} and from \eqref{clu:11} to \eqref{clu:14} are given in the text.

\point{Dependencies of Part D.}
The convolution estimates in \cite{SY} retain their own inputs, including the zero statement in Lemma~2.39 of that preprint. See \cite{GRH} for the status of the Dirichlet $L$-function check. We use \cite{SY1} for the stated definitions and the separation arguments, and \cite{SY2} for the dispersion reduction and completion bounds, including Lemma~3.425. A check of their use here does not amount to verifying those papers. The simplex calculation uses the integral method of \cite{HG}. Neither the binary exceptional-set bound nor the final bound for triples is a hypothesis of Theorem~\ref{thm:clusters}.
\endgroup
\beginpart{V}{Verification and sources}{Verification and sources}
\section*{Dependencies and checks}\label{sec:status}
\phantomsection\addcontentsline{toc}{section}{Dependencies and checks}
\point{External estimates.}
Every result in this paper uses mathematical inputs from the literature. Several are in preprints. For clarity the conclusions may be read as implications from the cited estimates, including the zero statements in Section~\ref{sec:zeros}. The finite verifications do not validate these external estimates.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Part & Inputs used & Step specific to this argument\\\midrule
A & The distribution and circle-method estimates in \cite{W}, spectral identities and estimates from \cite{DL} and Section~\ref{sec:base} & The coupled comparison, the weighted level change and the product estimate at $t=0.1120$\\
B & Lemma~\ref{lemma:sign}, \eqref{pos} and \eqref{minimum} from A, and Bombieri--Vinogradov & Two translations, the progression average for both signs and the count in each dyadic block\\
C & Distribution, tensor approximation, restriction and pair estimates in \cite{SY} & A repeated lower test, integrated loss bounds, the restricted single-prime quotient and eight additional pair costs\\
D & Distribution and dispersion results in \cite{SY1,SY2,SY}, and the sieve criteria in \cite{BI,Pol} & The subdivision of the modulus, estimates for the mass and the finite bounds on the number of shifts\\\bottomrule
\end{tabularx}
\end{center}

\point{Logical independence.}
Part B uses an intermediate bound from Part A. Parts C and D do not invoke the exceptional-set estimate. Part D does not use the numerical conclusion about triples. The optimization lemma is a sufficient way to organize and certify the geometric estimates. The displayed applications include direct numerical enclosures whenever these are more convenient.

\point{Companion files.}
The directory \texttt{anc/} has one subdirectory for each distinct computation. Part B reuses the tables of Part A. The short verification commands check consequences of stored bounds. The longer commands described in Parts A and C reconstruct numerical tables from their definitions. The cluster checks in Part D use exact rational calculations. Run \texttt{python -B -S anc/guide.py} from the top-level directory for instructions and \texttt{python -B -S anc/verify.py} for the standard checks.

\point{Formal status.}
The article presents classical arguments with finite computations. The binary Goldbach result has been partially formalized in Lean. In particular there is no claim of an unconditional end-to-end Lean check for any of the four results.

\clearpage
\section*{Research direction, computation and authorship}\label{sec:roles}
\phantomsection\addcontentsline{toc}{section}{Research direction, computation and authorship}
\point{Research decisions.} Michał Wroński chose the global exponent as the target and directed the search near $1/9$. He proposed optimizing the exponent and the kernel jointly, enlarging the family of products and studying error terms together. The comparison in Section~\ref{sec:kernel} uses seven symmetrized products, two more than in \cite[Appendix N.3]{W}.

Drawing on his work on prime gaps, Wroński suggested adapting moment orders to the lengths of sums and the type of error. The proof in Part A adapts the weight $\Gamma$ and keeps the mixed moment $|B_i|^2|D_i|^2$ fixed. He set the search priorities and requested checks of both the analytic argument and the computation.

He also proposed studying which aspects of the optimization extend to differences and to clusters of primes. The common criterion describes a way to organize the estimates. The changes specific to each problem are identified in its proof.

\point{Technical work.} OpenAI ChatGPT and Codex developed the specific estimates, coupled constraints and numerical choices. They generated the proofs, code, text and partial Lean formalization, and performed the checks. The underlying sieve and spectral methods are credited in the text.

\point{Author's assessment.} For version~1 of this preprint \cite{HG}, Wroński gives each activity the same weight, obtaining $(80+40+0)/3=40\%$. These subjective estimates concern separate activities. They are not estimates for Parts B--D.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xr@{}}
\toprule
Activity & Estimated human share\\\midrule
Research direction, choice of targets and priorities & $80\%$\\
Mathematical ideas, including joint optimization and adaptive estimates & $40\%$\\
Technical content, including proofs, computations and code & $0\%$\\\midrule
\textbf{Equally weighted mean of the three estimates} & $\mathbf{40\%}$\\\bottomrule
\end{tabularx}
\end{center}
\point{Human understanding.} Michał Wroński personally checked and understood the deduction in Proposition~\ref{cor:end}, taking Lemma~\ref{lemma:sign} and estimates \eqref{pos} and \eqref{tr} as inputs. This check concerned that implication in \cite{HG}, with the computational and spectral inputs taken as given. No additional personal verification is attributed to the author here.

\point{Version history.} Theorem~\ref{theorem} and its proof appeared in \href{https://hexagonmath.org/2612.13167v1}{version~1} \cite{HG}. This revision adds the common criterion and Parts B--D. The earlier work \cite{W1,W} is available under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The \href{https://doi.org/10.5281/zenodo.25476576}{previous software series} covers the earlier results. The data and verification scripts for Theorem~\ref{theorem} accompany this preprint in \texttt{anc/binary/}.
\clearpage
\begingroup\small\raggedright
\renewcommand{\refname}{References}

\endgroup
\end{document}